\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=5.4in,textheight=8.6in,left=0.8in,marginparsep=0.2in,marginparwidth=1.3in]{geometry}
\usepackage{xcolor,microtype,caption,booktabs,tabularx,needspace,enumitem,tikz}
\usetikzlibrary{calc,arrows.meta}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
 \newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newtheorem{quotedbase}[theorem]{Theorem}
\newenvironment{quoted}[1][]{\def\PFqnote{#1}\ifx\PFqnote\empty\def\PFqnote{quoted}\else
  \def\PFqnote{#1; quoted}\fi\begin{quotedbase}[\PFqnote]}{\end{quotedbase}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\usepackage{leannote}
\newcommand*\leanrepourl{}
\newcommand*\leancommit{}
\makeatletter
\newcommand\leanref[3]{\ifx\leanrepourl\@empty\leandecl{#3}\else
  \href{\leanrepourl/blob/\leancommit/#1\#L#2}{\leandecl{#3}}\fi}
\makeatother
\usepackage[titles]{tocloft}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathbb{O}}
\newcommand{\DD}{\mathbb{D}}              \newcommand{\Herm}{\operatorname{Herm}}   \newcommand{\St}{\mathcal{S}}             \newcommand{\ext}{\operatorname{ext}}     \newcommand{\aff}{\operatorname{aff}}     \newcommand{\spn}{\operatorname{span}}
\newcommand{\cone}{\operatorname{cone}}   \newcommand{\bd}{\partial}                \newcommand{\tr}{\operatorname{tr}}
 \usepackage{proofnote-cover}
\newcommand{\coverhead}[1]{{\normalfont\bfseries\scshape #1}\par\vspace{-0.25\baselineskip}}
\hypersetup{pdftitle={On Hurwitz's theorem and the faces of a convex body},pdfauthor={Robert R. MacGregor}}
\usepackage{etoolbox}
\usepackage{endnotes}

\makeatletter
\newcommand{\PFdefshort}[2]{\csgdef{PFshort@#1}{#2}}
\PFdefshort{Akca2012}{Ak\c{c}a et al., ``Generalized Veronesean embeddings, Part~II''}
\PFdefshort{Albert1942}{Albert, ``Quadratic forms permitting composition''}
\PFdefshort{AlfsenShultz1978}{Alfsen and Shultz, ``State spaces of Jordan algebras''}
\PFdefshort{AubrunLaPianaMH2026}{Aubrun, La~Piana and M\"uller-Hermes, ``Factorization through Lorentz cones''}
\PFdefshort{Baez2002}{Baez, ``The octonions''}
\PFdefshort{BaezFindsIII}{Baez, \emph{This Week's Finds in Mathematical Physics}, Weeks 101 to 150}
\PFdefshort{BaezFindsIV}{Baez, \emph{This Week's Finds in Mathematical Physics}, Weeks 151 to 200}
\PFdefshort{Barker1981cones}{Barker, ``Theory of cones''}
\PFdefshort{BarnumHilgert2020}{Barnum and Hilgert, ``Spectral properties of convex bodies''}
\PFdefshort{Birkhoff1948}{Birkhoff, \emph{Lattice Theory}}
\PFdefshort{ConwaySmith2003}{Conway and Smith, \emph{On Quaternions and Octonions}}
\PFdefshort{DMM2021}{Doubrov, Machida and Morimoto, ``Extrinsic geometry and linear differential equations''}
\PFdefshort{DSKSVM2019}{De~Schepper, Krauss, Schillewaert and Van~Maldeghem, ``Veronesean representations of projective spaces''}
\PFdefshort{FarautKoranyi1994}{Faraut and Kor\'anyi, \emph{Analysis on Symmetric Cones}}
\PFdefshort{FKM1981}{Ferus, Karcher and M\"unzner, ``Cliffordalgebren und neue isoparametrische Hyperfl\"achen''}
\PFdefshort{GrundhoeferLoewen1995}{Grundh\"ofer and L\"owen, ``Linear topological geometries''}
\PFdefshort{Hirzebruch1965}{Hirzebruch, ``\"Uber Jordan-Algebren''}
\PFdefshort{Hurwitz1898}{Hurwitz, ``Ueber die Composition der quadratischen Formen''}
\PFdefshort{HwangYamaguchi2003}{Hwang and Yamaguchi, ``Characterization of Hermitian symmetric spaces''}
\PFdefshort{KnarrKramer1995}{Knarr and Kramer, ``Projective planes and isoparametric hypersurfaces''}
\PFdefshort{Krauss2014}{Krau\ss, \emph{Geometrische Charakterisierung von Veronesemannigfaltigkeiten}}
\PFdefshort{KSVM2015}{Krauss, Schillewaert and Van~Maldeghem, ``Veronesean representations of Moufang planes''}
\PFdefshort{Kuiper1970}{Kuiper, ``Minimal total absolute curvature''}
\PFdefshort{Kuiper1997}{Kuiper, ``Geometry in curvature theory''}
\PFdefshort{Landsberg1996}{Landsberg, ``On degenerate secant and tangential varieties''}
\PFdefshort{Landsberg1999}{Landsberg, ``On the infinitesimal rigidity of homogeneous varieties''}
\PFdefshort{LNT2012}{Labardini-Fragoso, Neumann-Coto and Takane, ``Cones and convex bodies''}
\PFdefshort{Loewen1983}{L\"owen, ``Topology and dimension of stable planes''}
\PFdefshort{MazzoccaMelone1984}{Mazzocca and Melone, ``Caps and Veronese varieties''}
\PFdefshort{Niestegge2026}{Niestegge, ``On the homogeneity of the quantum transition probability''}
\PFdefshort{NT1997}{Niebergall and Thorbergsson, ``Tight immersions''}
\PFdefshort{Salzmann1995}{Salzmann et al., \emph{Compact Projective Planes}}
\PFdefshort{SSS2011}{Sanyal, Sottile and Sturmfels, ``Orbitopes''}
\PFdefshort{SvM2012}{Schillewaert and Van~Maldeghem, ``Hermitian Veronesean caps''}
\PFdefshort{SvM2017}{Schillewaert and Van~Maldeghem, ``On the varieties of the second row''}
\PFdefshort{ThasVanMaldeghem2004}{Thas and Van~Maldeghem, ``Classification of finite Veronesean caps''}
\PFdefshort{TrueTuring2026}{The Omega Institute, ``Quantum origin XII''}
\PFdefshort{VanSchaftingen2024}{Van~Schaftingen, ``Injective ellipticity''}
\PFdefshort{Wang1952}{Wang, ``Two-point homogeneous spaces''}
\PFdefshort{WWvdW2019}{Westerbaan, Westerbaan and van~de~Wetering, ``Pure maps''}
\PFdefshort{Yokota2009}{Yokota, ``Exceptional Lie groups''}
\PFdefshort{Zak1993}{Zak, \emph{Tangents and Secants of Algebraic Varieties}}
 \def\PFbib@key{}
\long\def\PFbib@grab#1\PFbib@nil{\csgdef{PFref@\PFbib@key}{#1}}
\def\PFbib@entry#1{\def\PFbib@key{#1}\@ifnextchar[\PFbib@grab\PFbib@grab}
\long\def\PFbib@first#1#2\PFbib@nil{\let\PFbib@next\relax
  \ifx#1\bibitem\def\PFbib@next{\PFbib@entry#2\PFbib@nil}\else
  \ifx#1\end\global\PFbib@donetrue\fi\fi\PFbib@next}
\newif\ifPFbib@on\newif\ifPFbib@done
\newread\PFbib@in
\edef\PFbib@begin{\string\begin\detokenize{{thebibliography}{999}}}
\begingroup
\openin\PFbib@in=\jobname.tex\relax
\loop
  \ifeof\PFbib@in\global\PFbib@donetrue\fi
  \unless\ifPFbib@done
  \ifPFbib@on
    \read\PFbib@in to\PFbib@line
    \expandafter\PFbib@first\PFbib@line\PFbib@nil
  \else
    {\endlinechar=-1 \global\readline\PFbib@in to\PFbib@line}\ifx\PFbib@line\PFbib@begin\global\PFbib@ontrue\fi
  \fi
\repeat
\closein\PFbib@in
\endgroup
\newcommand{\PFbib@aux}[2]{\ifcsdef{PFref@#1}{}{\csgdef{PFref@#1}{#2}}}
\newcommand{\PFbib@printsetup}{\let\PFbib@orig\bibitem
  \def\bibitem##1{\def\PFbib@key{##1}\@ifnextchar[\PFbib@put\PFbib@put}\long\def\PFbib@put##1\par{\immediate\write\@auxout{\string\PFbib@aux{\PFbib@key}{\unexpanded{##1}}}\expandafter\PFbib@orig\expandafter{\PFbib@key}##1\unskip.\par}}
\AtBeginEnvironment{thebibliography}{\PFbib@printsetup}
\patchcmd{\thebibliography}{\section*{\refname}}{\section*{\refname}\phantomsection\addcontentsline{toc}{section}{\refname}}{}{\PackageWarning{PFcite}{References heading not patched}}
\newcommand{\PFlastcite}{}

\newif\ifPFnotecite
\pretocmd{\enoteformat}{\ifPFnotecite\else\gdef\PFlastcite{}\fi\global\PFnotecitefalse}{}{\PackageWarning{PFcite}{enoteformat not patched}}
\newcounter{PFnoterefcount}
\newcommand{\PFciteone}[1]{\cite{#1}}
\newif\ifPFfirst\newif\ifPFintable
\newcommand{\PFnoteref}[1]{\ifnum\value{PFnoterefcount}>0 ; \fi
  \stepcounter{PFnoterefcount}\PFciteone{#1}}
\newcommand{\PFhere}{}
\newcommand{\PFnotebody}[2]{\global\PFnotecitetrue
  \edef\PFhere{note~\@theenmark}\def\PFcurrentcite{#2}\ifx\PFcurrentcite\PFlastcite Ibid.\else
    \setcounter{PFnoterefcount}{0}\forcsvlist{\PFnoteref}{#2}.\fi
  \if\relax\detokenize{#1}\relax\else\space #1.\fi
  \setcounter{PFnoterefcount}{0}\forcsvlist{\PFcountcite}{#2}\ifnum\value{PFnoterefcount}=1 \gdef\PFlastcite{#2}\else\gdef\PFlastcite{}\fi}
\newcommand{\PFcountcite}[1]{\stepcounter{PFnoterefcount}}
\newcommand{\PFtablecite}[2][]{\edef\PFhere{Table~\thetable}\setcounter{PFnoterefcount}{0}[\forcsvlist{\PFnoteref}{#2}\if\relax\detokenize{#1}\relax\else, #1\fi]}

\AtEndEnvironment{table}{\gdef\PFlastcite{}}
\makeatother

\usepackage{accsupp}
\ExplSyntaxOn
\tl_const:Nn \c_pf_symbols_tl {
  \alpha{03B1}\beta{03B2}\gamma{03B3}\delta{03B4}\epsilon{03F5}\varepsilon{03B5}\zeta{03B6}\eta{03B7}
  \theta{03B8}\iota{03B9}\kappa{03BA}\lambda{03BB}\mu{03BC}\nu{03BD}\xi{03BE}\pi{03C0}\rho{03C1}\sigma{03C3}
  \tau{03C4}\phi{03D5}\varphi{03C6}\chi{03C7}\psi{03C8}\omega{03C9}\Gamma{0393}\Delta{0394}\Theta{0398}
  \Lambda{039B}\Xi{039E}\Pi{03A0}\Sigma{03A3}\Phi{03A6}\Psi{03A8}\Omega{03A9}\ell{2113}\imath{0131}\jmath{0237}
  \times{00D7}\cdot{00B7}\cap{2229}\circ{2218}\odot{2299}\top{22A4}\dagger{2020}\sharp{266F}\pm{00B1}\prime{2032}\bullet{2022}
  \infty{221E}\cup{222A}\otimes{2297}\oplus{2295}\wedge{2227}\ast{2217}\to{2192}\mapsto{21A6} }
\str_new:N \g_pf_text_str
\cs_generate_variant:Nn \str_gset_convert:Nnnn { NV }
\NewCommandCopy \pf_bar:n \bar
\NewCommandCopy \pf_overline:n \overline
\cs_new:Npn \pf_script:nn #1#2 { #1 \tl_if_single:nTF {#2} {#2} { \c_left_brace_str #2 \c_right_brace_str } }
\cs_new:Npn \pf_script_letter:n #1 {
  \codepoint_str_generate:n { \str_case:nnF {#1}
    { {B}{"212C} {E}{"2130} {F}{"2131} {H}{"210B} {I}{"2110} {L}{"2112} {M}{"2133} {R}{"211B} } { "1D49C + `#1 - `A } } }
\cs_new_protected:Npn \pf_text_meanings: {
  \tl_map_inline:nn { \mathsf\mathrm\mathfrak\mathbb\mathbf\boldsymbol\operatorname\text }
    { \cs_set:Npn ##1 ####1 {####1} }
  \tl_map_inline:nn { \bigl\bigr\Bigl\Bigr\left\right\!\,\;\: } { \cs_set:Npn ##1 {} }
  \cs_set_eq:NN \mathcal \pf_script_letter:n
  \cs_set:Npn \# {\c_hash_str}
  \cs_set:Npn \bar ##1 { ##1 \codepoint_str_generate:n {"0304} }
  \cs_set:Npn \hat ##1 { ##1 \codepoint_str_generate:n {"0302} }
  \cs_set:Npn \overline ##1 { overline \c_left_brace_str ##1 \c_right_brace_str }
  \cs_set:Npn \frac ##1##2 { (##1)/(##2) }
  \exp_after:wN \pf_symbols:Nn \c_pf_symbols_tl \q_stop \q_stop }
\cs_new_protected:Npn \pf_symbols:Nn #1#2 {
  \token_if_eq_meaning:NNF #1 \q_stop
    { \cs_set:Npn #1 { \codepoint_str_generate:n {"#2} } \pf_symbols:Nn } }
\cs_new_protected:Npn \pf_mark:nnn #1#2#3 {
  \group_begin:
    \pf_text_meanings:
    \str_gset:Ne \g_pf_text_str {#1#2}
  \group_end:
  \str_gset_convert:NVnn \g_pf_text_str \g_pf_text_str { utf8 } { utf16be/hex }
  \mathord { \exp_args:Ne \BeginAccSupp { method=hex,unicode,ActualText=\g_pf_text_str } }
  \group_begin:
    \cs_set_eq:NN \bar \pf_bar:n
    \cs_set_eq:NN \overline \pf_overline:n
    #1#3
  \group_end:
  \EndAccSupp{} }
\cs_new_protected:Npn \pf_scan:nnn #1#2#3 {
  \peek_catcode_ignore_spaces:NTF \c_math_subscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
    { \peek_catcode_ignore_spaces:NTF \c_math_superscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
      { \peek_meaning_ignore_spaces:NTF ' { \pf_prime:nnnN {#1}{#2}{#3} } { \pf_mark:nnn {#1}{#2}{#3} } } } }
\cs_new_protected:Npn \pf_take:nnnNn #1#2#3#4#5 { \pf_scan:nnn {#1} { #2 \pf_script:nn {#4}{#5} } { #3 #4{#5} } }
\cs_new_protected:Npn \pf_prime:nnnN #1#2#3#4 { \pf_scan:nnn {#1} {#2'} {#3'} }
\cs_set_protected:Npn \bar #1 { \pf_scan:nnn { \bar{#1} } {} {} }
\cs_set_protected:Npn \overline #1 { \pf_scan:nnn { \overline{#1} } {} {} }
\ExplSyntaxOff
\begin{document}
\pagenumbering{roman}
\newgeometry{hmargin={1.55in,1.55in},top=1.1in,bottom=1.0in}
\thispagestyle{empty}
\begingroup
\raggedright
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.55\baselineskip}
{\sffamily\footnotesize AI proof note\hfill v2\enspace$\cdot$\enspace 24 December 2026\par}
\vspace{0.9in}

{\Large On Hurwitz's theorem\\[0.25ex] and the faces of a convex body\par}
\vspace{0.12in}
{\large Robert R. MacGregor\par}

\vspace{0.5in}\coverhead{Abstract}
Suppose the nonempty proper faces of a finite-dimensional compact convex body $K$ form a projective plane under inclusion, with at least three points per line. How much freedom remains to vary the shape? Labardini-Fragoso, Neumann-Coto and Takane found the four possible dimensions $5,8,14,26$. In these dimensions $K$ is affinely equivalent to the set of trace-one squares in $\mathrm{Herm}_3(\mathbb D)$ for $\mathbb D=\mathbb R,\mathbb C,\mathbb H,\mathbb O$, respectively. Projections from the vertices of a triangle give a bilinear map $\mathbb R^d\times\mathbb R^d\to\mathbb R^d$ that multiplies lengths, where $\dim K=3d+2$. Hurwitz's theorem gives $d\in\{1,2,4,8\}$. If the face lattice is the subspace lattice of a projective $r$-space with $r>2$, again with at least three points per line, the matrices have order $r+1$. A fourth point outside the plane forces associativity and excludes $\mathbb O$.

\vspace{0.3in}
\coverhead{AI Statement}
The text and mathematics were prepared with Claude (Fable~5.2, Opus~5.5), GPT (Astra~6.3, Sol~6.2) and Gemini~4 (Carbon, Neon). Every numbered theorem, proposition, lemma and corollary is formalized in Lean (Appendix~\ref{app:formalization}).
\emph{Except for this sentence, all content herein was generated by AI and has not been understood without AI interpretation.}

\vfill
{\sffamily\footnotesize Text CC BY 4.0\quad Lean code Apache-2.0\\
Lean repository: \href{https://github.com/macgregor-sudo/projective-face-lattices}{\texttt{github.com/macgregor-sudo/projective-face-lattices}}\\
ORCID: \href{https://orcid.org/0009-0003-1734-8054}{0009-0003-1734-8054}\par}
\endgroup
\clearpage
\restoregeometry
 \clearpage
\pagenumbering{arabic}
\section{Introduction}\label{sec:intro}
\leannoteexplain{Margin notes name the Lean declarations used for the adjacent statement and say how the Lean statement relates to the printed one; see Appendix~\ref{app:formalization}.}How much of a convex body can be recovered from the way its faces meet? A \emph{face} of a convex set $K$ is a
convex subset $F$ such that, whenever a point of $F$ lies strictly between the endpoints of a segment in $K$,
both endpoints lie in $F$. A \emph{convex body} is here a nonempty compact convex set in a finite-dimensional real
affine space, of any dimension, a point included. Ordered by inclusion, and including the empty face and $K$, the faces form the face lattice of $K$.
The disc and the region $x^4+y^4\le1$ have isomorphic face lattices. In each body the nonempty proper faces are
exactly its boundary points. Yet no affine map takes one body onto the other, since the second boundary has zero
curvature at $(1,0)$.

Now suppose there is one kind of nonempty proper face besides the extreme points.
Let the extreme points play the role of points, call the maximal proper
faces \emph{line faces}, and call the set of extreme points of a line face its \emph{line}. The faces form a
projective plane if any two distinct points lie on a unique line, any two distinct lines meet in one point,
each line contains at least three points, there are at least two lines, and there are no other nonempty proper
faces.

\leannote{route}{\leandecl{Global.projectiveFaces}; for $r=2$ the argument of Theorem~\ref{thm:caps:higher} replaces Theorem~\ref{thm:tri:main}, with Proposition~\ref{prop:tri:affine} in place of Lemma~\ref{lem:tri:peaks}.}
\begin{introtheorem}\label{thm:intro:A}
Let $K$ be a compact convex body of finite dimension whose face lattice is isomorphic to the lattice of
subspaces of a projective space of dimension $r\ge2$ in which every line has at least three points. Then $K$
is affinely isomorphic to the Hermitian model $\St_{r+1}(\DD)$, the trace-one section of the cone of positive Hermitian matrices of
order $r+1$ over $\DD=\R,\C,\HH$ or, only when $r=2$, $\DD=\OO$. Here positive means positive semidefinite in
the associative cases and, over $\OO$, lying in the closed cone generated by squares. The relative boundary of
each face corresponding to a line is a sphere of dimension $d=\dim_\R\DD\in\{1,2,4,8\}$, and
$\dim K=r+d\,r(r+1)/2$.
\end{introtheorem}

Theorems~\ref{thm:tri:main} and~\ref{thm:caps:higher} prove the cases $r=2$ and $r\ge3$ respectively.
In every case the positive elements are precisely the squares of Hermitian matrices (Lemma~\ref{lem:setup:herm}\,(i)).
Neither proof assumes smoothness, symmetry or a coordinate algebra. Both construct a multiplication
from the faces and explain why the octonionic case stops at the plane. The first step uses convexity,
incidence and the topology of the lines (Theorem~\ref{thm:setup:lnt}). Every line face has, in its affine
hull, a unique supporting hyperplane at each extreme point. Within each projective plane, linear maps
induce the projections of one line onto another from a point off both (Section~\ref{sec:proj}).

This first step also gives a route through existing classifications. In the plane case the projectivized
extreme rays satisfy the axioms of a Veronesean cap (Proposition~\ref{prop:caps:axioms}), so the classification
of Krauss, Schillewaert and Van Maldeghem~\cite[\S2, pp.~821--823]{KSVM2015} identifies them projectively.
In higher dimension the same holds with the classification of De Schepper, Krauss, Schillewaert and Van
Maldeghem~\cite{DSKSVM2019}, once the dimension count in the proof of Theorem~\ref{thm:caps:higher} is
available. Lemma~\ref{lem:setup:herm}\,(iii) and Proposition~\ref{prop:tri:affine} then turn a projective
identification into an affine one. The direct proofs use neither classification.

The restriction to the plane for octonions is classical. Desargues' axiom holds in every projective space of dimension at
least three, and every such space comes from a skew field, an associative ring in which every nonzero element
is invertible, so octonionic projective spaces exist only up to dimension two~\cite[\S1, p.~3,
\S3, pp.~18--19]{Baez2002}\,\cite[Week~145, p.~303]{BaezFindsIII}.

For a body of positive dimension, two incidence conditions leave one more possibility.
Every midpoint of distinct extreme points lies on the boundary and every two distinct maximal proper
faces meet in a single point exactly when the faces form a projective plane or the body is a pyramid
over a compact convex body of positive dimension whose relative boundary consists of extreme points
(Proposition~\ref{prop:setup:pyramid}).

\begin{figure}[t]
\centering
\definecolor{pfaccent}{gray}{0}
\tikzset{
  pf/.style={line cap=round,line join=round,font=\small,>={Latex[length=4.6pt,width=3.6pt]}},
  pf edge/.style={line width=0.8pt},              pf thin/.style={line width=0.4pt},              pf sight/.style={line width=0.4pt,black!45},    pf face/.style={draw=black!65,line width=0.4pt,fill=black!8},  pf move/.style={pfaccent,line width=1.3pt,>={Latex[length=6pt,width=4.8pt]},->,shorten >=2.6pt,shorten <=2.6pt}, pf ray/.style={pfaccent,line width=1.3pt},
  pf pt/.style={circle,fill=black,inner sep=0pt,minimum size=3.3pt},
  pf apt/.style={pf pt,fill=pfaccent,minimum size=5.1pt,outer sep=-0.7pt},
  pf opt/.style={circle,draw=pfaccent,fill=white,line width=0.6pt,inner sep=0pt,minimum size=3.3pt},
  pf gpt/.style={pf pt,fill=black!45,minimum size=2.6pt},
}
 \begin{tikzpicture}[pf]
\def\s{5.0}\def\b{0.42}
  \coordinate (e1) at (0,0);
  \coordinate (e2) at (\s,0);
  \coordinate (e3) at ({\s/2},{0.8660*\s});
  \draw[pf face] ($(e1)!0.5!(e2)$) ellipse [x radius=\s/2,y radius=\b];
  \draw[pf face,rotate around={60:($(e1)!0.5!(e3)$)}] ($(e1)!0.5!(e3)$) ellipse [x radius=\s/2,y radius=\b];
  \draw[pf face,rotate around={-60:($(e2)!0.5!(e3)$)}] ($(e2)!0.5!(e3)$) ellipse [x radius=\s/2,y radius=\b];
  \coordinate (sx) at ($(e1)!0.62!(e3)$);
  \coordinate (ty) at ($(e2)!0.45!(e3)$);
  \coordinate (p) at (intersection of e2--sx and e1--ty);
  \coordinate (m) at (intersection of e3--p and e1--e2);
  \draw[pf thin] (e2)--(sx) (e1)--(ty);
  \draw[pf sight] (e3)--(p);
  \draw[pf edge] (e1)--(e2)--(e3)--cycle;
  \draw[pf move,shorten <=3.2pt] (p)--(m);
  \node[pf pt,label={[label distance=1pt]above:$e_3$}] at (e3) {};
  \node[pf pt,label={[label distance=1pt]below left:$e_1$}] at (e1) {};
  \node[pf pt,label={[label distance=1pt]below right:$e_2$}] at (e2) {};
  \node[pf pt] at (sx) {};
  \node[pf pt] at (ty) {};
  \node[pf pt] at (p) {};
  \node[pf apt] at (m) {};
  \node[anchor=east] at ($(sx)+(150:0.52)$) {$x\in X$};
  \node[anchor=west] at ($(ty)+(30:0.52)$) {$y\in Y$};
  \node[anchor=north,text=pfaccent] at ($(m)+(0,-0.5)$) {$\mu(x,y)\in Z$};
\draw[->,line width=0.5pt] (6.15,2.3) -- node[above] {$\Phi$} (7.55,2.3);
  \node[font=\footnotesize,align=center] at (6.85,1.55) {$x\mapsto u$\\ $y\mapsto \bar v$\\ $z\mapsto w$};
  \begin{scope}[xshift=8.85cm,yshift=1.25cm]
    \def\u{1.05}
    \foreach \i in {1,2,3} \foreach \j in {1,2,3}
      \coordinate (m\i\j) at ({(\j-1)*\u},{(3-\i)*\u});
    \draw[pf sight] (m11)--(m12)--(m22)--(m23)--(m33) (m12)--(m13)--(m23);
    \foreach \q/\t in {m11/a_1,m12/w,m13/u,m22/a_2,m23/v,m33/a_3}
      \node[fill=white,inner sep=2.5pt] at (\q) {$\t$};
    \foreach \q/\t in {m21/\bar w,m31/\bar u,m32/\bar v}
      \node[black!50] at (\q) {$\t$};
    \draw[line width=0.5pt] (-0.47,{2*\u+0.4}) to[bend right=12] (-0.47,-0.4);
    \draw[line width=0.5pt] ({2*\u+0.47},{2*\u+0.4}) to[bend left=12] ({2*\u+0.47},-0.4);
    \node at (\u,-1.2) {$q_Z(\mu(x,y))=q_X(x)\,q_Y(y)$};
  \end{scope}
\begin{scope}[yshift=-1.85cm]
    \draw[pf thin] (-0.75,0.36)--(12.15,0.36);
    \draw[pf thin] (-0.75,-1.86)--(12.15,-1.86);
    \foreach \i/\d/\D/\n in {0/1/\R/5,1/2/\C/8,2/4/\HH/14,3/8/\OO/26}{
      \node at ({8.4+1.1*\i},0) {$\d$};
      \node at ({8.4+1.1*\i},-0.5) {$\D$};
      \node at ({8.4+1.1*\i},-1.0) {$S^{\d}$};
      \node at ({8.4+1.1*\i},-1.5) {$\n$};}
    \node[anchor=west] at (-0.75,0) {by Hurwitz's theorem, $d=\dim X=\dim Y=\dim Z$ is};
    \node[anchor=west] at (-0.75,-0.5) {the matrix entries lie in $\DD=$};
    \node[anchor=west] at (-0.75,-1.0) {the relative boundary of each line face is a sphere};
    \node[anchor=west] at (-0.75,-1.5) {the body has dimension $3d+2=$};
  \end{scope}
\end{tikzpicture} \par
\caption{A triangle of extreme points and the matrix it becomes. The dots represent extreme points and the strokes show incidence schematically.
The shaded regions are the three line faces through pairs of vertices. Place the body at height one.
In the cone of nonnegative multiples of its points, $a_i$ is the coordinate along $e_i$. The spaces $X,Y,Z$
hold the $d$ remaining directions of the respective sides $e_1e_3,e_2e_3,e_1e_2$.
Join the points with coordinates $x$ and $y$ to the opposite vertices and scale their meeting point
to $a_3=1$. Projection from $e_3$ onto the third side preserves the coordinate $z=\mu(x,y)$
(Proposition~\ref{prop:tri:chart}). The linear map $\Phi$ of Theorem~\ref{thm:tri:algebra} takes the
vertex coordinates to the diagonal. The thin lines link each off-diagonal entry above it to the two
vertices of its side. Taking $y$ to $\bar v$ puts the product $w=u\bar v$ in position $(1,2)$.
The norm identity under the matrix is Proposition~\ref{prop:tri:norm}.}
\label{fig:front}
\end{figure}

In a projective plane of faces, two line faces are compared by a \emph{perspectivity}. Choose an extreme point
$p$ on neither line. Join $p$ to a point of the first line by the line face through both, and take the point
where it meets the second line. A linear isomorphism of the cones over the two line faces induces this map on
rays (Propositions~\ref{prop:proj:linear} and~\ref{prop:proj:smooth}), but the image of a normalized
point may need rescaling.

In Figure~\ref{fig:front}, $z=\mu(x,y)$ is bilinear when $a_3=1$. Where $a_1>0$, divide all coordinates
by $a_1$. Now $y/a_1$ is bilinear in $x/a_1,z/a_1$, so clearing denominators expresses $a_1y$
bilinearly in $x,z$ (Figure~\ref{fig:tri:chart}). Fixing $y\ne0$ and substituting $z=\mu(x,y)$
gives $a_1$ as a quadratic form in $x$. Rescaling on the third side gives the norm identity
(Proposition~\ref{prop:tri:norm}).

Choosing a unit vector in each of $X,Y$ turns $\mu$ into a multiplication on $Z$.
Hurwitz's bound on the dimension of such
algebras~\cite{Hurwitz1898} and the classification of the real unital algebras with a multiplicative positive
definite quadratic form~\cite[\S1.1, Theorem~1, p.~5]{Baez2002} leave four possibilities, and Theorem~\ref{thm:tri:algebra} gives the isomorphism of cones
(Figure~\ref{fig:front}). Lemma~\ref{lem:tri:peaks} chooses a triangle for which this isomorphism takes the
original normalization to the trace. With a fourth point outside the plane of the first three, agreement
between the planes forces associativity.

For faces $F$ and $G$ write $F\vee G$ for the smallest face containing both and $F\wedge G=F\cap G$. The face
lattice is \emph{modular} if $F\subseteq H$ implies $F\vee(G\wedge H)=(F\vee G)\wedge H$. The
\emph{length} of the lattice is the number of strict inclusions in a longest chain of faces. Call $K$ the
\emph{free join} of nonempty faces $F_1,\dots,F_m$ if $K$ is the convex hull of their union and the spans of the
cones over them form a direct sum. This sum is then the span of the cone over $K$, since the cone over the convex
hull of a union of convex sets is the sum of the cones over them. Combining Theorem~\ref{thm:intro:A} with Barker's splitting of cones and Birkhoff's decomposition of lattices gives
Corollary~\ref{cor:caps:modular}.

\leannote{route}{\leandecl{Global.modularIffFreeJoin}; two distinct extreme points are grouped together when the smallest face containing both contains a third; the factors are the faces generated by the resulting classes, and exposing functionals separate their spans. This replaces Barker's splitting theorem and Birkhoff's decomposition.}
\begin{introtheorem}\label{thm:intro:B}
The face lattice of a nonempty compact convex set $K$ in a finite-dimensional real affine space is modular if and
only if $K$ is the free join of faces, each of which is a point, a compact convex body of dimension at least two
whose relative boundary consists of extreme points (a strictly convex body), or one of the bodies of Theorem~\ref{thm:intro:A}.
\end{introtheorem}

The bodies of Theorem~\ref{thm:intro:A} are familiar from quantum theory. The body $\St_n(\C)$ is the set of density
matrices of a quantum system with $n$ levels, $\St_n(\R)$ and $\St_n(\HH)$ are its real and quaternionic
analogues, and $\St_3(\OO)$ is the state space of the Albert algebra $\Herm_3(\OO)$ (Definition~\ref{def:setup:state}), the exceptional Jordan
algebra. Together with a point and the Euclidean balls of dimension at least two, these are, up to affine
isomorphism, the state spaces of the simple finite-dimensional formally real (Euclidean) Jordan algebras, by the
classification of Jordan, von Neumann and Wigner~\cite{JvNW1934,FarautKoranyi1994}. For state spaces of
Jordan algebras see Alfsen and Shultz~\cite{AlfsenShultz1978}.

There is a second way to recognize the bodies $\St_3(\DD)$. Read $K$ as a state space, its extreme points
as pure states and affine functions $f$ with values in $[0,1]$ on $K$ as outcome probabilities.
If $f$ vanishes somewhere on $K$ but not everywhere, its zero set in $\aff K$ is a supporting hyperplane.
The pure states on it make the outcome impossible.
This is Mielnik's reading of counters as affine functionals, blind to the states where they vanish and
responding to a mixture as the mixture of their responses~\cite[pp.~2--3]{Mielnik2012}. In Buffenoir's
qualitative counterpart a mixture receives the meet of the verdicts on its components, so a test is negative with
certainty on a mixture exactly when it is on every component~\cite[\S2.2, Axiom~1, Eq.~(15), p.~10]{Buffenoir2021}.
The main hypothesis below is that any two sufficiently close distinct pure states make some nonzero
outcome impossible. At a relative interior point $c$ such an $f$ has $f(c)>0$, so $f/f(c)$ has the same
zeros, though its values can exceed one.

\leannote{route}{\leandecl{Supports.nearbySupports}; see the note at Theorem~\ref{thm:out:smooth}.}
\begin{introtheorem}\label{thm:intro:C}
Let $K$ be a compact convex body of finite dimension, $c$ a point of its relative interior and $\mathcal E$ the set
of affine functions on the affine hull of $K$ that are nonnegative on $K$, take the value one at $c$ and vanish at
two or more distinct extreme points. Suppose that the extreme points of $K$ form a compact connected embedded
$C^2$ submanifold $M$ of positive dimension, without boundary, that every two distinct points of $M$ sufficiently
close to each other are common zeros of some member of $\mathcal E$, and that $\mathcal E$ is a compact embedded
$C^1$ submanifold of the space of affine functions, without boundary, all of whose components have the same
dimension. Then $K$ is affinely isomorphic to $\St_3(\DD)$ for one of $\DD=\R,\C,\HH,\OO$, and
$\dim M=\dim\mathcal E=2\dim_\R\DD$. Each of these four bodies satisfies the hypotheses, for every $c$.
\end{introtheorem}

This is Theorem~\ref{thm:out:smooth}, where closeness is made precise by a neighbourhood of the diagonal in
$M\times M$. There is a dual description of $\mathcal E$.
Write a normalized supporting functional as $e(y)=1-\ell(y-c)$. Then $\ell$ is on the boundary of the polar of $K-c$.
By polarity, the supporting hyperplanes there have equations $\lambda(y-c)=1$ in the variable $\lambda$, one for each $y\in K$ with $e(y)=0$.
Thus $\mathcal E$ corresponds to the boundary points of the polar with more than one supporting hyperplane, since a nonsingleton face contains at least two extreme points.

For the three nonreal models second derivatives also suffice. The second fundamental form of $M$ at
$p$ has \emph{type $\DD$} if, in suitable linear coordinates $\DD^2$ on the tangent space and $\Herm_2(\DD)$ on the
space spanned by its values, it sends $(x,x)$ to $xx^*$ (Section~\ref{sec:chords}). This is the second fundamental
form of the extreme points of $\St_3(\DD)$.

\leannote{formal}{\leandecl{Rigidity.secondForm}.}
\begin{introtheorem}\label{thm:intro:D}
Let $\DD$ be $\C$, $\HH$ or $\OO$. Let $K$ be a compact convex body of finite dimension whose extreme points form a
compact connected embedded $C^2$ submanifold $M$ of its affine hull, without boundary. If the second fundamental
form of $M$ has type $\DD$ at every point, then $K$ is affinely isomorphic to $\St_3(\DD)$.
\end{introtheorem}

This is Theorem~\ref{thm:chords:main}. No third derivative is assumed: the hypothesis gives an overdetermined elliptic system
of second order for the local graphs of $M$, and its $C^2$ solutions are smooth (Lemma~\ref{lem:chords:regularity}).
When $M$ has dimension greater than two, Corollary~\ref{cor:chords:pencil} gives two conditions at each extreme
point, on the Hessians of the affine functions vanishing to first order there, that imply type $\DD$. On a
surface, the real case, these pointwise conditions hold for a body not affinely isomorphic to $\St_3(\R)$
(Example~\ref{ex:out:real}).

Section~\ref{sec:setup} sets up the incidence conditions and the quoted results. Sections~\ref{sec:proj}
to~\ref{sec:caps} prove Theorems~\ref{thm:intro:A} and~\ref{thm:intro:B}, Sections~\ref{sec:out}
and~\ref{sec:chords} prove Theorems~\ref{thm:intro:C} and~\ref{thm:intro:D}, and Section~\ref{sec:ex} gives examples
separating the conditions of Proposition~\ref{prop:out:pointwise} and several hypotheses of
Theorems~\ref{thm:intro:C} and~\ref{thm:intro:D}. Section~\ref{sec:disc} extends Theorem~\ref{thm:intro:A} to closed convex
sets with the same face lattice, up to a product with a linear space, and states open questions.
The Lean package covers Theorems~\ref{thm:intro:A}--\ref{thm:intro:D} and all 47 numbered items, including the definitions and examples (Appendix~\ref{app:formalization}).
Where the margin notes indicate a different route, as for Theorems~\ref{thm:intro:A} and~\ref{thm:intro:B}, Lean proves the statement by a different argument.

\subsection{Relation to earlier work}\label{sec:intro-earlier}
Barker asked which cones have modular face lattices, showed that a closed pointed cone in its span splits as a direct sum
along any product decomposition of its face lattice, and called the case of length three, height three in his terms, wide
open~\cite[Problem, p.~269; Theorem~2.A.23, pp.~274--275; Lemma~2.A.24 and the following paragraph,
p.~275]{Barker1981cones}. He treated part of the self-dual case of length three~\cite[Theorem~2.A.25,
p.~276]{Barker1981cones}. Theorem~\ref{thm:intro:A} settles that length for bodies that are not free joins of smaller faces, the indecomposable case.
Theorem~\ref{thm:intro:B} combines it with Barker's splitting and Birkhoff's decomposition of complemented
modular lattices of finite length~\cite{Birkhoff1948}.

Labardini-Fragoso, Neumann-Coto and Takane transferred the splitting to convex bodies~\cite[Lemma~1,
pp.~4338--4339]{LNT2012}. For projective planes of faces they found the dimensions and a face-preserving
homeomorphism in the Desarguesian cases, real, complex and quaternionic~\cite[Theorem~1, pp.~4341--4343]{LNT2012}, and in dimension five they
proved projective equivalence with $\St_3(\R)$~\cite[Theorem~2, p.~4347]{LNT2012}. Normalizing the cone as in Proposition~\ref{prop:tri:affine} gives affine isomorphism in that case.
Theorem~\ref{thm:tri:main} derives affine isomorphism for all four algebras from the incidence of the faces.
Their first two questions ask whether bodies of the same dimension can give different planes and whether
classical incidence determines the trace-one section of a Hermitian cone projectively~\cite[\S6, p.~4349]{LNT2012}.
Corollary~\ref{cor:caps:lnt} answers both for bodies whose whole face lattice is projective.
For the topological dimension restrictions see L\"owen and Grundh\"ofer--L\"owen~\cite[p.~108]{Loewen1983}\,\cite[as cited in \PFciteone{LNT2012}, p.~4342]{GrundhoeferLoewen1995}.
Non-Desarguesian compact planes such as the Moulton planes exist, so the dimensions alone do not imply the
identification~\cite{Salzmann1995}. For a recent use of the octonionic face lattice see Aubrun, La Piana and
M\"uller-Hermes~\cite[\S4.3, p.~15]{AubrunLaPianaMH2026}.

The closest result in projective geometry is the classification of Veronesean caps by Krauss, Schillewaert and
Van Maldeghem~\cite[\S2, pp.~821--823]{KSVM2015}. A Veronesean cap is a spanning point set with a family of subspaces, each meeting the set in an ovoid, subject to incidence and tangent axioms (Section~\ref{sec:proj}). They give coordinates by norms and products and
classify the caps projectively, including the four real division algebras. Proposition~\ref{prop:caps:axioms}
derives their axioms from the faces of a convex body. The proof here instead finds the multiplication directly
and carries the original section to the trace normalization. Mazzocca and Melone proposed axioms in the finite
case, and Thas and Van Maldeghem classified finite caps as quadric Veroneseans or admissible
projections~\cite[as cited in \PFciteone{ThasVanMaldeghem2004}, pp.~275--276]{MazzoccaMelone1984}\,\cite[Theorem~1.1, p.~276]{ThasVanMaldeghem2004}.
Related classifications cover embeddings whose line images lie in planes~\cite[Corollaries~7 and~8,
pp.~15--16]{Akca2012}, Hermitian caps~\cite[Theorem~2.5, p.~5]{SvM2012}\,\cite[\S4.4, pp.~831--832]{KSVM2015}, varieties of split
type~\cite[Main Result, pp.~9--10]{SvM2017} and higher projective dimensions over quadratic associative division
algebras, allowing projections~\cite[Main Result~1, \S2.3, p.~5]{DSKSVM2019}. Proposition~4.6 of De Schepper, Krauss, Schillewaert and Van Maldeghem, the case without projections, gives a second proof of Theorem~\ref{thm:caps:higher} (Section~\ref{sec:caps}).

Alfsen and Shultz~\cite[pp.~158, 160, Theorem~7.2 and Corollary~7.5, pp.~187--188]{AlfsenShultz1978} characterize finite-dimensional Jordan state spaces by two conditions. Each pair of extreme points, allowing coincidence, generates a norm-exposed face affinely isomorphic to a Hilbert ball. Every norm-exposed face is projective in their sense. In finite dimensions a norm-exposed face is the set of maximizers of an affine functional on $K$.
Araki characterized the state spaces of finite-dimensional formally real Jordan algebras by axioms on filters~\cite{Araki1980}.
The cones of squares of the formally real Jordan algebras are the homogeneous self-dual cones, by the theorem of
Koecher and Vinberg~\cite{Koecher1957,Vinberg1963}.
Barnum and Hilgert showed that spectral, strongly symmetric bodies are simplices or state spaces of simple
Euclidean Jordan algebras~\cite[Theorem~1.1, p.~3]{BarnumHilgert2020}.
A text on the complex case in an online repository starts from assumptions on perfectly distinguishable pure states,
among them that the states perfectly distinguishable from a pure state form a three-dimensional ball, with
reciprocity of minimal transition probabilities, and uses an earlier conditional classification~\cite[\S151,
Definition~151.1, Theorem~151.3 and Corollary~151.4, lines 1735--1847]{TrueTuring2026}.
For the metric approach see Wang on compact two-point homogeneous spaces, Hirzebruch on the primitive idempotents
of simple formally real Jordan algebras, and Niestegge on the transition probability~\cite[Theorem~VI,
p.~188]{Wang1952}\,\cite[Satz~2.3 and the following Korollar, p.~346]{Hirzebruch1965}\,\cite[\S4, Theorems~1
and~2, pp.~5--6]{Niestegge2026}.

Kuiper constructed tight embeddings of the four planes in dimension $3d+2$ and proved a bound on the ambient
dimension that these examples attain~\cite[Lemmas~1 and~2, pp.~215, 217, Theorem~5A and Remark, p.~231]{Kuiper1970}.
His later survey states rigidity results for the real and complex planes~\cite[Theorems~4.1 and~4.3]{Kuiper1997}
and the dimension bound~\cite[Theorem~5.7]{Kuiper1997}. For surfaces the equality case is Kuiper's~\cite{Kuiper1962}; Tai proved that the standard embeddings are
tight~\cite{Tai1968}, and Little and Pohl studied tight immersions of maximal codimension~\cite{LittlePohl1971}.
Niebergall and Thorbergsson identified all four in the equality case, for substantial tight
immersions of compact manifolds of dimension $2k$ that are $(k-1)$-connected but not $k$-connected~\cite[Theorem,
p.~1]{NT1997}. Their proof passes through a local statement for smooth submanifolds: a piece of a substantial
submanifold of dimension $2k$ in projective space of dimension $3k+2$ whose second fundamental form has Kuiper's
normal form and whose refined third fundamental form vanishes is projectively equivalent to a piece of a standard
embedding. They carry this out for $k=2$ and sketch it for $k=4,8$~\cite[p.~3 and \S3]{NT1997}.
Theorem~\ref{thm:intro:D} assumes class $C^2$ and no condition of third order. The differential argument concerns $M$.
The equality $K=\operatorname{conv}M$ identifies the affine hull of $K$ in Lemma~\ref{lem:chords:reduction} and recovers the cone in Lemma~\ref{lem:out:centre}.

Cartan classified the isoparametric hypersurfaces in spheres with three distinct
principal curvatures as tubes around the four Veronese embeddings~\cite{Cartan1939}, and Knarr and Kramer gave a
new proof through compact projective planes~\cite[\S2 and Theorem~3.8, p.~200]{KnarrKramer1995}. The Veronese
embeddings have parallel second fundamental form for the induced connections~\cite[Theorem~3.6]{KnarrKramer1995},
and Ferus classified the extrinsically symmetric submanifolds of Euclidean space, which are those with this
property~\cite{Ferus1980}. Lemma~\ref{lem:chords:parallel} obtains, from the type alone, tangent and normal
connections, not the induced ones, for which the second fundamental form is parallel. The Hessians in Section~\ref{sec:out} give symmetric Clifford systems in the sense of
Ferus, Karcher and M\"unzner~\cite[Definition~3.2, p.~5 of the translation]{FKM1981}, and the corresponding complex projective models are
Zak's Severi varieties~\cite{Zak1993}. Landsberg obtained a Clifford module from the projective second
fundamental form of a complex variety under tangential and Gauss-map hypotheses~\cite[Theorem~6.26,
p.~15]{Landsberg1996}.

Landsberg proved projective rigidity for the Segre, Grassmannian and Cayley models in the analytic category, with
a local smooth version when the hypotheses hold on a neighbourhood. He singles out the normalization over the reals
in the Cayley case for a further check~\cite[Theorems~1--3, pp.~190--191, and the paragraph after
Theorem~5]{Landsberg1999}. Hwang and Yamaguchi gave a criterion by fundamental forms in the holomorphic setting,
with a cohomological proof~\cite[Theorems~1--2, pp.~1--2, Propositions~7--8, pp.~8--10]{HwangYamaguchi2003}.
Doubrov, Machida and Morimoto give a local rigidity criterion for embeddings of constant symbol, under the
vanishing of a cohomology group~\cite[\S2.3, Definition~3.1, pp.~7--8, Theorem~6.4 and Propositions~6.5--6.6,
pp.~35--36]{DMM2021}. Section~\ref{sec:chords} starts instead from a real embedded manifold of class $C^2$ whose second fundamental form has type $\DD$ at every point.

For a compact convex body of finite dimension, Theorems~\ref{thm:tri:main} and~\ref{thm:caps:higher}
use only the face lattice to obtain affine isomorphism. Theorems~\ref{thm:out:smooth}
and~\ref{thm:chords:main} make no assumption on the face lattice. They use regularity together
with incidence of supporting hyperplanes or the prescribed second fundamental form, respectively.
 \section{Projective planes of faces and quoted results}\label{sec:setup}

Recall that a convex body is a nonempty compact convex set in a finite-dimensional real affine space. Its dimension is
that of its affine hull, so a single point is a convex body of dimension zero. Let $K$ be a convex body of dimension $N$.
A face of $K$ is a convex subset $F\subseteq K$ that contains both endpoints of every segment in $K$
with an interior point in $F$. The faces, including $\emptyset$ and $K$, are ordered by inclusion. The meet
$F\wedge G$ is $F\cap G$, and the join $F\vee G$ is the smallest face containing $F$ and $G$. The singleton faces
are the extreme points. Write $M=\ext K$. In incidence statements a point means a member of $M$.
The relative interior and the relative boundary $\bd F$ of a convex set $F$ are taken in its affine hull.
A convex body of positive dimension is \emph{strictly convex} if its relative boundary consists of extreme points.

Place $\aff K$ at $\eta=1$ in a real vector space $V$ of dimension $N+1$, with $\eta$ linear.
For a subset $S\subseteq V$ the conic hull $\cone S$ is the set of finite sums of nonnegative multiples of
elements of $S$. For convex $K$ the cone $C=\cone K$ consists of the nonnegative multiples of elements of $K$.
It is closed because $\eta(tk)=t$ and $K$ is compact, and \emph{pointed}, $C\cap(-C)=\{0\}$, because $\eta>0$ on
$C\setminus\{0\}$.
For a nonempty face $F$ put $E_F=\spn F$ and $C_F=\cone F$.
Extending a segment from an element of $K\cap\aff F$ past a relative interior point of $F$ shows
$K\cap\aff F=F$, so every face is closed. Since $E_F$ meets $\{\eta=1\}$ in $\aff F$, also $C_F=C\cap E_F$.

\leannote{stronger}{\leandecl{exposeCoatom}; for every convex $K$.}
\begin{lemma}\label{lem:setup:exposed}
Every nonempty maximal proper face $L$ admits a linear functional $h_L\ge0$ on $C$ with
$C\cap\ker h_L=C_L$.
\end{lemma}
\begin{proof}
A relative interior point $y$ of $L$ lies in $\bd K$ since $L$ is a proper face.
Take a supporting hyperplane of $K$ in $\aff K$ at $y$. For $x\in L$, extend the
segment from $x$ past $y$ inside $L$. The hyperplane contains $y$, so it contains both ends, and hence all of $L$.
It meets $K$ in a proper face containing $L$, which is $L$ by maximality. Its affine defining function on
$\{\eta=1\}$ extends uniquely to a linear functional on $V$.
\end{proof}

Such an $h_L$ is an \emph{exposing functional} of $L$. A face is \emph{exposed} if it is the intersection of $K$
with a supporting hyperplane, or is $K$ or $\emptyset$.

\begin{definition}\label{def:setup:plane}
The faces of $K$ form a \emph{projective plane} if, besides $\emptyset$ and $K$, they are
singletons from $M$ and maximal proper faces $L$, called line faces.
The points $M$ and the \emph{lines} $M\cap L$ must form a nondegenerate projective plane.
Two distinct points determine one line, two distinct lines meet in one point,
each line contains at least three points and there are at least two lines.
\end{definition}

Equivalently, the face lattice is isomorphic to the lattice of subspaces of a projective plane in which every
line has at least three points, the case $r=2$ of Theorem~\ref{thm:intro:A}.

The line face is the convex body $L$, and its line is the set $M\cap L$ of its extreme points. Each face is
compact, so it is the convex hull of its extreme points, and the conditions above are conditions on the face
lattice. For distinct points $p,q$ write $pq$ for the line face containing them.

Subsets $S$ and $S'$ of the sections at $\eta=1$ and $\eta'=1$ in real vector spaces $V$ and $V'$ are
\emph{projectively equivalent} if a linear isomorphism $V\to V'$ maps the lines $\R s$, $s\in S$, onto the lines
$\R s'$, $s'\in S'$. Affinely isomorphic bodies are projectively equivalent, since an affine isomorphism of the
sections extends to a linear isomorphism of the vector spaces.

\subsection{Two incidence conditions and pyramids}

In a projective plane of faces, midpoints of distinct points lie in a line face, and two distinct line faces
meet in a point. The compactness argument below adapts that of
Labardini-Fragoso, Neumann-Coto and Takane for modular lattices~\cite[Lemmas~4--5, pp.~4341--4342]{LNT2012}.

A \emph{pyramid} over a compact convex body $B$, its base, is the convex hull of $B$ and one point outside $\aff B$, its apex.

\leannote{formal}{\leandecl{midpointMeetIff}.}
\begin{proposition}\label{prop:setup:pyramid}
Let $N>0$. Suppose \textup{(a)} every midpoint of distinct points of $M$ lies in $\bd K$
and \textup{(b)} distinct maximal proper faces meet in a singleton.
Then the faces form a projective plane or $K$ is a pyramid over a compact convex body of positive dimension
whose relative boundary consists of extreme points. Conversely both kinds of body satisfy \textup{(a)} and \textup{(b)}.
\end{proposition}
A segment is strictly convex of dimension one, so a triangular region is a pyramid over a segment.
\begin{proof}
\emph{The member through two points.}
Give the family $\mathcal B$ of maximal proper faces, called members in this proof, the Hausdorff metric.
A supporting hyperplane at a boundary point cuts out a proper face containing it. A strictly larger face has
strictly larger dimension, so every proper face lies in a member of $\mathcal B$.
For distinct $p,q\in M$ the midpoint lies in a member by (a), and this member contains $p$ and $q$. By (b) it is
the unique member $pq$ containing both. No member contains all of $M$, since $K=\operatorname{conv}M$. Joining $p$
to a point outside $pq$ gives a second member through $p$, so every point lies in two or more members. A member
$L$ with $M\cap L=\{p\}$ would be $\{p\}$, strictly inside $pq$ for any $q\ne p$. So each member contains at least
two points.

\emph{Compactness.}
By Blaschke selection every sequence in $\mathcal B$ has a subsequence converging to
a compact nonempty convex subset $F$ of $\bd K$. A supporting hyperplane at a relative interior point of $F$
contains $F$, as in Lemma~\ref{lem:setup:exposed}, so $F$ lies in some $L\in\mathcal B$. For each $q\in M\cap L$
take another member through $q$.
It meets each member of the subsequence, by (b) for members distinct from itself. Hence it meets $F$, necessarily at $q$.
Thus $F$ contains $M\cap L$, so $F=L$, proving compactness.

If $p_j\in M$ tends to $p$, pass to a limit $L$
of members through $p_j$. Fix $s\in M\setminus L$, so $s\ne p_j$ for all large $j$, and pass to a limit of the
members $p_js$. This limit contains $p$ and $s$, so it meets $L$ in the face $\{p\}$, and $p$ is extreme.
Thus $M$ is closed. Compactness and uniqueness give
continuity of join and meet on distinct pairs and of the unique member $L_x$ containing
$x\in U=\bd K\setminus M$.

\emph{Strict convexity.}
Suppose $y\in U$ lies in $\bd L$ for $L=L_y$. Take a supporting affine function $h\ge0$ of $L$ in $\aff L$ with
$h(y)=0$. It is positive at some $q\in M\cap L$, since $L$ is the convex hull of $M\cap L$. Take another member
$H$ through $q$. Then $y\notin H$, and on $U\setminus H$ set
\[
z(x)=L_x\cap H,\qquad f(x)=(x+z(x))/2 ,
\]
identifying singleton meets with their points. The midpoint $f(x)$ lies in $L_x$ and is not extreme.
It is outside $H$, since $H$ is a face and $x\notin H$. Thus $f$ maps $U\setminus H$ into itself and
$L_{f(x)}=L_x$. It is continuous and injective, with $x=2f(x)-z(f(x))$. The set $U\setminus H$ is open
in the boundary sphere since $M$ and $H$ are closed, so the image of $f$ is open by invariance of domain.

Since $f$ preserves the member containing $x$, it can reach $L$ only from $L$, where
$z(x)=q$ and $h(f(x))=(h(x)+h(q))/2\ge h(q)/2$. Equality holds at $f(y)$. Yet the segment from
$f(y)$ towards $y$ lies in $L\cap U$ and has smaller $h$ arbitrarily close to $f(y)$, contradicting
openness. Thus $\bd L=M\cap L$ for every member.
So every member is strictly convex, and its nonempty proper faces are singletons.

\emph{Plane or pyramid.}
If every member contains at least three points, the faces form a projective plane, since the nonempty proper
faces are then the points and the members.
Suppose instead that $pq$ has only $p,q$ as extreme points, and
take $s\in M\setminus pq$. Every member through $s$ meets $pq$, so $M\subset ps\cup qs$.
If both $ps$ and $qs$ had a third point, the member joining those two points would meet $pq$ at $p$
or $q$. In the first case it would be $ps$, putting the third point of $qs$ in $ps\cap qs=\{s\}$.
The second case is symmetric. Thus, up to exchange, $M\subset\{p\}\cup qs$, and $K$
is the pyramid over $qs$ with apex $p$, which lies outside $\aff(qs)$ since $K\cap\aff(qs)=qs$.

Conversely a pyramid of the stated kind has as maximal proper faces its base and the segments joining base extreme points
to the apex, since every face containing an interior point of
a segment from the base to the apex contains both ends. These segments
are exposed, by extending supporting functionals of the base by zero at the apex. This gives (a) and (b), as does
plane incidence.
\end{proof}

Condition (a) says that $M$ is weakly $2$-neighborly in $\aff K$ in the sense of Leroux and
Rademacher~\cite[\S4.3.3, Definition~4.20, p.~17]{LerouxRademacher2021}, since a supporting hyperplane through the
midpoint of two points contains both. The segment joining them need not be a face. The incidence part of the
last step is the description of degenerate projective planes, as stated by Gill, Helfgott and Rudnev, in which all points
lie on one line or all but one do~\cite[\S2.2, Lemma~2.1, p.~4]{GillHelfgottRudnev2012}. A proper face excludes
the first case, and the convex argument is still needed to recover the pyramid and to show that its base is
strictly convex.

\subsection{The lines are spheres of a common dimension}

\leannote{route}{\leandecl{planeTopology}; in the dimension count, continuous injections between open sets in both directions replace the homeomorphism.}
\begin{quoted}[Labardini-Fragoso, Neumann-Coto, Takane]\label{thm:setup:lnt}
In a projective plane of faces the points and line faces form compact spaces with
continuous join and meet on distinct pairs. The lines $\bd L=M\cap L$ are topological spheres
of a common dimension $d\ge1$, and $N=3d+2$~\cite[Lemmas~4--5, pp.~4341--4342, and proof of Theorem~1,
pp.~4342--4343]{LNT2012}.
\end{quoted}

The proof of Proposition~\ref{prop:setup:pyramid} also gives compactness, continuity of join and meet, and $\bd L=M\cap L$.
Radial projection from a relative interior point of $L$ maps $\bd L$ homeomorphically onto a sphere of dimension $\dim L-1$, positive since $L$ has at least three extreme points.
These dimensions agree because, for line faces $B,B'$ and a point $p$ on neither, the map $x\mapsto px\wedge B'$ from $M\cap B$ to
$M\cap B'$ is a bijection, continuous in both directions by the continuity of join and meet.

The dimension count follows from the other assertions. Each line face has dimension $d+1$, since its relative
boundary is a $d$-sphere. Fix a line face $B_0$, a point $p\in M\setminus B_0$ and an affine basis
$z_0,\dots,z_{d+1}$ of $\aff B_0$ in $\bd B_0$. For a line face $B$ missing $p$ let $z_i(B)$ be the point where
$B$ meets $pz_i$. Since $pz_0$ and $pz_1$ meet only at $p$, the map $B\mapsto(z_0(B),z_1(B))$ identifies these
faces, an open set of line faces, with the product of the punctured spheres $\bd(pz_i)\setminus\{p\}$,
$i=0,1$, with inverse given by join.

On a neighbourhood $W$ of $B_0$ the points $z_i(B)$ remain an affine basis
of $\aff B$. By the proof of Proposition~\ref{prop:setup:pyramid} the line face $L_x$ containing
$x\in\bd K\setminus M$ depends continuously on $x$. Where $L_x\in W$, inverting the Gram matrix of
$z_i(L_x)-z_0(L_x)$, $1\le i\le d+1$, gives continuous barycentric coordinates $\lambda(x)$ in the basis
$z_i(L_x)$. Requiring all of them to be positive selects a nonempty open subset of $\bd K$, which $x\mapsto(L_x,\lambda(x))$ maps
homeomorphically onto $W$ times the open $(d+1)$-simplex, with inverse $(B,\lambda)\mapsto\sum_i\lambda_iz_i(B)$.
As $\bd K$ is an $(N-1)$-sphere, invariance of dimension gives $N-1=2d+(d+1)$.

\subsection{Hurwitz's theorem and the Hermitian models}

Part (i) below is Hurwitz's theorem for $d\ge2$~\cite[p.~309, Eqs.~(1)--(2), pp.~312--314]{Hurwitz1898}, and the
case $d=1$ is immediate. In (ii), $\sqrt q$ is a multiplicative norm. The algebra therefore has no zero
divisors, and left and right multiplication by a nonzero element are injective, hence bijective in finite
dimension. The real
normed division algebras are $\R,\C,\HH,\OO$~\cite[\S1.1, Theorem~1, p.~5]{Baez2002}\,\cite{ConwaySmith2003}.
For composition and alternativity see also Albert~\cite[\S4, Lemma~4, pp.~168--169]{Albert1942}.

\leannote{formal}{(i) \leandecl{compositionDim}; (ii) \leandecl{unitalClassification}.}
\begin{quoted}[Hurwitz]\label{thm:setup:hurwitz}
\textup{(i)} If a bilinear map $\mu\colon X\times Y\to Z$ between real spaces of the same finite
dimension $d>0$ with positive definite quadratic forms satisfies $q_Z(\mu(x,y))=q_X(x)\,q_Y(y)$,
then $d=1,2,4$ or $8$.
\textup{(ii)} A nonzero finite-dimensional real algebra with a unit and a multiplicative positive definite
quadratic form, associativity not assumed, is isomorphic to one of $\R,\C,\HH,\OO$.
\end{quoted}

For $\DD=\R,\C,\HH,\OO$ a matrix $T$ over $\DD$ is \emph{Hermitian} if $T=T^*$, where $T^*$ is the conjugate
transpose. Let $\Herm_n(\DD)$ be the real space of Hermitian matrices of order $n$, with $n\le3$ when $\DD=\OO$.
It carries the Jordan product $S\circ T=(ST+TS)/2$ and the square $T^2=T\circ T$. Matrix products are taken in
the associative matrix algebra over $\R,\C,\HH$. Over $\OO$ matrix multiplication need not be associative. Besides Jordan products, only outer products $\xi\xi^*$, the products $DSD$ with a real diagonal matrix $D$ (proof of Proposition~\ref{prop:tri:affine}) and, in Sections~\ref{sec:out}
and~\ref{sec:chords}, real-linear operators on $\OO^2$ occur. A Hermitian $P$ is \emph{idempotent} if $P^2=P$.

\begin{definition}\label{def:setup:state}
For $\DD=\R,\C,\HH$ with $n\ge1$, or $\DD=\OO$ with $n=3$, let $\mathcal P_n(\DD)$
denote the positive cone in $\Herm_n(\DD)$, the positive semidefinite matrices in the associative
cases and the closed cone generated by squares for $\OO$. Its trace-one section $\St_n(\DD)$ is the
\emph{Hermitian model}, or \emph{model}, of order $n$ over $\DD$. Since the cone is self-dual for the pairing
$\tr(S\circ T)$~\cite{FarautKoranyi1994}, this pairing identifies $\St_n(\DD)$ with the state space of the Jordan
algebra $\Herm_n(\DD)$, the set of linear functionals nonnegative on the cone and equal to one at $I$.
\end{definition}

In the associative cases the faces of $\St_n(\DD)$ correspond to the right subspaces $W$ of $\DD^n$, through the
matrices with range in $W$. For $\OO$ they correspond to the empty set, the points and the
lines of the Cayley plane, and the whole plane~\cite[Lemmas~2--3, pp.~4339--4341]{LNT2012}\,\cite[\S3.4,
pp.~31--32]{Baez2002}.
Use the inner product $\langle S,T\rangle=\tr(S\circ T)$, the sum of the real inner products of
corresponding entries. Write $E_{ij}$ for matrix units, $\xi\xi^*$ for the matrix with entries
$\xi_i\bar\xi_j$, $\mathcal J_n(\DD)$ for the idempotents of trace one (the primitive idempotents) and
$\mathcal R_n(\DD)=\R\,\mathcal J_n(\DD)$ for all their real multiples, including zero.
For the spectral theorem on Euclidean Jordan algebras in general see Faraut and Kor\'anyi~\cite{FarautKoranyi1994}.

\leannote{route}{\leandecl{hermitianFacts}; in (iii) the identity theorem for real-analytic maps replaces the reduction to polynomials.}
\begin{lemma}\label{lem:setup:herm}
Let $\DD$ and $n$ be as in Definition~\ref{def:setup:state}, and $d=\dim_\R\DD$.
\begin{enumerate}[label=\textup{(\roman*)},nosep,leftmargin=*]
\item Every $T\in\Herm_n(\DD)$ is $g(\operatorname{diag}(t_1,\dots,t_n))$ with $t_i$ real and $g$ a Jordan
automorphism, a linear automorphism preserving $\circ$, that also preserves $\langle\,,\rangle$, $\tr$ and
$\mathcal P_n(\DD)$, with all $g(E_{ii})\in\mathcal J_n(\DD)$.
Here $T\in\mathcal P_n(\DD)$ if and only if all $t_i\ge0$. Hence
$\mathcal P_n(\DD)=\cone\mathcal J_n(\DD)$, the trace is positive on $\mathcal P_n(\DD)\setminus\{0\}$, and
$\St_n(\DD)$ is the convex hull of the compact set $\mathcal J_n(\DD)$.
\item A nonzero $x\in\Herm_n(\DD)$ lies in $\mathcal R_n(\DD)$ if and only if
\begin{equation}\label{eq:setup:minors}
x_{ii}x_{jj}=|x_{ij}|^2,\qquad x_{kk}x_{ij}=x_{ik}x_{kj}\qquad(1\le i,j,k\le n).
\end{equation}
The elements of $\mathcal J_n(\DD)$ are the matrices $\xi\xi^*/\tr(\xi\xi^*)$ with some $\xi_k=1$.
For $P,Q\in\mathcal J_n(\DD)$, $\langle I-P,Q\rangle=\tfrac12\|Q-P\|^2$. Hence $\langle I-P,\cdot\,\rangle\ge0$
on $\mathcal P_n(\DD)$, its zeros in $\mathcal P_n(\DD)$ form $\R_{\ge0}P$, and $\mathcal J_n(\DD)=\ext\St_n(\DD)$.
\item Let $n\ge2$. Then $\mathcal J_n(\DD)$ is a compact connected embedded submanifold of dimension $(n-1)d$,
covered by the $n$ charts $\{p_{ii}>0\}$, the $i$th parametrized by $\DD^{n-1}$ through
$\xi\xi^*/\tr(\xi\xi^*)$ with $\xi_i=1$. A nonempty open subset of one chart spans $\Herm_n(\DD)$, and a
linear map of $\Herm_n(\DD)$ taking it into $\mathcal R_n(\DD)$ takes $\mathcal R_n(\DD)$ into itself.
For $K$, $V$, $M$ and $C$ as above, if a linear isomorphism $A\colon V\to\Herm_n(\DD)$ maps the set of lines $\R p$, $p\in M$, onto the set of lines $\R P$,
$P\in\mathcal J_n(\DD)$, and $M$ is connected, then $A(C)$ or $-A(C)$ equals $\mathcal P_n(\DD)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) In the associative cases minimize $\zeta^*T\zeta$ on the unit sphere. Stationarity for the real inner
product gives $T\xi=\xi t$ with $t$ the minimum. The right subspace $\{\zeta:\xi^*\zeta=0\}$ is
invariant since $\xi^*T=t\xi^*$. Induction gives a unitary $U$ with $T=U\operatorname{diag}(t_i)U^*$, and
$g(S)=USU^*$ preserves the data since the real part of the trace is cyclic. Each $g(E_{ii})=u_iu_i^*$ for a
unit column $u_i$ is an idempotent of trace one, and positivity is read in this basis.
For $\OO$, every element is diagonalized by a Jordan automorphism, and these preserve the trace and the inner
product~\cite[Proposition~2.8.2, p.~56, Lemmas~2.2.1(2) and~2.2.4, pp.~33 and~35]{Yokota2009}; they preserve
squares, so $\mathcal P_3(\OO)$ and $\mathcal J_3(\OO)$. A diagonal matrix with entries $t_i\ge0$ is a square.
Conversely $(X^2)_{ii}=\sum_k|x_{ik}|^2\ge0$, so every element of $\mathcal P_3(\OO)$ has nonnegative diagonal.
In all cases $T=\sum t_ig(E_{ii})$ and $\tr T=\sum t_i$. Each idempotent is a square, hence positive.
The set $\mathcal J_n(\DD)$ is closed, and bounded since $\langle P,P\rangle=\tr P=1$.

(ii) Let $\xi_k=1$. The entries of $\xi$ lie in an associative subalgebra, over $\OO$ because the two
remaining entries generate one~\cite[\S1.1, p.~4, \S2.2, pp.~9--10]{Baez2002}. Thus
$(\xi\xi^*)^2=\tr(\xi\xi^*)\,\xi\xi^*$, so $\xi\xi^*/\tr(\xi\xi^*)\in\mathcal J_n(\DD)$, and $\xi\xi^*$
satisfies~\eqref{eq:setup:minors}. Conversely, if
$x\ne0$ satisfies~\eqref{eq:setup:minors}, then some $x_{kk}\ne0$ by the first identity. With $\xi_k=1$ and
$\xi_i=x_{ik}/x_{kk}$ both identities give $x=x_{kk}\,\xi\xi^*$. It remains to see that each
$P\in\mathcal J_n(\DD)$ satisfies~\eqref{eq:setup:minors}. In the associative cases $P=uu^*$ for a unit
column $u$ by (i), since $g$ preserves products. Over $\OO$ let $c_i=p_{ii}$. The diagonal of $P^2=P$ gives
$\sum_{j\ne i}|p_{ij}|^2=c_i(1-c_i)=c_i\sum_{j\ne i}c_j$. Adding two of these equations and subtracting the
third gives $|p_{ij}|^2=c_ic_j$. The entry $(i,j)$ gives $(1-c_i-c_j)p_{ij}=p_{ik}p_{kj}$ for $\{i,j,k\}=\{1,2,3\}$,
and $1-c_i-c_j=c_k$. The other cases of~\eqref{eq:setup:minors} are trivial or the first identity. Finally
$\langle I-P,Q\rangle=1-\langle P,Q\rangle=\tfrac12(\langle P,P\rangle-2\langle P,Q\rangle+\langle Q,Q\rangle)$.
By (i) this functional is nonnegative on the cone, and it vanishes on $\sum t_iQ_i$ with $t_i>0$ and
$Q_i\in\mathcal J_n(\DD)$ only if every $Q_i=P$. It exposes $P$ in $\St_n(\DD)=\operatorname{conv}\mathcal J_n(\DD)$.

(iii) By (ii) the $i$th chart has the inverse $P\mapsto(p_{ji}/p_{ii})_{j\ne i}$, the restriction of a
smooth map on the open set $\{x_{ii}>0\}$ of $\Herm_n(\DD)$, so the parametrization is an embedding. The
charts cover $\mathcal J_n(\DD)$ since the trace is one, and all contain $\xi\xi^*/n$ with every $\xi_j=1$,
so their union is connected. In the $i$th chart the entries of $\xi\xi^*$ are real polynomials of degree at most
two in the parameter. Multiplying a linear functional on the chart by $\tr(\xi\xi^*)$ therefore gives
a polynomial. For the identities~\eqref{eq:setup:minors} applied after a linear map, the multiplier is
$\tr(\xi\xi^*)^2$, since both identities are homogeneous of degree two. In either case vanishing on a
nonempty open set of parameters implies vanishing on the whole chart. Two charts overlap in a nonempty open set, so
this passes to every chart, hence to $\mathcal J_n(\DD)$, which spans by (i). For the last claim,
$p\mapsto\tr(Ap)$ is continuous and nowhere zero on $M$, so of one sign. If it is positive, $A$ maps $M$ into
the positive rays over $\mathcal J_n(\DD)$ and meets each of them. Taking conic hulls, with $C=\cone M$ since
$K=\operatorname{conv}M$, gives $A(C)=\mathcal P_n(\DD)$ by (i). Otherwise replace $A$ by $-A$.
\end{proof}

By (i) every element of $\mathcal P_n(\DD)$ is a square. If $T=g(\operatorname{diag}(t_i))$ with all $t_i\ge0$,
then $T=X^2$ for the Hermitian $X=g(\operatorname{diag}(\sqrt{t_i}))$, since $g$ preserves $\circ$.
 \section{Projection from a point and smooth line faces}\label{sec:proj}

Assume a projective plane of faces. For $p\in M$ and line faces $B,B'$ not containing $p$, the
\emph{perspectivity} from $p$ sends $x\in M\cap B$ to the point where the line face $px$ meets $B'$.

A point $p\in M$ is \emph{smooth on} a line face $L$ containing it if
$L$ has a unique supporting hyperplane at $p$ in $\aff L$. Write $T_p(L)$ for the
linear span of this hyperplane in $V$, the \emph{tangent span} of $L$ at $p$. Call $p$ a \emph{regular centre} if it is smooth
on two distinct line faces. Proposition~\ref{prop:proj:smooth} below shows that every point is one. Fix one exposing functional per line face (Lemma~\ref{lem:setup:exposed}) and put
\[
W_p=\bigcap_{G\ni p}\ker h_G,\qquad \pi_p\colon V\longrightarrow V/W_p.
\]
By Propositions~\ref{prop:proj:linear} and~\ref{prop:proj:smooth} below, $W_p$ does not depend on these choices. For a regular centre $p$ it is the sum, of dimension $2d+1$, of the tangent spans at $p$ of any two line faces on which $p$ is smooth (Proposition~\ref{prop:proj:linear}).
Write $\mathbb P(U)$ for the projective space of lines through $0$ in a subspace $U\subseteq V$. The projective
centre of $\pi_p$ is $\mathbb P(W_p)$, while the centre of the perspectivity is $p$.

Labardini-Fragoso, Neumann-Coto and Takane use the following fact, in affine form~\cite[proof of Lemma~9, Cases~1--2, p.~4345]{LNT2012}.

\leannote{stronger}{\leandecl{lineSpanMeet}; also the dimensions $3d+3$, $d+2$ and $2d+3$ of the spans.}
\begin{lemma}\label{lem:proj:spans}
For distinct line faces meeting at $p$, $E_L\cap E_{L'}=\R p$.
\end{lemma}
\begin{proof}
Otherwise, subtracting a multiple of $p$ from a second common vector
gives a nonzero direction $v\in\ker\eta$ shared by their affine hulls. In $L$ take a chord
parallel to $v$ through the relative interior and missing $p$, possible since
$\dim L\ge2$. Do likewise in $L'$. Join the forward endpoint of the first chord
to the backward endpoint of the second by a line face $G$. Since both chords miss $p$, the only
point common to $L$ and $L'$, $G$ differs from both. Thus $h_G$ is positive at the two unused
endpoints. It decreases along the first chord and increases along the second, giving opposite signs
for $h_G(v)$.
\end{proof}

\leannote{formal}{\leandecl{projectFromRegular}, \leandecl{perspectivityLinear}.}
\begin{proposition}\label{prop:proj:linear}
For any regular centre $p$, $W_p$ is the sum of the tangent spans of any two line faces on which $p$ is smooth,
and has dimension $2d+1$. For every line face $B$ missing $p$, $\pi_p$ maps $E_B$
isomorphically onto $V/W_p$ and $C_B$ onto $\pi_p(C)$. For two such line faces $B,B'$ the linear isomorphism
$(\pi_p|_{E_{B'}})^{-1}\pi_p$ of $C_B$ onto $C_{B'}$ induces the perspectivity from $p$ on extreme rays, and
$b\mapsto Ab/\eta(Ab)$ on the faces, where $A$ is this isomorphism.
\end{proposition}
\begin{proof}
In outline, the functionals $h_G$ with $G\ni p$ vanish on $W_p$, so they are defined on $V/W_p$. Their restrictions to $E_B$
cut out $C_B$, and $E_B$ maps isomorphically onto the quotient, so the cones $C_B$ of all line faces missing $p$
have the same image.

On $E_B$ each $h_G$ with $G\ni p$ is nonnegative on $C_B$ and vanishes there exactly along the ray
of $G\cap B$. To exclude any vector outside $C_B$, join it to a relative interior vector of $C_B$.
Where the segment leaves the cone, some $h_G$ vanishes. On a nonzero boundary ray through $x$ take $G=px$,
and at the origin any $G$ through $p$ will do. This $h_G$ is positive at the interior vector, hence negative
at the exterior one. Thus the inequalities $h_G\ge0$ cut out $C_B$ in $E_B$.
By pointedness the restrictions of the $h_G$ have zero common kernel, so they span $E_B^*$ and $W_p\cap E_B=0$.

On each of the two line faces on which $p$ is smooth, each $h_G$ restricts to zero or to
a supporting functional at $p$ (nonnegative on the cone over the line face, zero at $p$), hence kills the tangent span. The two spans have dimension
$d+1$ each and intersect in $\R p$ by Lemma~\ref{lem:proj:spans}. By Theorem~\ref{thm:setup:lnt}, $\dim V=3d+3$ and $\dim E_B=d+2$, and as $W_p$ meets $E_B$ only in zero, its dimension is at most $\dim V-\dim E_B$. Thus
\[
2d+1\le\dim W_p\le\dim V-\dim E_B=2d+1.
\]
The direct sum $V=W_p\oplus E_B$ identifies $E_B$ with $V/W_p$. There the same inequalities
cut out $\pi_p(C_B)$ and hold on $\pi_p(C)$, giving $\pi_p(C_B)=\pi_p(C)$ for every such $B$. For $G=px$, equality in $h_G\ge0$ picks out the ray through $x$ on
one line and the ray through $x'=G\cap B'$ on another (Figure~\ref{fig:proj:quotient}).
\end{proof}

\begin{figure}[t]
\centering
\definecolor{pfaccent}{gray}{0}
\tikzset{
  pf/.style={line cap=round,line join=round,font=\small,>={Latex[length=4.6pt,width=3.6pt]}},
  pf edge/.style={line width=0.8pt},              pf thin/.style={line width=0.4pt},              pf sight/.style={line width=0.4pt,black!45},    pf face/.style={draw=black!65,line width=0.4pt,fill=black!8},  pf move/.style={pfaccent,line width=1.3pt,>={Latex[length=6pt,width=4.8pt]},->,shorten >=2.6pt,shorten <=2.6pt}, pf ray/.style={pfaccent,line width=1.3pt},
  pf pt/.style={circle,fill=black,inner sep=0pt,minimum size=3.3pt},
  pf apt/.style={pf pt,fill=pfaccent,minimum size=5.1pt,outer sep=-0.7pt},
  pf opt/.style={circle,draw=pfaccent,fill=white,line width=0.6pt,inner sep=0pt,minimum size=3.3pt},
  pf gpt/.style={pf pt,fill=black!45,minimum size=2.6pt},
}
 \begin{tikzpicture}[pf]
\coordinate (p) at (1.9,3.0);
  \coordinate (o) at (0,0);
  \coordinate (xp) at (3.9,0);
  \coordinate (yp) at (1.75,0);
  \coordinate (Bend) at (4.9,1.75);
  \coordinate (x) at (intersection of p--xp and o--Bend);
  \coordinate (y) at (intersection of p--yp and o--Bend);
  \draw[pf sight] (p)--(o) (p)--(yp) (p)--(x);
  \draw[pf edge] ($(o)!-0.07!(Bend)$)--(Bend) node[right] {$B$};
  \draw[pf edge] (-0.35,0)--(4.9,0) node[right] {$B'$};
  \draw[pf move] (x)--(xp);
  \node[pf pt,label={[label distance=1pt]above:$p$}] at (p) {};
  \node[pf pt,label={[label distance=1pt]above right:$x$}] at (x) {};
  \node[pf pt,label={[label distance=1pt]below:$x'$}] at (xp) {};
  \foreach \q in {o,y,yp} \node[pf gpt] at (\q) {};
\draw[->,line width=0.5pt] (5.55,1.5) -- node[above] {$\pi_p$} (6.55,1.5);
\begin{scope}[xshift=9.85cm,yshift=-0.35cm,scale=1.36]
    \def\ce{0.9063}\def\se{0.4226}\def\psio{-27.8}\def\phix{207.8}\def\m{0.35}
    \draw[pf face,fill=black!20] plot[domain=0:360,samples=121,variable=\t]
      ({cos(\t)},{\ce+\se*sin(\t)}) -- cycle;
    \draw[pf face,fill=black!8,fill opacity=0.6] plot[domain=0:360,samples=121,variable=\t]
      ({(1+\m)/(1+\m*cos(\t-\psio))*cos(\t)},
       {(1+\m)/(1+\m*cos(\t-\psio))*(\ce+\se*sin(\t))}) -- cycle;
    \draw[pf thin] (0,0) -- (2.034,1.631);
    \pgfmathsetmacro\k{(1+\m)/(1+\m*cos(\phix-\psio))}
    \coordinate (cx) at ({cos(\phix)},{\ce+\se*sin(\phix)});
    \draw[pf ray] (0,0) -- (-2.034,1.631);
    \node[pf apt,label={[label distance=0pt]left:$x$}] at (cx) {};
    \node[pf apt,label={[label distance=0pt]left:$x'$}] at ($(0,0)!\k!(cx)$) {};
    \node[pf gpt] at ({cos(\psio)},{\ce+\se*sin(\psio)}) {};
    \node[pf pt,label={[label distance=0pt]below:$0$}] at (0,0) {};
    \node at (0.3,0.74) {$B$};
    \node at (-0.45,1.62) {$B'$};
    \node[anchor=west] at (1.55,1.08) {$\pi_p(C)$};
  \end{scope}
\end{tikzpicture} \par
\caption{Projection from a regular centre $p$ off two line faces $B$ and $B'$. Schematic.
Left: incidence only, each stroke standing for a line face. The line face through $p$ and $x$
meets $B'$ at $x'$. Right: in $V/W_p$ the images of $B$ and $B'$ are two sections of the one cone
$\pi_p(C)$, drawn for $d=1$, both containing the image of the common point of $B$ and $B'$
(Proposition~\ref{prop:proj:linear}). The images of $x$ and $x'$ lie on one ray, drawn as distinct points. As $p\in W_p$ and $\eta(p)=1$, $\eta$ does
not pass to $V/W_p$, so the scale is read in $V$: the induced map of cones takes $x$ to $\lambda x'$ with
$\lambda=\eta(Ax)>0$.}
\label{fig:proj:quotient}
\end{figure}

\leannote{formal}{\leandecl{uniquePositiveProjection}, \leandecl{projection_spec}, \leandecl{midpointDistortion}.}
\begin{remark}\label{rem:proj:unique}
For a regular centre $p$ and a line face $B$ missing it, the \emph{projection from $p$ onto $E_B$}, along $W_p$, is
$P=(\pi_p|_{E_B})^{-1}\pi_p$. It maps $C$ onto $C_B$, and it is the unique linear map taking $C$ into
itself, killing $p$ and fixing $E_B$ pointwise. For such a map $A$ and $f$ in the dual cone, that is, $f\ge0$ on $C$,
$f\circ A$ is nonnegative on $C$ and vanishes at $p$, so it kills both tangent spans as in the proof
above. The dual cone spans $V^*$ by pointedness, so $A$ kills $W_p$. For Euclidean Jordan algebras see
Westerbaan, Westerbaan and van de Wetering~\cite[Corollary~22 and Proposition~19, p.~351]{WWvdW2019}.

On a line face $B'$ missing $p$ the induced map $b\mapsto Pb/\eta(Pb)$ is projective, but need not be
affine. In $\St_3(\R)$ take $p$ the projector (trace-one idempotent) onto the first coordinate axis and $B$ the face on the
other two axes. Setting the first row and column to zero has the three properties above, so gives $P$.
On the face supported on the plane $v_1=v_2$, the trace after projection is $1/2$ at
the projector onto $(1,1,0)$ and $1$ at the projector onto $(0,0,1)$. The midpoint of these two projectors
maps to the average of their normalized images with weights $1/3$ and $2/3$.
\end{remark}

\leannote{formal}{\leandecl{regularDense}.}
\begin{lemma}\label{lem:proj:dense}
Regular centres are dense in $M$.
\end{lemma}
\begin{proof}
Fix distinct $a,b\in M$. On $M\setminus ab$ consider the diameter of the set
of outward unit normals to $ap$ at $p$ in its own affine hull, using a fixed
Euclidean metric. The diameter is upper semicontinuous, since $ap$ varies continuously with $p$, its affine hull does too
because all line faces have the same dimension $d+1$ (Theorem~\ref{thm:setup:lnt}), and a limit of normals is a normal by the supporting inequalities.

The zeros are the intersection of the open sets where the diameter is less than $1/k$, so they form a
$G_\delta$. They are dense. Given $p\in M\setminus ab$, take points $c_j$ in the relative interior of $ap$
tending to $p$, and in $\aff(ap)$ the largest ball inside $ap$ centred at $c_j$. Its radius is at most
$\|c_j-p\|$, so it touches $\bd(ap)$ at a point within $2\|c_j-p\|$ of $p$. Every supporting hyperplane of $ap$
there also supports the ball, so it is the tangent hyperplane of the ball, and the diameter vanishes at the contact.
The contacts lie in $M$ by Theorem~\ref{thm:setup:lnt}, and off the closed set $ab$ for large $j$.
The same argument applies to $b$. Baire's theorem on the
locally compact space $M\setminus ab$ gives a dense set of points smooth on both $ap$ and $bp$. Every line has
empty interior in $M$, since a second line through any point is a sphere
meeting the first only there, so $M\setminus ab$ is dense in $M$.
\end{proof}

\leannote{formal}{\leandecl{smoothOnAllLines}.}
\begin{proposition}\label{prop:proj:smooth}
Every point is smooth on every line face through it.
\end{proposition}
\begin{proof}
On $\bd B$ take a smooth point $x$, for instance a contact point of a largest inscribed ball as in the proof of
Lemma~\ref{lem:proj:dense}, and any other point $y$. Choose regular
centres $p$ off $B$ and $q$ off $B\cup px\cup py$. Then $z=px\cap qy$ is
off $B$ and distinct from both centres. Join $z$ to a third point of $\bd B$. The resulting
line face $B'$ misses both centres, since $zp$ and $zq$ meet $B$ at $x$ and $y$ respectively. Perspectivity
from $p$ to $B'$ followed by perspectivity from $q$ back to $B$ sends
$x$ to $z$ to $y$. By Proposition~\ref{prop:proj:linear} the composite lifts to a linear automorphism of $C_B$
and hence matches supporting hyperplanes at the two rays. Their sections at $\eta=1$ give the supporting hyperplanes in $\aff B$.
\end{proof}

An \emph{ovoid} in a projective space is a point set that meets no projective line in more than two points and such that, at each of its points $x$, the lines meeting it only at $x$ fill a hyperplane, the tangent hyperplane, or tangent space, at $x$~\cite[\S2, p.~821]{KSVM2015}.
A \emph{Veronesean cap} is a spanning set $X$ of points
with a family of subspaces, each meeting $X$ in an ovoid, such that
(V1) two points of $X$ lie in exactly one of the subspaces,
(V2) two distinct subspaces of the family meet only in points of $X$, and
(V3) for three distinct subspaces of the family through a point $x\in X$, the tangent space at $x$ of the third
lies in the span of the tangent spaces of the first two.

\leannote{formal}{\leandecl{veroneseanCap}, for the axioms as listed above.}
\begin{proposition}\label{prop:caps:axioms}
The projectivized extreme rays, the points $\R p$ of $\mathbb P(V)$ for $p\in M$, and the subspaces $\mathbb P(E_L)$ form a
Veronesean cap in the sense of Krauss, Schillewaert and Van Maldeghem~\cite[\S2 and Main Result, pp.~821--823]{KSVM2015}.
\end{proposition}
\begin{proof}
The rays span $\mathbb P(V)$, and since $C\cap E_L=C_L$ those in $\mathbb P(E_L)$ come exactly from $\bd L$.
They form an ovoid. No three are collinear by strict convexity.
At $p$ the tangent hyperplane is $\mathbb P(T_p(L))$. A projective line through $p$ in $\mathbb P(E_L)$ meets $\{\eta=1\}$ in an
affine line through $p$, and its remaining point has $\eta=0$. If the affine line misses the relative interior
of $L$, take a nonconstant affine function on $\aff L$, nonnegative on $L$ and nonpositive on the line. It is
bounded above on the line, hence constant there, and zero, since it is both nonnegative and nonpositive at $p$. So the line lies in a supporting hyperplane at $p$, which is the unique
one. That hyperplane meets $L$ only at $p$ by strict convexity. If the affine line meets the relative
interior, it meets $\bd L$ again.

The two points of (V1) lie in the unique line face joining them, and only $\mathbb P(E_L)$ for that face contains
both. For (V2), two distinct subspaces $\mathbb P(E_L)$ and $\mathbb P(E_{L'})$ meet in the point $\R p$ for $p=L\cap L'$, by
Lemma~\ref{lem:proj:spans}. For (V3), let $L_1,L_2,L_3$ be distinct line faces through $p$. Each $h_G$ with $G\ni p$
kills $T_p(L_3)$, as in the proof of Proposition~\ref{prop:proj:linear}, so
$T_p(L_3)\subseteq W_p=T_p(L_1)+T_p(L_2)$ by Propositions~\ref{prop:proj:linear} and~\ref{prop:proj:smooth}.
\end{proof}

Krau\ss{} assumes a plane of ovoids, so each line already has a tangent hyperplane at each point in its own span~\cite[Definition~2.2.24, p.~16]{Krauss2014}. He derives (V3) from the condition (V2) on intersections of spans~\cite[Satz~3.4.4, p.~38, and Proposition~5.1.7, p.~83]{Krauss2014}. Here Proposition~\ref{prop:proj:smooth} gives the unique supporting hyperplane at each boundary point of each line face.
Projection from the tangent space onto an opposite ovoid occurs in the cap
proofs~\cite[proof of Theorem~3.2, p.~8]{SvM2012}\,\cite[\S5.1, p.~833]{KSVM2015}.
For a projective plane of faces, the classification of Veronesean caps by Krauss, Schillewaert and Van Maldeghem then gives a projective identification~\cite[\S2, pp.~821--823]{KSVM2015}.
 \section{The bilinear map from a triangle determines the body}\label{sec:tri}

Three extreme points not on one line face give coordinates in which, beside the three vertex coordinates, a point off one
side of the triangle has the coordinates $x$, $y$ and $\mu(x,y)$, with $\mu$ bilinear. Comparing two
representatives of the same ray shows that $\mu$ composes quadratic forms, and Hurwitz's theorem
then identifies the body.

Under the cone isomorphism of Theorem~\ref{thm:tri:algebra} the vertex and side spaces of Lemma~\ref{lem:tri:decomp} give the Peirce decomposition into diagonal and off-diagonal spaces.
Jordan, von Neumann and Wigner~\cite[Theorems~8--9, \S14]{JvNW1934} derive the decomposition and the Hurwitz equations from the Jordan product.
Here both the spaces and the bilinear map come from the faces.

\subsection{Coordinates from a triangle}

Assume a projective plane of faces. By Proposition~\ref{prop:proj:smooth}, Proposition~\ref{prop:proj:linear}
applies at every point.
Choose points $e_1,e_2,e_3$ not on one line face, a \emph{triangle}, and write $L_{ij}=e_ie_j$ for its \emph{sides}. For $\{i,j,k\}=\{1,2,3\}$
let $a_k$ be the functional $h_{L_{ij}}$ of Lemma~\ref{lem:setup:exposed} exposing the opposite
side, normalized by $a_k(e_k)=1$. On $C_{L_{ij}}$ the functional $a_j$ vanishes only along the
ray of $e_i$. Hence for every linear functional $f$ on $E_{L_{ij}}$,
\begin{equation}\label{eq:tri:smooth}
 f\ge0\text{ on }C_{L_{ij}},\quad f(e_i)=0
 \quad\Longrightarrow\quad f=f(e_j)a_j\text{ on }E_{L_{ij}}.
\end{equation}
Unless $f$ vanishes on $L_{ij}$, the zero sets of $f$ and $a_j$ in $\aff L_{ij}$ are
supporting hyperplanes at $e_i$, hence equal, and the two functionals agree up to the factor read
at $e_j$. Let the side spaces $X,Y,Z$ be the subspaces of $E_{L_{13}},E_{L_{23}},E_{L_{12}}$
respectively where both vertex coordinates vanish, so $X=E_{L_{13}}\cap\ker a_1\cap\ker a_3$.
Each has dimension $d$, since $\dim E_{L_{ij}}=d+2$ by Theorem~\ref{thm:setup:lnt} and the
restrictions of $a_i,a_j$ to $E_{L_{ij}}$ are linearly independent since $a_i(e_j)=\delta_{ij}$ for
indices on the side.

\leannote{formal}{\leandecl{triangleCoordinates}, \leandecl{deletionMaps}.}
\begin{lemma}\label{lem:tri:decomp}
In the decomposition
\[
 V=\R e_1\oplus\R e_2\oplus\R e_3\oplus X\oplus Y\oplus Z
\]
the coordinate along $e_k$ is $a_k$. Write vectors as $(a_1,a_2,a_3,x,y,z)$. The projection
$P_k$ of $V$ onto $E_{L_{ij}}$ along $W_{e_k}$ (Remark~\ref{rem:proj:unique}) keeps the two
coordinates $a_i,a_j$ and the side coordinate of $L_{ij}$, setting the other three to zero.
\end{lemma}
\begin{proof}
At $e_3$ the tangent spans of $L_{13}$ and $L_{23}$ are the kernels of $a_1$ and $a_2$ there,
namely $\R e_3\oplus X$ and $\R e_3\oplus Y$. By Proposition~\ref{prop:proj:linear} their sum is
$W_{e_3}$, which complements $E_{L_{12}}=\R e_1\oplus\R e_2\oplus Z$. Permute the indices for
the other projections. Each $a_k$ vanishes at the other two vertices, on the span of the
opposite side and on the two side spaces defined with it, so it is the $e_k$-coordinate.
\end{proof}

A point other than $e_k$ lies on a line face missing $e_k$. On the span of that face $P_k$ is
the isomorphism of Proposition~\ref{prop:proj:linear}, so it sends the point to a positive
multiple of the point where its join with $e_k$ meets $L_{ij}$. The projections $P_1,P_2$ keep
$a_3$, so in the normalization $a_3=1$, called a chart, they need no rescaling.

\leannote{formal}{\leandecl{bilinearChart}.}
\begin{proposition}\label{prop:tri:chart}
\textup{(i)} The points $\sigma_x$ of $L_{13}$ other than $e_1$, normalized by $a_3=1$, are the
vectors $s_x=q_X(x)e_1+e_3+x$, one for each $x\in X$. Here $q_X(0)=0$ and $q_X>0$ elsewhere.
Likewise the points $\tau_y$ of $L_{23}$ other than $e_2$ have representatives
$t_y=q_Y(y)e_2+e_3+y$.

\textup{(ii)} The points $p_{x,y}$ off $L_{12}$ have unique representatives
\[
 \varphi(x,y)=\bigl(q_X(x),q_Y(y),1,x,y,\mu(x,y)\bigr)
 \qquad ((x,y)\in X\times Y)
\]
for a bilinear map $\mu\colon X\times Y\to Z$. Every pair occurs.
\end{proposition}
\begin{proof}
Points off $L_{12}$ have $a_3>0$, so the normalization is possible. By
Proposition~\ref{prop:caps:axioms} the rays $\R p$, $p\in L_{13}\cap M$, form an ovoid in
$\mathbb P(E_{L_{13}})$. Since $a_3$ vanishes on $C_{L_{13}}$ only along the ray of $e_1$, every
projective line through $\R e_1$ in $\mathbb P(E_{L_{13}}\cap\ker a_3)$ meets the ovoid only at $\R e_1$.
These lines fill a hyperplane, which is therefore the tangent hyperplane at $\R e_1$. For $x\in X$ the
projective line through $\R e_1$ and $\R(e_3+x)$ leaves it, since $a_3(e_3+x)=1$. So this line meets the
ovoid in exactly one further point $\R p$ with $p\in M$. Then $p=\alpha e_1+\beta(e_3+x)$ with
$\beta=a_3(p)>0$, and dividing by $\beta$ gives $s_x=q_X(x)e_1+e_3+x$ with $q_X(x)=a_1(s_x)\ge0$.
Equality holds exactly when $s_x$ lies on the ray of $e_3$, since $a_1$ vanishes on $C_{L_{13}}$ only
there, that is, exactly when $x=0$. Conversely, a point of $L_{13}$ other than $e_1$ has $a_3>0$, and by
Lemma~\ref{lem:tri:decomp} its representative with $a_3=1$ is $\alpha e_1+e_3+x$ for a unique $x\in X$.
It lies on the line through $\R e_1$ and $\R(e_3+x)$, so it is $s_x$.

For (ii), fix $x,y$. The line faces $B_x=e_2\sigma_x$ and $e_1\tau_y$ are distinct, since
$\sigma_x\notin L_{12}$, and meet $L_{12}$ at $e_2$ and $e_1$ respectively. So their common
point $p_{x,y}$ is off $L_{12}$. After normalization to $a_3=1$, its projections $P_2,P_1$ are
$s_x,t_y$, which fixes every coordinate except $z$. Conversely those projections recover the
two line faces $B_x$ and $e_1\tau_y$, proving bijectivity.

For fixed $x$ the face $B_x$ misses $e_1$, so $P_1$ on its span has a linear inverse $F_x$.
It fixes $e_2$ and sends $e_3$ to $s_x$, whence
\[
 \varphi(x,y)=F_x(t_y)=q_Y(y)e_2+s_x+F_x(y).
\]
Only $F_x(y)$ contributes to the $Z$-coordinate, so $z=\mu(x,y)$ is linear in $y$.
Interchanging the two projections gives linearity in $x$.
\end{proof}

Interchanging $e_1,e_3$ keeps the side $L_{13}$ and exchanges the roles of $Y$ and $Z$. In the chart $a_1=1$ the $Y$-coordinate is then $\nu(x,z)$ for a bilinear
$\nu$. Interchanging $e_2,e_3$ instead, the points of $L_{12}$ other than $e_1$ have
representatives $q_Z(z)e_1+e_2+z$.

\subsection{The multiplicative norm and the angle}

\begin{figure}[t]
\centering
\definecolor{pfaccent}{gray}{0}
\tikzset{
  pf/.style={line cap=round,line join=round,font=\small,>={Latex[length=4.6pt,width=3.6pt]}},
  pf edge/.style={line width=0.8pt},              pf thin/.style={line width=0.4pt},              pf sight/.style={line width=0.4pt,black!45},    pf face/.style={draw=black!65,line width=0.4pt,fill=black!8},  pf move/.style={pfaccent,line width=1.3pt,>={Latex[length=6pt,width=4.8pt]},->,shorten >=2.6pt,shorten <=2.6pt}, pf ray/.style={pfaccent,line width=1.3pt},
  pf pt/.style={circle,fill=black,inner sep=0pt,minimum size=3.3pt},
  pf apt/.style={pf pt,fill=pfaccent,minimum size=5.1pt,outer sep=-0.7pt},
  pf opt/.style={circle,draw=pfaccent,fill=white,line width=0.6pt,inner sep=0pt,minimum size=3.3pt},
  pf gpt/.style={pf pt,fill=black!45,minimum size=2.6pt},
}
 \begin{tikzpicture}[pf]
  \def\u{1.75}\def\q{1.6}
  \draw[pf thin,->] (0,0)--({2.12*\u},0) node[right] {$a_1$};
  \draw[pf thin,->] (0,0)--(0,{1.62*\u}) node[above] {$a_3$};
  \draw[pf edge] (-0.25,\u)--({2.05*\u},\u);
  \draw[pf edge] (\u,-0.25)--(\u,{1.5*\u});
  \node[anchor=south west,inner sep=2pt] at (0.03,\u) {$a_3=1$};
  \node[anchor=north west,inner sep=2.5pt] at (\u,-0.02) {$a_1=1$};
  \draw[pf ray] (0,0)--({1.22*\q*\u},{1.22*\u});
  \node[pf apt] (r) at ({\q*\u},\u) {};
  \node[pf apt] (rq) at (\u,{\u/\q}) {};
  \node[anchor=north west,inner sep=3pt] at ($(r)+(0.02,0)$) {$\varphi(x,y)$};
  \node[anchor=north west,inner sep=3pt] at ($(rq)+(0.02,0)$) {$\varphi(x,y)/q$};
  \node[pf pt,label={[label distance=0pt]below left:$0$}] at (0,0) {};
  \node[anchor=west,inner sep=0pt] at (4.6,1.45) {\setlength{\tabcolsep}{3.6pt}\renewcommand{\arraystretch}{1.25}\begin{tabular}{@{}lccccc@{}}
      & $a_1$ & $a_3$ & $X$ & $Y$ & $Z$ \\
      \midrule
      $a_3=1$ & $q$ & $1$ & $x$ & $y$ & $z=\mu(x,y)$ \\
      $a_1=1$ & $1$ & $1/q$ & $x/q$ & \setbox0\hbox{$y/q=\nu(x/q,\,z/q)$}\rlap{\smash{\rule[-5pt]{\wd0}{1.3pt}}}\box0 & $z/q$
    \end{tabular}};
\end{tikzpicture} \par
\caption{One ray in two normalizations. The representative $\varphi(x,y)$ of
Proposition~\ref{prop:tri:chart} has $a_3=1$ and $a_1=q$, where $q=q_X(x)>0$. Division by $q$ gives
the representative with $a_1=1$. The table lists the coordinates of both, omitting $a_2$. In the
second chart the $Y$-coordinate is $\nu$ of the $X$- and $Z$-coordinates. Bilinearity gives
$y/q=\nu(x,z)/q^2$, hence $\nu(x,\mu(x,y))=q_X(x)\,y$.}
\label{fig:tri:chart}
\end{figure}

\leannote{formal}{\leandecl{chartComposition}.}
\begin{proposition}\label{prop:tri:norm}
The three functions $q_X,q_Y,q_Z$ are positive definite quadratic forms and
\[
 \nu(x,\mu(x,y))=q_X(x)y,\qquad q_Z(\mu(x,y))=q_X(x)q_Y(y).
\]
The second is called the norm identity.
\end{proposition}
\begin{proof}
For $x\ne0$ express $\varphi(x,y)/q_X(x)$ in the chart $a_1=1$ and compare the $Y$ entries
(Figure~\ref{fig:tri:chart}). This gives
\[
 \nu\left(\frac{x}{q_X(x)},\frac{\mu(x,y)}{q_X(x)}\right)=\frac{y}{q_X(x)}.
\]
Bilinearity gives two factors of $1/q_X(x)$ on the left, hence the first identity, also true at zero.
Fix $y_0\ne0$ and a linear functional $\lambda$ with $\lambda(y_0)=1$. Then
$q_X(x)=\lambda(\nu(x,\mu(x,y_0)))$ is quadratic since both inputs to $\nu$ are linear in $x$.
Permute the vertices for the other two forms.

Projecting $\varphi(x,y)$ from $e_3$ onto the opposite side keeps just the coordinates
$q_X(x),q_Y(y),\mu(x,y)$ by Lemma~\ref{lem:tri:decomp}. For $y\ne0$ divide by $q_Y(y)$ to put $a_2=1$.
The representative on $L_{12}$ is then $q_Z(z)e_1+e_2+z$, so
\[
 \frac{q_X(x)}{q_Y(y)}
 =q_Z\left(\frac{\mu(x,y)}{q_Y(y)}\right)
 =\frac{q_Z(\mu(x,y))}{q_Y(y)^2}.
\]
This gives the norm identity, trivial at $y=0$.
\end{proof}

Write $b_X,b_Y$ for the polarizations of $q_X,q_Y$, the inner products with $b_X(x,x)=q_X(x)$ and
$b_Y(y,y)=q_Y(y)$, so that $q_X$ is the squared length, and put $\mu_x=\mu(x,\cdot)$. The next corollary is an aside and is not used later. It reads the angle
for $b_X$ between the vectors $s,t\in X$ labelling two points $\sigma_s,\sigma_t$ of $L_{13}$ from a closed chain
of three perspectivities that starts and ends on $L_{23}$, following the arrows of Figure~\ref{fig:tri:loop}.

\leannote{formal}{\leandecl{perspectivityAngle}.}
\begin{corollary}\label{cor:tri:angle}
For nonzero $s,t\in X$, the closed chain of perspectivities
\[
 L_{23}\xrightarrow{e_1} B_t\xrightarrow{e_3} B_s\xrightarrow{e_1} L_{23}
\]
on lines concurrent at $e_2$ lifts to a map fixing $e_2$, scaling $e_3$
by $\rho^2=q_X(t)/q_X(s)$, and acting on $Y$ by $A=\mu_s^{-1}\mu_t$.
With $\rho>0$, the map $R=A/\rho$ is orthogonal for $b_Y$ and, with $\theta$ the angle between
the vectors $s,t$ for $b_X$,
\[
 |\det A|^{1/d}=\rho,\qquad
 b_Y(y,Ry)=\cos\theta\,q_Y(y),\qquad
 \frac{\operatorname{tr}_{\R}R}{d}=\cos\theta=\frac{b_X(s,t)}{\sqrt{q_X(s)q_X(t)}}.
\]
\end{corollary}
\begin{proof}
For $x\ne0$ the line face $B_x$ misses $e_1,e_3$. Put $F_x=(P_1|_{E_{B_x}})^{-1}$,
$G_x=P_3|_{E_{B_x}}$ and $\Lambda_x=G_xF_x$. By the proof of Proposition~\ref{prop:tri:chart},
$\Lambda_x$ fixes $e_2$, sends $t_y$ to $q_X(x)e_1+q_Y(y)e_2+\mu_xy$, hence sends $e_3$ to
$q_X(x)e_1$ and restricts to $\mu_x$ on $Y$. The three perspectivities lift to $F_t$, to
$G_s^{-1}G_t$, since both projections from $e_3$ factor through the quotient by $W_{e_3}$, and to
$F_s^{-1}$. The composite is $F_s^{-1}G_s^{-1}G_tF_t=\Lambda_s^{-1}\Lambda_t$. It fixes $e_2$,
sends $e_3$ to $\Lambda_s^{-1}(q_X(t)e_1)=\rho^2e_3$ and acts on $Y$ by $A$.

The norm identity makes $\mu_x$ a similarity, multiplying all lengths by the factor $\sqrt{q_X(x)}$, so
$q_Y(Ay)=\rho^2q_Y(y)$. Thus $R$ is orthogonal and $|\det A|=\rho^d$. For $y\ne0$ the norm identity
also makes $x\mapsto\mu(x,y)$ a similarity, and it sends $s,t$ to $\mu_sy$ and $\mu_ty=\mu_sAy$.
Similarities preserve angles, so the angle $\theta$ between $s$ and $t$ equals the angle between
$\mu_sy$ and $\mu_sAy$, hence between $y$ and $Ay$, hence between $y$ and $Ry$. As $R$ is orthogonal,
this says $b_Y(y,Ry)=\cos\theta\,q_Y(y)$, which also holds for $y=0$. Summing over a
$b_Y$-orthonormal basis gives the trace $\operatorname{tr}_{\R}R$ of $R$ as a real-linear operator. For $t=\pm s$, bilinearity gives $A=\pm I$, so $R=\pm I$.
\end{proof}

\begin{figure}[t]
\centering
\definecolor{pfaccent}{gray}{0}
\tikzset{
  pf/.style={line cap=round,line join=round,font=\small,>={Latex[length=4.6pt,width=3.6pt]}},
  pf edge/.style={line width=0.8pt},              pf thin/.style={line width=0.4pt},              pf sight/.style={line width=0.4pt,black!45},    pf face/.style={draw=black!65,line width=0.4pt,fill=black!8},  pf move/.style={pfaccent,line width=1.3pt,>={Latex[length=6pt,width=4.8pt]},->,shorten >=2.6pt,shorten <=2.6pt}, pf ray/.style={pfaccent,line width=1.3pt},
  pf pt/.style={circle,fill=black,inner sep=0pt,minimum size=3.3pt},
  pf apt/.style={pf pt,fill=pfaccent,minimum size=5.1pt,outer sep=-0.7pt},
  pf opt/.style={circle,draw=pfaccent,fill=white,line width=0.6pt,inner sep=0pt,minimum size=3.3pt},
  pf gpt/.style={pf pt,fill=black!45,minimum size=2.6pt},
}
 \begin{tikzpicture}[pf]
  \coordinate (e1) at (-3.2,0);
  \coordinate (e2) at (3.2,0);
  \coordinate (e3) at (0,3.95);
  \coordinate (st) at ($(e1)!0.36!(e3)$);
  \coordinate (ss) at ($(e1)!0.70!(e3)$);
  \coordinate (ty) at ($(e2)!0.30!(e3)$);
  \coordinate (a)  at (intersection of e1--ty and e2--st);
  \coordinate (b)  at (intersection of e3--a and e2--ss);
  \coordinate (tz) at (intersection of e1--b and e2--e3);
  \draw[pf sight] (e1)--(a) (e3)--(b) (e1)--(b);
  \draw[pf edge] (e1)--(e2)--(e3)--cycle;
  \draw[pf thin] (e2)--(st) (e2)--(ss);
  \draw[pf move] (ty)--(a);
  \draw[pf move] (a)--(b);
  \draw[pf move] (b)--(tz);
  \node[pf pt,label={[label distance=1pt]below left:$e_1$}] at (e1) {};
  \node[pf pt,label={[label distance=1pt]below right:$e_2$}] at (e2) {};
  \node[pf pt,label={[label distance=1pt]above:$e_3$}] at (e3) {};
  \node[pf pt,label={[label distance=2pt]above left:$\sigma_t$}] at (st) {};
  \node[pf pt,label={[label distance=2pt]above left:$\sigma_s$}] at (ss) {};
  \node[pf pt,label={[label distance=2pt]right:$\tau_y$}] at (ty) {};
  \node[pf pt,label={[label distance=2pt]right:$\tau_{y'}$}] at (tz) {};
  \node[pf pt] at (a) {};
  \node[pf pt] at (b) {};
  \node[anchor=north] at ($(st)!0.13!(e2)+(-0.05,-0.05)$) {$B_t$};
  \node[anchor=south west] at ($(ss)!0.1!(e2)+(0,0)$) {$B_s$};
  \node[anchor=west] at ($(e2)!0.12!(e3)+(0.15,0.05)$) {$L_{23}$};
\end{tikzpicture} \par
\caption{The chain of Corollary~\ref{cor:tri:angle}. Each stroke stands for a line
face, and $B_s$, $B_t$ join $e_2$ to $\sigma_s$, $\sigma_t$. The three steps project from $e_1$,
$e_3$, $e_1$ in that order along the grey lines. The chain returns to $L_{23}$ at a point $\tau_{y'}$. Its
lift scales $e_3$ by $\rho^2$ and acts on $Y$ by $A$. Division by $\rho^2$ returns to the chart
$a_3=1$, so $y'=Ay/\rho^2$. Positions in the drawing
carry no metric meaning.}
\label{fig:tri:loop}
\end{figure}

\subsection{The four algebras and the body}

Call $q$ the quadratic norm of an algebra as in Theorem~\ref{thm:setup:hurwitz}\,(ii) and $\sqrt q$ the length. An isomorphism given by
Theorem~\ref{thm:setup:hurwitz}\,(ii) preserves the quadratic norm, since left multiplication by
$a$ scales lengths by $\sqrt{q(a)}$, so its absolute determinant is $q(a)^{d/2}$, and an isomorphism
conjugates the two left multiplications.

\leannote{formal}{\leandecl{triangleAlgebra}.}
\begin{theorem}\label{thm:tri:algebra}
For $x_0\in X$ and $y_0\in Y$ with $q_X(x_0)=q_Y(y_0)=1$ put $Sx=\mu(x,y_0)$ and
$Ty=\mu(x_0,y)$. The product $Sx\ast Ty=\mu(x,y)$ makes $Z$ isomorphic by an isometry $f$ to the
algebra $\DD$ of dimension $d$ in Theorem~\ref{thm:setup:hurwitz}\,\textup{(ii)}. With $u=f(Sx)$,
$\bar v=f(Ty)$ and $w=f(z)$, the linear isomorphism
\[
 \Phi(a_1,a_2,a_3,x,y,z)=
 \begin{pmatrix}a_1&w&u\\\bar w&a_2&v\\\bar u&\bar v&a_3\end{pmatrix}
\]
maps $C$ onto $\mathcal P_3(\DD)$.
\end{theorem}
\begin{proof}
Both $S,T$ are isometries onto $Z$ by Proposition~\ref{prop:tri:norm}, so the product is
defined on all of $Z$. The element $Sx_0=Ty_0$ is a unit, since $Sx_0\ast Ty=\mu(x_0,y)=Ty$ and
$Sx\ast Ty_0=Sx$. This choice of two unit vectors is the standard passage from a composition of
quadratic forms to a unital algebra~\cite[\S2.4, p.~14]{Baez2002}. The quadratic norm $q_Z$ is
multiplicative, which gives $f$ by Theorem~\ref{thm:setup:hurwitz}\,(ii).

The isometries give $q_X(x)=|u|^2$ and $q_Y(y)=|v|^2$. Taking $f(Ty)=\bar v$ makes
$f(\mu(x,y))=u\bar v$ the $(1,2)$ entry of $\xi\xi^*$ for $\xi=(u,v,1)^{\mathsf T}$.
Thus $\Phi(\varphi(x,y))=\xi\xi^*$. On $L_{12}$ the
remaining representatives give the same formula with $\xi=(w,1,0)^{\mathsf T}$ or
$(1,0,0)^{\mathsf T}$. All chart parameters range freely, and the rays of the points generate
$C$. By Lemma~\ref{lem:setup:herm} the extreme rays of $\mathcal P_3(\DD)$ are spanned by the
matrices $\xi\xi^*$ with $\xi_k=1$ for the last $k$ with positive diagonal entry, and the
entries of $\xi$ after the $k$th vanish by~\eqref{eq:setup:minors}. These are the three forms
above, so the images generate $\mathcal P_3(\DD)$.
\end{proof}

In these cone coordinates $\mu$ is twice the Jordan product on $X\times Y$.
Indeed the images of $x\in X$ and $y\in Y$ have entries $u$ and $v$ in positions $(1,3)$ and $(2,3)$ respectively, with their conjugates below the diagonal and zeros elsewhere. Their Jordan product lies in $Z$ with entry $u\bar v/2$ in position $(1,2)$.

In dimension eight Baez chooses a unit spinor of each handedness~\cite[Week~195, p.~371]{BaezFindsIV}.
McKay obtains a bilinear map without zero divisors by differentiation at a point of a regular smooth projective plane, and a unital algebra from it by a
choice of two nonzero elements~\cite[Lemma~21, p.~16, and \S14, Definitions~18--19, pp.~17--18]{McKay2008}. Here
$\mu$ and the positive definite quadratic forms it multiplies come from the faces, with no smoothness assumed.

An arbitrary triangle need not give $\tr\Phi=\eta$. In $\St_3(\R)$ let $v_1,v_2,v_3$ be orthonormal
and take the projectors onto $v_1$, $(v_1+v_2)/\sqrt2$ and $v_3$ as $e_1,e_2,e_3$. Then
$a_1(S)=(v_1-v_2)^{\mathsf T}S(v_1-v_2)$, $a_2(S)=2v_2^{\mathsf T}Sv_2$ and $a_3(S)=v_3^{\mathsf T}Sv_3$, which
sum to $3$ at the projector onto $v_2$ instead of its trace $1$.

\leannote{formal}{\leandecl{trianglePeaks}; $\bd B=B\cap M$ by \leandecl{planeTopology}.}
\begin{lemma}\label{lem:tri:peaks}
Choose a line face $B$, maximize $h_B$ on $K$ at $e_1$, take $e_2\in\bd B$,
then maximize $h_{L_{12}}$ on $B$ at $e_3$. Both maxima are unique,
the points form a triangle and $\eta=a_1+a_2+a_3$.
\end{lemma}
\begin{proof}
The first maximizing face is a nonempty proper face missing $B$. It is not a line face, since any two line faces
meet, so it is a singleton. As $L_{12}\cap B=\{e_2\}$, the second
is a proper face of $B$ missing $e_2$, again a singleton. Thus $L_{23}=B$. The functional $a_1$ is the multiple of $h_B$ with value one at $e_1$, where $h_B$ is largest on $K$. Hence $\eta-a_1$ is
nonnegative on $C$ and zero at $e_1$, so by \eqref{eq:tri:smooth} it agrees with $a_j$ on
$E_{L_{1j}}$ for $j=2,3$. On $C_{L_{23}}$ the functional $\eta-a_3$ is nonnegative, by the second maximization, and vanishes
at $e_3$, so it agrees with $a_2$ on $E_{L_{23}}$. Since $a_k$ vanishes on the span of the side
opposite $e_k$, these say that $\eta=a_1+a_2+a_3$ on each span $E_{L_{ij}}$, and these three spans together span $V$.
\end{proof}

\leannote{formal}{\leandecl{planeState}.}
\begin{theorem}\label{thm:tri:main}
A compact convex body $K$ of finite dimension with a projective plane of faces is affinely
isomorphic to $\St_3(\DD)$ for $\DD=\R,\C,\HH$ or $\OO$.
The relative boundary of each line face is a sphere of dimension $d=\dim_\R\DD$, and $\dim K=3d+2$.
\end{theorem}
\begin{proof}
For the triangle of Lemma~\ref{lem:tri:peaks} the map of Theorem~\ref{thm:tri:algebra}
satisfies $\tr\Phi=\eta$, so identifies the two sections. The dimensions follow from
Theorem~\ref{thm:setup:lnt}.
\end{proof}

The images of the three vertices are the diagonal idempotents $E_{ii}$, a Jordan frame.
Other constructions give cone isomorphisms without such a triangle. In the complex case The Omega Institute~\cite[Proposition~159.7, (XII159.21)--(XII159.22)]{TrueTuring2026} uses a congruence to normalize a surjection in the opposite direction, from the Hermitian cone onto $C$.

\leannote{stronger}{\leandecl{normalizeSection}, \leandecl{affIsoOn_of_coneN}; for any cone carried onto $\mathcal P_n(\DD)$ by a linear isomorphism and any linear functional positive on it away from zero, with no compact base given in advance; the section of the cone at value one maps onto $\St_n(\DD)$.}
\begin{proposition}\label{prop:tri:affine}
Let $K$ be a compact convex body as in Section~\ref{sec:setup}, not necessarily with a projective plane of
faces. For $\DD$ and $n$ as in Definition~\ref{def:setup:state}, a linear isomorphism
$\Phi$ from $V$ onto $\Herm_n(\DD)$ taking $C$ onto $\mathcal P_n(\DD)$
admits a linear automorphism $\Psi$ of $\mathcal P_n(\DD)$ with $\tr\Psi\Phi=\eta$.
Thus $K$ is affinely isomorphic to $\St_n(\DD)$.
\end{proposition}
\begin{proof}
Write $\eta\Phi^{-1}=\langle T,\cdot\rangle$ and diagonalize $T=g(\operatorname{diag}(t_i))$ by
Lemma~\ref{lem:setup:herm}\,(i). By orthogonality $t_i=\eta\Phi^{-1}g(E_{ii})>0$, since
$\Phi^{-1}g(E_{ii})\in C\setminus\{0\}$ and $\eta$ is positive there. Set $\Psi(S)=D(g^{-1}S)D$
with $D=\operatorname{diag}(\sqrt{t_i})$. Orthogonality of $g$ gives
$\tr\Psi(S)=\langle T,S\rangle$. The scaling $S\mapsto DSD$ and its inverse preserve $\mathcal P_n(\DD)$, also over $\OO$. For $\xi$ with $\xi_k=1$ as in Lemma~\ref{lem:setup:herm}\,(ii), the entries of $D(\xi\xi^*)D$ are
$(D_{ii}\xi_i)\overline{(D_{jj}\xi_j)}$, so $D(\xi\xi^*)D=D_{kk}^2\,\zeta\zeta^*$ with
$\zeta=D\xi/D_{kk}$ and $\zeta_k=1$. Only the positive real number $D_{kk}$ divides, so no
octonionic product is reassociated. The same holds for $D^{-1}$, and the rays $\xi\xi^*$ generate
the cone by Lemma~\ref{lem:setup:herm}.
\end{proof}
 \section{Higher dimension and modular face lattices}\label{sec:caps}

\subsection{Projective spaces of dimension at least three}

Suppose the faces of $K$ form the subspace lattice of a projective space of dimension $r\ge2$,
with at least three points on each line. Call the corresponding faces line, plane and hyperplane
faces. For $r\ge3$ the maximal proper faces are the hyperplane faces, not the line faces. Each plane face satisfies the hypothesis of Theorem~\ref{thm:tri:main}, since its faces
are exactly the faces of $K$ it contains. By Proposition~\ref{prop:proj:smooth} in each plane, every point is
smooth on every line face through it. All line faces have the same dimension $d+1$ since
meeting lines lie in a plane and two disjoint lines both meet a third line.

\leannote{formal}{\leandecl{exists_isExposing}, \leandecl{uniqueHyperplaneSupport}.}
\begin{lemma}\label{lem:caps:unique}
Each hyperplane face has a unique exposing functional up to positive scale.
\end{lemma}
\begin{proof}
Existence is Lemma~\ref{lem:setup:exposed}. Normalize at a point outside the face.
Each line face through that point meets the face once, so both normalized functionals restrict
to the same supporting functional of the line face by smoothness. These line faces cover the points, which span $V$.
\end{proof}

\leannote{stronger}{\leandecl{higherState}; also for $r=2$, with $\DD=\OO$ allowed.}
\begin{theorem}\label{thm:caps:higher}
Let $K$ be a compact convex body of finite dimension. If the face lattice of $K$ is isomorphic to the lattice of subspaces of a projective space of dimension
$r=n-1\ge3$ with at least three points on each line, then $K$ is affinely isomorphic to $\St_n(\DD)$ for one of
$\DD=\R,\C,\HH$. With $d=\dim_\R\DD$, the relative boundary of each line face is a sphere of dimension $d$, and
$\dim K=r+d\,r(r+1)/2$.
\end{theorem}

\begin{proof}
A triangle controls the entries on any three indices. To see how the coordinates on common sides
agree, argue by induction on $n\ge3$ for every body with the stated face lattice, including the plane
case $n=3$.

Choose projectively independent points $e_1,\ldots,e_n$, that is, $n$ points of the projective
space of dimension $n-1$ lying in no hyperplane. Write $F_I$ for the join of the points indexed by $I$, a \emph{coordinate face}, and $L_{ij}=F_{\{i,j\}}$. Let $a_i$ expose the hyperplane face
$F_{\{1,\ldots,n\}\setminus\{i\}}$ opposite $e_i$, with $a_i(e_i)=1$. These functionals restrict to the corresponding ones on
every coordinate face $F_I$ containing $e_i$ with $|I|\ge2$, by uniqueness
(on lines by smoothness). Put
\[
 X_{ij}=E_{L_{ij}}\cap\ker a_i\cap\ker a_j .
\]
The induction claim is that for every such choice of vertices a linear isomorphism
$V\to\Herm_n(\DD)$ carries $C$ onto $\mathcal P_n(\DD)$, sends $e_i$ to $E_{ii}$, turns $a_i$ into
the $i$th diagonal entry and maps $X_{ij}$ onto the matrices supported in positions $(i,j)$ and
$(j,i)$. Here $\DD=\OO$ is allowed only for $n=3$.

\emph{The decomposition.}
The triangle decomposition extends to all the vertices, with the $a_i$ as vertex coordinates,
\[
 V=\bigoplus_i\R e_i\ \oplus\ \bigoplus_{i<j}X_{ij},\qquad \dim X_{ij}=d.
\]
Here $a_i$ vanishes on $X_{i\ell}$ by definition and on $X_{k\ell}$ for $i\notin\{k,\ell\}$, since that
side lies in the hyperplane face opposite $e_i$. For two vertices the decomposition holds since
$a_i(e_j)=\delta_{ij}$ makes the restrictions of $a_i,a_j$ to $E_{L_{ij}}$ independent.
For spanning, induct on the number of vertices of a coordinate face~\cite[cf.\ proof of Proposition~4.6, pp.~9--10]{DSKSVM2019}.
A point outside the line of the first two vertices lies in a plane through them and a point of the coordinate face spanned by the other vertices, by the projective dimension formula. The three sides of this
triangle span its plane face by Lemma~\ref{lem:tri:decomp}, and each side lies in a smaller
coordinate face.

To see that the sum is direct, fix $i,j$. For each $s\in M\cap L_{ij}$ take an exposing functional $h_s$
of the hyperplane face joining $s$ to all vertices except $e_i,e_j$. It kills every summand
outside $\R e_i+\R e_j+X_{ij}$. If $k\notin\{i,j\}$, then $h_s(e_k)=0$ and on
$L_{k\ell}$ smoothness makes $h_s$ a multiple of $a_\ell$, possibly zero.
On $L_{ij}$ they give a supporting functional at each boundary point, hence their half-spaces
cut out $C_{L_{ij}}$ in $E_{L_{ij}}$ by the segment argument of
Proposition~\ref{prop:proj:linear}. By pointedness their restrictions span $E_{L_{ij}}^*$.
Applied to any linear relation, they therefore force the two vertex terms and the
$X_{ij}$ term to vanish.

With $n=r+1$ there are $n$ vertex coordinates and $\binom n2$ side spaces of dimension $d$, so
$\dim V=n+d\binom n2$ and $\dim K=\dim V-1=r+d\,r(r+1)/2$. Each line face lies in a plane face, so
its line is a sphere of dimension $d$ by Theorem~\ref{thm:tri:main} applied to that plane face. The
identification below carries each $X_{ij}$ onto $\DD$, so $d=\dim_\R\DD$.

\emph{Projections onto coordinate faces.}
Let $P_I$ keep the summands indexed entirely in $I$, where $2\le |I|<n$, and put $T=F_{I^c}$, $I^c$ the complement of $I$.
It kills $E_T$ and fixes $E_{F_I}$. For a point $p\notin T$ put
\[
 q=(p\vee T)\cap F_I .
\]
The intersection is a single point by the projective dimension formula. Then $P_Ip$ is a
positive multiple of $q$. This is immediate for $p=q$. Otherwise the line face
$p\vee q$ meets $T$ at a point $t$, since $T$ is a hyperplane in the projective space of faces of $p\vee T$ and $p\notin T$.
For pairs in $I$ each $h_s$ vanishes on $T$, since the face it exposes contains every vertex indexed by $I^c$.
Thus all vanish at $t$ and by smoothness restrict to multiples of one supporting functional on the span of $p\vee q$.
Hence $h_s(p)=\lambda h_s(q)$ with the same $\lambda>0$ for all of them, the ratio of the values of that functional at $p$ and $q$. Since they ignore the discarded summands and separate the retained ones,
$P_Ip=\lambda q$.

\emph{The last column.}
Theorem~\ref{thm:tri:algebra} starts the induction at $n=3$,
allowing also $\OO$. Apply the induction hypothesis to the face $H$ opposite $e_n$.
For an extreme ray normalized by $a_n=1$ write $x_i\in X_{in}$ for its last-column coordinates.
They range independently, as follows. Each $x_i$ specifies a point $s_i\ne e_i$ on $L_{in}$
by Proposition~\ref{prop:tri:chart}, and $s_i\notin H$ since $L_{in}$ meets $H$ only in $e_i$. So the
face joining $s_i$ to the vertices other than $e_i,e_n$ is a hyperplane face. It does not contain $e_i$, since it would then contain $H$ and, being a
hyperplane face, equal $H$, which misses $s_i$. Hence it meets $H$ exactly in the coordinate hyperplane of $H$
opposite $e_i$.
Thus the projection $P_{\{i,n\}}$ of a point outside $H$ lies on the ray of $s_i$ exactly when the point lies
in this hyperplane face. Prescribing all the projections amounts to intersecting these $n-1$ hyperplane faces. Their intersection
has at least one point by dimension and misses $H$, since the coordinate hyperplanes of $H$ have no common point.
A projective subspace of positive dimension meets every hyperplane, so the intersection is a single point.

\emph{The remaining entries.}
By the projection argument with $I=\{1,\ldots,n-1\}$, the block $A$ retained by projection onto $H$ is zero at $e_n$ and lies on an extreme ray of $C_H$ at every other point.
The induction hypothesis
identifies $E_H$ with $\Herm_{n-1}(\DD)$, so $A$ is a Hermitian matrix over $\DD$ that satisfies both
identities~\eqref{eq:setup:minors}. Project onto each triple $i,j,n$. These projections keep $a_n=1$, so no rescaling is needed. By
Proposition~\ref{prop:tri:chart} and the first identity of~\eqref{eq:setup:minors}
\[
 A_{ii}=Q_i(x_i),\qquad A_{ij}=B_{ij}(x_i,x_j),\qquad
 |B_{ij}|^2=Q_i(x_i)Q_j(x_j).
\]
Here $Q_i$ is the positive definite form $q_X$ of Propositions~\ref{prop:tri:chart} and~\ref{prop:tri:norm} for the chart
of $L_{in}$ normalized by $a_n=1$, so it does not depend on the second index of the triple, and
$B_{ij}$ is bilinear. Put $B_{ji}(x_j,x_i)=\overline{B_{ij}(x_i,x_j)}$ for $i<j$, so that
$A_{ij}=B_{ij}(x_i,x_j)$ for all distinct $i,j<n$. For distinct $i,j,k<n$ the second identity
of~\eqref{eq:setup:minors} (Lemma~\ref{lem:setup:herm}) gives, also in the octonionic plane,
\begin{equation}\label{eq:caps:cocycle}
 Q_k(x_k)\,B_{ij}(x_i,x_j)=B_{ik}(x_i,x_k)\,B_{kj}(x_k,x_j).
\end{equation}

\emph{Coordinates over $\DD$.}
Fix $u$ with $Q_1(u)=1$. For $2\le i<n$ set $y_i=\overline{B_{1i}(u,x_i)}$, a linear isometry
onto $\DD$ by the norm identity and dimension. With $k=1$ and $x_1=u$,
\eqref{eq:caps:cocycle} gives, for distinct $i,j\ge2$,
\[
 B_{ij}(x_i,x_j)=B_{i1}(x_i,u)\,B_{1j}(u,x_j)=y_i\overline{y_j}.
\]
This holds for every $x_1$ since neither side involves $x_1$.

It remains to find the coordinate $y_1$. For each $i\ge2$ choose $x_i^0$ with $y_i=1$.
Given $j\ge2$, take $i\ge2$ distinct from $j$, possible since $n\ge4$. At $x_i=x_i^0$,
$Q_i(x_i^0)=1$ and $B_{ij}=\overline{y_j}$, so \eqref{eq:caps:cocycle} with indices $(1,j,i)$ gives
\[
 B_{1j}(x_1,x_j)=B_{1i}(x_1,x_i^0)\,\overline{y_j}.
\]
At $x_j=x_j^0$ this says that the maps $x_1\mapsto B_{1i}(x_1,x_i^0)$, $2\le i<n$, all coincide.
Their common value $y_1$ is again a linear isometric coordinate, and $B_{1j}=y_1\overline{y_j}$
for every $j\ge2$. No division and no product of three elements has occurred.

\emph{Associativity.}
With indices $(2,3,1)$, \eqref{eq:caps:cocycle} says $Q_1B_{23}=B_{21}B_{13}$.
Since conjugation reverses products, $B_{21}=\overline{B_{12}}=y_2\overline{y_1}$.
The last-column coordinates range independently, so $\alpha=y_1$, $\beta=y_2$ and $\gamma=\overline{y_3}$
are arbitrary elements of $\DD$. Substitution gives
\[
 |\alpha|^2(\beta\gamma)=(\beta\bar\alpha)(\alpha\gamma)\qquad(\alpha,\beta,\gamma\in\DD).
\]
For $v$ with $\bar v=-v$ the elements $1+v$ and $1-v$ have the same quadratic norm $1+|v|^2$ and conjugates
$1-v$ and $1+v$. Putting $\alpha=1\pm v$ and expanding by bilinearity, the right side is
\[
 \beta\gamma\pm\bigl(\beta(v\gamma)-(\beta v)\gamma\bigr)-(\beta v)(v\gamma).
\]
The left sides agree, so subtracting gives $2\bigl(\beta(v\gamma)-(\beta v)\gamma\bigr)=0$. Real scalars associate with
everything, so by real linearity $(\beta w)\gamma=\beta(w\gamma)$ for all $w\in\DD$, and $\DD$ is associative. Thus three
points give a multiplication, and a fourth independent point forces it to be associative. The
Cayley--Dickson construction loses associativity in passing from the quaternions to the
octonions~\cite[\S2.2, pp.~9--10]{Baez2002}, and the passage from a projective plane to a projective
three-space requires associativity. Over $\OO$ the identity $|\alpha|^2(\beta\gamma)=(\beta\bar\alpha)(\alpha\gamma)$ fails. Write octonions as pairs of quaternions
with the product $(a,b)(a',b')=(aa'-b'\bar b,\bar ab'+a'b)$ and conjugate $\overline{(a,b)}=(\bar a,-b)$ of the
Cayley--Dickson construction~\cite[\S2.2, Eqs.~(2)--(3)]{Baez2002}, and let $\mathbf i,\mathbf j,\mathbf k$ be the quaternion units with
$\mathbf i\mathbf j=\mathbf k$. For $\alpha=(0,1)$, $\beta=(\mathbf i,0)$ and $\gamma=(\mathbf j,0)$ one finds $\beta\bar\alpha=(0,\mathbf i)$ and $\alpha\gamma=(0,\mathbf j)$, so
\[
 |\alpha|^2(\beta\gamma)=(\mathbf k,0)\ne(-\mathbf k,0)=(0,\mathbf i)(0,\mathbf j)=(\beta\bar\alpha)(\alpha\gamma).
\]

\emph{The isomorphism.}
Using the $y_i$ as entries above the diagonal in the last column and $a_n$ as the final
diagonal entry gives a linear isomorphism. It carries the normalized extreme rays to
$\xi\xi^*$ for all $\xi=(y_1,\ldots,y_{n-1},1)^{\mathsf T}$, and those in $H$ to the remaining
rays spanned by matrices $\xi\xi^*$. Together these generate the positive cone. Proposition~\ref{prop:tri:affine}
restores the trace normalization.
\end{proof}

De Schepper, Krauss, Schillewaert and Van Maldeghem classify local Veronesean caps of index at least
three~\cite[Main Result~1, \S2.3, p.~5]{DSKSVM2019}. Such a cap satisfies (V1) and (V2) of the Veronesean
caps of Section~\ref{sec:proj}, with ovoids of dimension at least one, and a local form of (V3): for $x\in X$
outside one of the subspaces and three distinct points of $X$ in it, the tangent space at $x$ of the ovoid
through $x$ and the third point lies in the span of those through $x$ and the first two~\cite[\S2.1,
p.~3]{DSKSVM2019}. Over $\R$ their Proposition~4.6 identifies the cap
with the standard one over $\R$, $\C$ or $\HH$, whose points are the rays $\R\,\xi\xi^*$, when the
ambient space has the largest possible dimension~\cite[Lemma~4.5 and Proposition~4.6,
p.~9]{DSKSVM2019}.

This gives a second proof of Theorem~\ref{thm:caps:higher}. Take the projectivized extreme rays and the spaces $\mathbb P(E_L)$ of the line faces. The rays span since $K=\operatorname{conv}M$, and $\mathbb P(E_L)$ meets them in the line of $L$
since $K\cap\aff L=L$. Proposition~\ref{prop:caps:axioms} in a plane face gives the ovoids. Two
points lie on exactly one line, which gives (V1). Meeting line faces lie in a plane face, where
Lemma~\ref{lem:proj:spans} gives (V2). For disjoint lines choose two points on each, extend these
four projectively independent points to $e_1,\ldots,e_n$, and apply the direct sum above. For (V3)
the point and the line lie in a plane face, where Proposition~\ref{prop:caps:axioms} applies. The
index is $r$, the dimension of the projective space whose points are those of the cap and whose lines are the ovoids. The
subdimension is $d$, the common dimension of the ovoids. The direct sum gives
$\dim V=(r+1)+d\binom{r+1}2$, the equality case of their Proposition~4.6, so the projections allowed in
their Main Result do not occur. A linear lift of the resulting projective equivalence maps the rays
of $M$ onto the rays spanned by matrices $\xi\xi^*$. The set $M$ is connected, since any two points lie on a common line,
a sphere of positive dimension. Lemma~\ref{lem:setup:herm}\,(iii) then identifies the cones, and
Proposition~\ref{prop:tri:affine} gives the affine isomorphism.

\leannote{formal}{\leandecl{projectiveConsequences}, \leandecl{faceIsoOfAffIso}, \leandecl{thickRank_iff_flats}.}
\begin{corollary}\label{cor:caps:lnt}
Two compact convex bodies of the same finite dimension whose faces form projective planes have isomorphic
planes, and are affinely isomorphic. Every compact convex body of finite dimension whose face lattice is the lattice of subspaces of a projective space of
dimension $r\ge2$ with at least three points on each line is affinely isomorphic to
$\St_{r+1}(\DD)$, the trace-one section of the cone $\mathcal P_{r+1}(\DD)$ of
Definition~\ref{def:setup:state}, with $\DD=\R,\C,\HH$ or, when
$r=2$, $\DD=\OO$.
\end{corollary}
\begin{proof}
Apply Theorems~\ref{thm:tri:main} and~\ref{thm:caps:higher}. In the plane case the dimension
$3d+2$ determines $\DD$, and affine isomorphisms preserve faces.
\end{proof}

This answers the first two questions of Labardini-Fragoso, Neumann-Coto and Takane for these
lattices~\cite[\S6, p.~4349]{LNT2012}. If the projective dimension is allowed to vary, the dimension of the body alone no longer suffices.
For instance, $\St_3(\HH)$ and $\St_5(\R)$ both have dimension $14$, with projective dimensions $2$ and $4$.

\subsection{Modular face lattices}

This subsection answers Barker's question on modular face lattices~\cite[Problem, p.~269]{Barker1981cones} for finite-dimensional closed pointed cones. Each nonzero such cone has a compact base, its section at value one of a strictly positive linear functional.
Recall that, in the notation of Section~\ref{sec:setup}, $K$ is the free join of faces $F_i$ defined in the
introduction exactly when $V=\bigoplus_i E_{F_i}$ and $C=\sum_i C_{F_i}$, since the cone over the
convex hull of $\bigcup_iF_i$ is $\sum_iC_{F_i}$. Labardini-Fragoso, Neumann-Coto and Takane call this
a convex join of largest possible dimension~\cite[\S2, p.~4338]{LNT2012}.

\leannote{route}{\leandecl{Global.modularIffFreeJoin}; see the note at Theorem~\ref{thm:intro:B}.}
\begin{corollary}\label{cor:caps:modular}
The face lattice of a nonempty compact convex set $K$ in a finite-dimensional real affine space is
modular if and only if $K$ is the free join of faces
$F_1,\dots,F_m$, each of which is a point, a compact convex body of dimension at least two whose relative boundary
consists of extreme points, or affinely isomorphic to $\St_n(\DD)$ with $n\ge3$, $\DD=\R,\C,\HH$, or $n=3$,
$\DD=\OO$.
\end{corollary}

\begin{proof}
The map $F\mapsto C_F$, with $\emptyset\mapsto\{0\}$, identifies the face lattice of $K$ with
the lattice of nonempty faces of the closed pointed cone $C$, whose least element is $\{0\}$. For such cones Barker's splitting
theorem~\cite[Theorem~2.A.23, pp.~274--275]{Barker1981cones}, proved for convex bodies by
Labardini-Fragoso, Neumann-Coto and Takane~\cite[Lemma~1, pp.~4338--4339]{LNT2012}, says that
the face lattice of a free join of two faces is the product of their face lattices, and that
every decomposition of the face lattice as a product of two nontrivial lattices comes from such a free join.
By induction on the number of factors the same holds for finitely many. The listed factors have
modular face lattices, of length at most two or projective by the paragraph after
Definition~\ref{def:setup:state}, so their products are modular.

Conversely, the length, the number of strict inclusions in a longest chain, is finite since each raises dimension.
The atoms, the points, join to $K$. If the lattice is modular, each face $x$ has a complement. Choose $y$ maximal with
$x\wedge y=\emptyset$. If $x\vee y\ne K$, pick an atom $a$ not below $x\vee y$. Since $y\subseteq x\vee y$, modularity gives
$(y\vee a)\wedge(x\vee y)=y\vee(a\wedge(x\vee y))=y$, hence $x\wedge(y\vee a)=x\wedge(x\vee y)\wedge(y\vee a)=x\wedge y=\emptyset$ with $y\vee a>y$,
contradicting maximality. Birkhoff's decomposition theorem~\cite{Birkhoff1948} states that a complemented modular
lattice of finite length is a product of finitely many directly indecomposable lattices, each of which is the
two-element lattice or the lattice of subspaces of an irreducible projective geometry, that is, one with at least
three points on every line. The geometry may be a single line, of length two, with any number of points, at least three. A factor of length one gives a point. At length two every proper nonempty face is a
point, so the boundary consists of extreme points, and there are at least three, ruling
out a segment. At greater length apply Corollary~\ref{cor:caps:lnt}.
\end{proof}

For a modular lattice of length three the possibilities are a projective plane of faces, a point joined freely to a strictly
convex body of dimension at least two, or three points joined freely. The last two are pyramids,
the triangular region having a segment as base. Thus modularity in length three is equivalent to the
two incidence conditions of Proposition~\ref{prop:setup:pyramid}.

The decomposition is Birkhoff's and Barker's, and the factors and the independence of their spans can also be read from $K$. Two distinct extreme points
in different factors generate just their segment. Within a factor they generate either the whole
strictly convex factor or a line face of a matrix body, both containing a third extreme point. If $K$ is
not a point, then for a maximal proper face $L$ of a factor $F_i$, empty if $F_i$ is a point, the smallest face
containing $L$ and the other factors is a maximal proper face of $K$. The exposing functionals of these faces
(Lemma~\ref{lem:setup:exposed}) vanish on the spans of the other factors. They cut out $C_{F_i}$ in
$E_{F_i}$ by the segment argument of Proposition~\ref{prop:proj:linear}. Where a segment from an
interior vector to an exterior vector leaves $C_{F_i}$, one of these functionals vanishes, so it
is negative at the exterior vector. Since $C_{F_i}$ is
pointed, they span the dual of $E_{F_i}$, so the spans are independent.

\paragraph{Exposed faces.}
Corollary~\ref{cor:caps:modular} concerns the lattice of all faces. Its analogue for the lattice of exposed
faces fails: the body below has a modular lattice of exposed faces, yet its full face lattice is not modular, so by
Corollary~\ref{cor:caps:modular} it is not a free join of the listed kind. Write $\rho=\sqrt{x^2+y^2}$ and consider
\[
 K_{\mathrm{ex}}=\{(x,y,z):\ \rho\le2,\quad\max(0,\rho-1)^2\le z\le2-\rho^2/4\}.
\]
The bottom disc $D=\{\rho\le1,z=0\}$ is exposed by $z$. Every boundary point outside $D$ is
exposed as a singleton, by the positive definite Hessian of the lower graph for $1<\rho<2$ or by strict
concavity of the upper graph, whose tangent planes also expose the points at $\rho=2$, where both graphs
reach $z=1$. Such points are extreme,
so the relative interior of any boundary segment of positive length lies in $D$, and by closure the
whole segment does. Its midpoint lies in the interior of the disc relative to the plane $z=0$, where
the only supporting plane is $z=0$. Hence $D$ is the only proper exposed face with more than one point. A
rim point of $D$ is extreme but not exposed, since the lower graph is differentiable there with zero
derivative. Ordered by inclusion, with intersection as meet and the smallest exposed face containing both as join, the
exposed faces thus form a modular lattice of length two. In the full lattice the nonempty proper faces
are the extreme points and $D$, since every boundary segment lies in $D$. Take a rim point $p$ of $D$
and the top point $t=(0,0,2)$. No proper face contains both, so $p\vee t=K_{\mathrm{ex}}$, while
$t\wedge D=\emptyset$. Hence $(p\vee t)\wedge D=D\ne p=p\vee(t\wedge D)$ although $p\in D$, and the
full lattice is not modular. Which convex bodies have a modular lattice of exposed faces is not determined here
(Section~\ref{sec:disc}).

\subsection{Pairwise intersections of zero sets on \texorpdfstring{$M$}{M}}

Here and in Section~\ref{sec:out}, let $K$ be any compact convex body of finite positive dimension,
$M=\ext K$ and $c$ a relative interior point, the \emph{normalizing point}. A \emph{normalized supporting functional} is an affine
function $e$ on $\aff K$ that is nonnegative on $K$, equal to one at $c$, and vanishes at some point of $K$.
Its zero set in $\aff K$ is a supporting hyperplane, and it vanishes at some extreme point, since the face it
cuts out is the convex hull of its extreme points. Write $Z(e)=M\cap\{e=0\}$ for the set of extreme points
where $e$ vanishes, and let $\mathcal E$ consist of the normalized supporting functionals that vanish at two or more
distinct extreme points.

\leannote{route}{\leandecl{commonZeroIff}, \leandecl{commonZeroIff_noIsolated}; for $\St_3(\DD)$ the zero sets are read from orthogonal idempotents, replacing Lemma~\ref{lem:caps:unique}.}
\begin{proposition}\label{prop:caps:zeros}
Suppose that
\textup{(i)} for any two distinct points of $M$ some member of $\mathcal E$ vanishes at both, and
\textup{(ii)} for any two distinct members $e,f$ of $\mathcal E$ the sets $Z(e)$ and $Z(f)$ meet in exactly one
point.
Then either $K$ is affinely isomorphic to $\St_3(\DD)$ for one of $\DD=\R,\C,\HH,\OO$, or $K$ is a pyramid
$\operatorname{conv}(B\cup\{a\})$, $a\notin\aff B$, over a compact convex body $B$ of positive dimension whose
relative boundary consists of extreme points and which has a unique supporting hyperplane in $\aff B$ at each of
them. Conversely every such body satisfies \textup{(i)} and \textup{(ii)} for every choice of $c$. In particular,
when $M$ has no isolated points, \textup{(i)} and \textup{(ii)} hold exactly for the bodies $\St_3(\DD)$.
\end{proposition}

\begin{proof}
Condition (i) places every midpoint of two distinct points on the boundary and excludes
singleton maximal proper faces. Hence every maximal proper face is exposed by some
$e\in\mathcal E$, by Lemma~\ref{lem:setup:exposed} and normalization at $c$.
By (ii) two such faces meet in a singleton, since their intersection is the convex hull
of its extreme points. Proposition~\ref{prop:setup:pyramid} gives the two alternatives,
so far without smoothness of $B$.

For a pyramid, a member of $\mathcal E$ positive at $a$ must vanish on $B$, since the midpoint
of two distinct points of $\bd B$ is interior to $B$ in its affine hull. There is one
such functional. The others come from the supporting functionals of $B$ at points $x\in\bd B$,
extended by zero at $a$ and normalized at $c$. Their zero sets on $M$ are $\{a,x\}$.
Thus (i) holds, and (ii) holds exactly when each $x$ has a unique supporting hyperplane.
The apex is isolated in $M$.

For a projective plane of faces, $K$ is affinely isomorphic to $\St_3(\DD)$ by Theorem~\ref{thm:tri:main}, and any proper face with two points is a line face.
By Lemma~\ref{lem:caps:unique} with $r=2$, where the line faces are the hyperplane faces, each has exactly one normalized exposing functional.
Thus (i) and (ii) are the incidence axioms. Every point lies on the line of a line face, a sphere
of positive dimension by Theorem~\ref{thm:setup:lnt}, so $M$ has no isolated points.
\end{proof}
 \section{Supporting hyperplanes through nearby extreme points}\label{sec:out}

As in Proposition~\ref{prop:caps:zeros}, take $M=\ext K$ and $c$ in the relative interior of $K$.
Identify affine functionals on $\aff K=\{\eta=1\}$ with elements of $V^*$. Every supporting functional
$e$ is normalized by $e(c)=1$, and its zeros $Z(e)$ are the extreme points where it vanishes.
The family $\mathcal E$ consists of all such functionals with at least two zeros.
Under regularity assumptions on $M$ and $\mathcal E$, only nearby pairs of distinct extreme points
need share a supporting functional, and no intersection condition on two zero sets is needed.

\leannote{route}{\leandecl{Supports.nearbySupports}; in the converse a linear left inverse followed by chart inverses replaces trace normalization.}
\begin{theorem}\label{thm:out:smooth}
Let $K$ be a compact convex body of finite dimension $N$, with $M=\ext K$, $c$ and $\mathcal E$ as above. Suppose that $M$ is a
compact connected embedded $C^2$ submanifold of $\aff K$ of positive dimension, without boundary, and that
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item some neighbourhood of the diagonal in $M\times M$ has the property that for each of its pairs $(p,q)$ with
  $p\ne q$ some $e\in\mathcal E$ satisfies $p,q\in Z(e)$, and
\item $\mathcal E$ is a compact embedded $C^1$ submanifold of $V^*$, without boundary, with all components of the same dimension.
\end{enumerate}
Then $K$ is affinely isomorphic to $\St_3(\DD)$ for one of $\DD=\R,\C,\HH,\OO$, and
$\dim M=\dim\mathcal E=2\dim_\R\DD$. Conversely, for $K=\St_3(\DD)$ and every $c$ in its relative interior, $M$ and $\mathcal E$ are compact
connected embedded smooth submanifolds of dimension $2\dim_\R\DD$, and every pair of distinct points of $M$
lies in $Z(e)$ for some $e\in\mathcal E$.
\end{theorem}

Changing the relative interior point from $c$ to $c'$ sends $e$ to $e/e(c')$ without changing its zeros.
This is a diffeomorphism, with inverse $f\mapsto f/f(c)$, between the open parts of the two normalization hyperplanes where the denominators are positive. They contain the two families.
Thus the hypotheses are independent of $c$.

In the models $\mathcal E$ consists of the functionals $X\mapsto\langle Q,X\rangle/\langle Q,c\rangle$ with
$Q\in\mathcal J_3(\DD)$, whose zeros are the extreme points orthogonal to $Q$, so hypothesis (b) holds there because
$\mathcal E$ is a diffeomorphic copy of $M=\mathcal J_3(\DD)$ (proof of the converse below).

At each point of a dense open subset of $M$, Lemma~\ref{lem:out:cone} supplies the Hessian conditions
of Proposition~\ref{prop:out:pointwise}. The proposition gives a local graph
$s\mapsto ss^*+o(|s|^2)$ from $\DD^2$ to $\Herm_2(\DD)$. The lemma also shows that projection along
the tangent space sends points sharing a supporting functional with the centre to matrices of
determinant zero. By (a) this works on a whole patch even as the centre moves nearby. The proof
of Theorem~\ref{thm:out:smooth} checks that these patches cover $M$ and that every nonempty open part
spans $V$. Lemma~\ref{lem:out:centre} then gives the linear isomorphism carrying $C$ onto $\mathcal P_3(\DD)$.

\subsection{Hessians at one extreme point}\label{sec:out:hessians}

\begin{definition}\label{def:out:hessian}
Where $M$ is an embedded $C^2$ manifold near $p$, put $T=T_pM\subset\ker\eta$, $m=\dim T$,
$\widehat T_p=\R p\oplus T$, the \emph{lifted tangent space}, and let $\mathcal F_p\subset V^*$ be the annihilator of $\widehat T_p$.
In a complement $\mathcal H_p$ of $T$ in $\ker\eta$, identified with $V/\widehat T_p$, write the local graph as
$\phi_p(s)=p+s+f_p(s)$, with $f_p(0)=Df_p(0)=0$. For $e\in\mathcal F_p$ let
$A_e=e\circ D^2f_p(0)$ be the Hessian of $e|_M$, and put $\mathcal L_p=\{A_e:e\in\mathcal F_p\}$.
We call this linear system of quadratic forms, of any dimension, the \emph{pencil} of Hessians at $p$.
\end{definition}

For $\DD$ one of $\R,\C,\HH,\OO$, write $\langle\,,\rangle$ also for the real Euclidean inner products on $\DD$
and $\DD^2$, with $|x|^2=\langle x,x\rangle$, and for a column $s=(x,y)^{\mathsf T}\in\DD^2$ write
\[
 J(s)=ss^*=\begin{pmatrix}|x|^2&x\bar y\\ y\bar x&|y|^2\end{pmatrix}\in\Herm_2(\DD).
\]
For unit $s$, Baez identifies $J(s)$ with a point of the projective line~\cite[Week~162, pp.~81--83]{BaezFindsIV}.

\leannote{route}{\leandecl{Pencil.pencilAtPoint}; the kernel lemma \leandecl{kernelLine} gives the two eigenvalues in place of the extremal parameter $t_0$.}
\begin{proposition}\label{prop:out:pointwise}
Let $p\in M$ be as in Definition~\ref{def:out:hessian} with $m=\dim T_pM\ge 1$, and let the \emph{first
normal space} $\mathcal N_p\subseteq\mathcal H_p$ be the span of the values of $D^2f_p(0)$. Consider three conditions.
\begin{enumerate}[label=\textup{(\roman*)},nosep,leftmargin=*]
\item Every nonzero singular positive semidefinite member of $\mathcal L_p$ has a kernel of the same dimension $k$.
\item The kernels of these members cover $T_pM$.
\item The map $\mathcal F_p\to\mathcal L_p$, $e\mapsto A_e$, is injective.
\end{enumerate}
If \textup{(i)} and \textup{(ii)} hold, then $m=2k$, $k\in\{1,2,4,8\}$ and
$\dim\mathcal L_p=\dim\mathcal N_p=k+2$. If $\DD$ has dimension $k$, there are linear isomorphisms
$T_pM\simeq\DD^2$ and $\mathcal N_p\simeq\Herm_2(\DD)$ in which $\tfrac12D^2f_p(0)(s,s)=J(s)$. Hence $N\ge3k+2$,
with equality exactly when \textup{(iii)} holds. If \textup{(i)}--\textup{(iii)} hold, then $N=3k+2$,
$\mathcal N_p=\mathcal H_p$, and $f_p(s)=J(s)+o(|s|^2)$ in these coordinates.
\end{proposition}

\begin{proof}
For a suitable inner product on $T_pM$, every member of $\mathcal L_p$ other than a multiple of
the identity has exactly two eigenvalues, each of multiplicity $k$. The traceless members then square to multiples of the identity, so they
satisfy Clifford relations, and (ii) fixes the number of generators at $k+1$, the case in which
Theorem~\ref{thm:setup:hurwitz} applies.

By (ii) there is a nonzero singular positive semidefinite member, so $1\le k<m$ by (i). Applying (ii) to a
vector outside its kernel gives a second such member with a different kernel. The kernel of their sum is the
intersection of the kernels, of dimension less than $k$, so the sum is definite by (i). Take it as the inner
product on $T_pM$, so that $I\in\mathcal L_p$. For nonscalar $X\in\mathcal L_p$ the members
$X-\lambda_{\min}I$ and $\lambda_{\max}I-X$ show by (i) that both extreme eigenvalues have multiplicity $k$.

Suppose that a nonscalar $X$ has an eigenvalue $\lambda$ strictly between these, with eigenvector $v$. Choose
$Q$ as in (ii) with $Qv=0$ and put $A_t=Q+t(X-\lambda I)$. Every $A_t$ kills $v$, and none is zero, since
$X-\lambda I$ takes both signs. The $t\ge0$ with $A_t$ positive semidefinite form a closed set containing $0$,
bounded by evaluation at a vector where $X-\lambda I$ is negative. At its maximum $t_0$, (i) makes $A_{t_0}$
positive definite on an $(m-k)$-plane, and so is $A_t$ for $t$ slightly above $t_0$. Such an $A_t$ has a
negative least eigenvalue of multiplicity $k$ by the extreme eigenvalue argument above. Its eigenspace
and $v$ span a $(k+1)$-plane on which $A_t$ is nonpositive, as $A_tv=0$. The two plane dimensions
add to $m+1$, so the planes meet in a nonzero vector, a contradiction. Thus every nonscalar member
has two eigenvalues of multiplicity $k$.

Take any $Q$ as in (ii). It is nonzero and singular, hence nonscalar, so $m=2k$.
Each nonzero traceless member $X$ has eigenvalues $\pm\mu$, so $X^2=q(X)I$ with $q(X)=\operatorname{tr}_{\R}(X^2)/(2k)$
(the trace as a real-linear operator).
The traceless members form a complement of $\R I$ in $\mathcal L_p$ containing $Q-(\operatorname{tr}_{\R}Q/m)I\ne0$. By
polarization a $q$-orthonormal basis $\Gamma_0,\dots,\Gamma_\ell$ of it satisfies the Clifford relations $\Gamma_i\Gamma_j+\Gamma_j\Gamma_i=2\delta_{ij}I$.
Let $X',Y$ be the eigenspaces of $\Gamma_0$ for $1$ and $-1$. For $z\in\R^\ell$, $\Gamma(z)=\sum_{i\ge1}z_i\Gamma_i$
anticommutes with $\Gamma_0$. Being symmetric, it maps $X'$ to $Y$ by some $U(z)$ and $Y$ to $X'$ by
$U(z)^{\mathsf T}$, and $\Gamma(z)^2=|z|^2I$ gives $|U(z)x|=|z|\,|x|$. This is the block form of
Kuiper~\cite[Lemma~5B, pp.~232--234]{Kuiper1970}:
\[
 \mathcal L_p=\left\{\begin{pmatrix}aI&U(z)^{\mathsf T}\\ U(z)&bI\end{pmatrix}:a,b\in\R,\ z\in\R^\ell\right\}.
\]

Fix a unit vector $x_0\in X'$, so that $\kappa(z)=U(z)x_0$ is a linear isometry into $Y$. Given $y\in Y$, (ii)
gives a nonzero member of this form killing $(x_0,y)$. Its second row gives $\kappa(z)=-by$. If $b=0$, then
$z=0$, and the first row gives $a=0$. So $y=\kappa(-z/b)$, $\kappa$ is onto, $\ell=k$ and
$\dim\mathcal L_p=k+2$. Theorem~\ref{thm:setup:hurwitz}\,(i), applied to $(z,x)\mapsto U(z)x$, gives
$k\in\{1,2,4,8\}$.

For a unit vector $z_0$, $\gamma(x)=U(z_0)x$ is an isometry of $X'$ onto $Y$. As in
Theorem~\ref{thm:tri:algebra}, put $\kappa(z)\ast\gamma(x)=U(z)x$ on $Y$. Taking $z=z_0$ or $x=x_0$
shows that $\kappa(z_0)=\gamma(x_0)$ is a two-sided unit. Since $|a\ast b|=|a|\,|b|$,
Theorem~\ref{thm:setup:hurwitz}\,(ii) gives an isomorphism $\iota$ onto $\DD$, isometric by the determinant
argument before Theorem~\ref{thm:tri:algebra}. In the
coordinates $\iota\kappa$, $\iota\gamma$ and $\iota$ on $\R^k$, $X'$ and $Y$, $U(z)x=zx$.

Right multiplication $R_x$ satisfies $R_x^{\mathsf T}R_x=|x|^2I$, and polarizing at $x$ and $1$ gives
$R_x^{\mathsf T}+R_x=2\langle x,1\rangle I$. So $R_x^{\mathsf T}=R_{\bar x}$, that is,
$\langle zx,y\rangle=\langle z,y\bar x\rangle$, and at $s=(x,y)$ the displayed member has the quadratic form
$a|x|^2+b|y|^2+2\langle z,y\bar x\rangle$. Thus the $k+2$ real components of $J(s)$ form a basis of $\mathcal L_p$, identifying symmetric forms with
quadratic forms.

Restriction maps $\mathcal F_p$, the dual of $\mathcal H_p$, onto the dual of $\mathcal N_p$, and
$\psi\mapsto\psi\circ D^2f_p(0)$ maps the dual of $\mathcal N_p$ onto $\mathcal L_p$, injectively since the values
of $D^2f_p(0)$ span $\mathcal N_p$. So $\dim\mathcal N_p=\dim\mathcal L_p=k+2$, and the kernel of $e\mapsto A_e$
is the annihilator of $\mathcal N_p$, of dimension $\dim\mathcal F_p-k-2=N-3k-2$. This gives $N\ge3k+2$, with
equality exactly when (iii) holds, and then $\mathcal N_p=\mathcal H_p$. The components of
$\tfrac12D^2f_p(0)(s,s)$ in a basis of $\mathcal N_p$ and the real components of $J(s)$ are two bases of
$\mathcal L_p$, so a linear isomorphism $\mathcal N_p\to\Herm_2(\DD)$ carries $\tfrac12D^2f_p(0)(s,s)$ to $J(s)$.
Under (iii) it is defined on $\mathcal H_p$, and Taylor's theorem gives $f_p(s)=J(s)+o(|s|^2)$.
\end{proof}

Under (i) and (ii), Proposition~\ref{prop:out:pointwise} gives $m=2k$, $k\in\{1,2,4,8\}$ and coordinates in which
$J(s)$ is the quadratic term in $\mathcal N_p$, using only second derivatives at $0$ and no convexity. Condition (iii) says that
$\mathcal N_p=\mathcal H_p$. Examples~\ref{ex:out:quartic}--\ref{ex:ex:nullity} give, for each condition, a convex body with an extreme
point at which it fails while the other two hold, and Example~\ref{ex:out:real} shows that the conditions at every point of a surface do not
determine the body.

From here on $\nu$ is a matrix, not the bilinear map of Section~\ref{sec:tri}.
Write $d=\dim_\R\DD$, $\nu^\sharp=(\tr \nu)I-\nu$, the adjugate of $\nu$, $J(s,t)=\tfrac12\bigl(J(s+t)-J(s)-J(t)\bigr)$, and let $\beta$ be
the polarization, with the same factor, of $\det \nu=ab-|z|^2$ on
$\nu=\left(\begin{smallmatrix}a&\bar z\\z&b\end{smallmatrix}\right)$. Matrices act on the real space $\DD^2$ by
left multiplication, and $\nu\nu^\sharp$ denotes composition. Lemma~\ref{lem:out:centre} uses the final
factorization below to remove a quadratic error. Section~\ref{sec:chords} uses the planes $\Sigma_\nu$ to choose perpendicular directions.

\leannote{route}{\leandecl{SpinBasic.nullParam}, \leandecl{span_nullCone}, \leandecl{futureCone_eq_hull}, \leandecl{range_eq_plane}, \leandecl{Division.linearSyzygy}; the last assertion by expansion along $I$, in place of divisibility by $\det$; the full list is in the package's coverage table.}
\begin{lemma}\label{lem:chords:model}
On $\DD^2$ the operators $\nu,\nu^\sharp$ are symmetric and
\[
 \nu\nu^\sharp=\nu^\sharp \nu=(\det \nu)I,\qquad
 2\beta(\nu,J(s,t))=\langle \nu^\sharp s,t\rangle,\qquad J(s)s=|s|^2s .
\]
The null cone of $\det$ (the matrices of determinant zero) consists of the $\pm J(s)$ and spans $\Herm_2(\DD)$, and the cone generated by the
$J(s)$ is $\{\tr \nu\ge0,\ \det \nu\ge0\}$. For $\nu=J(s)\ne0$, the $d$-plane $\Sigma_\nu=\operatorname{im} \nu=\ker \nu^\sharp$
consists of the $t$ with $J(t)\in\R_{\ge0}\nu$. On this plane $J(t,u)=\langle t,u\rangle \nu/\tr \nu$, and
$J(s,\nu w)=\langle s,w\rangle \nu$. For $s\ne0$, $\nu'^\sharp s=0$ only for $\nu'\in\R J(s)$, so $\R J(s)$ is the
$\beta$-orthogonal complement of $J(s,\DD^2)$. Every polynomial vanishing on the null cone is divisible by
$\det$. In particular, a homogeneous quadratic map $R\colon\Herm_2(\DD)\to\DD^2$ with $J(s)R(J(s))=0$ for all $s$ has the form
$R(\nu)=\nu^\sharp\tau(\nu)$ for a linear map $\tau$.
\end{lemma}

\begin{proof}
Multiplication using $\langle zx,y\rangle=\langle x,\bar z y\rangle$ and associativity for two
generators~\cite[\S1.1, p.~4, \S2.2, pp.~9--10]{Baez2002} gives the displayed identities (take $s=t$ before polarizing).
In the coordinates $u=(a+b)/2$ and $r=((a-b)/2,z)$, $\det \nu=u^2-|r|^2$ is a Lorentz form, and $J(s)$ has
$u=|r|=|s|^2/2$. Factoring with $s=(\sqrt a,z/\sqrt a)$ for $a>0$, up to sign and permutation, gives the
null cone. Its half with $u\ge0$ generates the Lorentz cone $u\ge|r|$.
For $\nu=J(s)\ne0$, $\nu\nu^\sharp=0$ gives $\nu^2=(\tr\nu)\nu$, so $\nu/\tr\nu$ is an orthogonal
projection. Its rank is $d$, since each diagonal entry occurs $d$ times in the real operator trace.
Thus $\nu^\sharp=(\tr\nu)(I-\nu/\tr\nu)$ is positive semidefinite, so $\nu^\sharp t=0$ if and only if $\beta(\nu,J(t))=0$.

For null
vectors $(u,r),(u',r')$ with $u,u'\ge0$, $\beta=uu'-\langle r,r'\rangle\ge0$ by Cauchy--Schwarz for $r,r'$, with equality exactly
on one ray. So $\nu^\sharp t=0$ if and only if $J(t)\in\R_{\ge0}\nu$. Taking traces and
polarizing gives the formula on $\Sigma_\nu$. Since $s,\nu w\in\Sigma_\nu$, the second formula follows from
$\langle s,\nu w\rangle=\langle\nu s,w\rangle=(\tr\nu)\langle s,w\rangle$.
If $\nu'\ne0$ and $\nu'^\sharp s=0$ then $(\det\nu')s=0$, so $\nu'=\pm J(t)$ with
$s\in\Sigma_{J(t)}$ for either sign. Thus $\nu'\in\R J(s)$.

In Lorentz coordinates division by $u^2-|r|^2$ leaves a remainder linear in $u$ vanishing
at $u=\pm|r|$, hence zero. For the last assertion $\nu R(\nu)$ is odd, so it vanishes on the null cone and equals
$(\det \nu)\tau(\nu)$. Multiplying by $\nu^\sharp$ and cancelling $\det \nu$ off the null cone gives $R=\nu^\sharp\tau$.
\end{proof}

\subsection{Two centres of projection}

The proofs of Theorems~\ref{thm:out:smooth} and~\ref{thm:chords:main} project along the tangent space at a point $p$ of $M$, called the centre.
This \emph{tangential projection} is the quotient map by the lifted tangent space $\widehat T_p$. It sends nearby extreme points to points $H$ of
$V/\widehat T_p\simeq\Herm_2(\DD)$ on the cone $\det H=0$ (Figure~\ref{fig:out:tangent}). As in Lemma~\ref{lem:setup:herm},
write $\mathcal J$ for the trace-one idempotents in $\Herm_3(\DD)$ and $\mathcal R=\R\,\mathcal J$
for all their real multiples.

\begin{figure}[t]
\centering
\definecolor{pfaccent}{gray}{0}
\tikzset{
  pf/.style={line cap=round,line join=round,font=\small,>={Latex[length=4.6pt,width=3.6pt]}},
  pf edge/.style={line width=0.8pt},              pf thin/.style={line width=0.4pt},              pf sight/.style={line width=0.4pt,black!45},    pf face/.style={draw=black!65,line width=0.4pt,fill=black!8},  pf move/.style={pfaccent,line width=1.3pt,>={Latex[length=6pt,width=4.8pt]},->,shorten >=2.6pt,shorten <=2.6pt}, pf ray/.style={pfaccent,line width=1.3pt},
  pf pt/.style={circle,fill=black,inner sep=0pt,minimum size=3.3pt},
  pf apt/.style={pf pt,fill=pfaccent,minimum size=5.1pt,outer sep=-0.7pt},
  pf opt/.style={circle,draw=pfaccent,fill=white,line width=0.6pt,inner sep=0pt,minimum size=3.3pt},
  pf gpt/.style={pf pt,fill=black!45,minimum size=2.6pt},
}
 \begin{tikzpicture}[pf]
\draw[pf edge] (-0.5,0)--(3.5,0) node[right] {$p+T_pM$};
  \draw[pf thin] plot[domain=-0.75:3.05,samples=60,variable=\t] ({\t},{0.3*\t*\t});
  \node at (3.3,2.85) {$M$};
  \coordinate (p) at (0,0);
  \coordinate (q) at (2.6,2.028);
  \coordinate (f) at (2.6,0);
  \draw[pf sight,dash pattern=on 2.4pt off 1.8pt] (p)--(q);
  \draw[pf move,shorten <=0pt] (f)--(q);
  \node[pf pt,label={[label distance=1pt]below:$p$}] at (p) {};
  \node[pf pt,label={[label distance=1pt]above left:$q$}] at (q) {};
  \node[pf gpt,label={[label distance=1pt]below:$p+s$}] at (f) {};
  \node[anchor=west,text=pfaccent] at (2.68,0.95) {$H$};
\draw[->,line width=0.5pt] (4.75,1.9) -- (5.85,1.9);
  \node[above,font=\footnotesize] at (5.3,1.9) {mod $\widehat T_p$};
\begin{scope}[xshift=9.45cm,yshift=-0.45cm,scale=1.3]
    \def\ce{0.9063}\def\se{0.4226}\def\h{1.75}\def\phis{207.8}
    \draw[pf face,fill opacity=0.7] plot[domain=0:360,samples=121,variable=\t]
      ({\h*cos(\t)},{\h*(\ce+\se*sin(\t))}) -- cycle;
    \draw[pf thin] (0,0) -- ({\h*0.8846},{\h*0.7092});
    \coordinate (c) at ({cos(\phis)},{\ce+\se*sin(\phis)});
    \draw[pf ray] (0,0) -- ($(0,0)!\h!(c)$);
    \node[pf opt,label={[label distance=1pt]left:$ss^*$}] at ($(0,0)!0.75!(c)$) {};
    \node[pf apt,label={[label distance=1pt]left:$H=\omega\,ss^*$}] at ($(0,0)!1.35!(c)$) {};
    \node[pf pt,label={[label distance=0pt]below:$0$}] at (0,0) {};
    \node[anchor=west] at (1.3,0.85) {$\det H=0$};
  \end{scope}
\end{tikzpicture} \par
\caption{Projection along the lifted tangent space at $p$, drawn for $\DD=\R$.
Left, schematic: a point $q$ of $M$ near $p$ and its image $H$ in
$V/\widehat T_p\simeq\Herm_2(\DD)$. Right: $H$ lies on the positive half of the cone $\det H=0$
(proof of Lemma~\ref{lem:out:cone}), which contains the rim of the shaded section of the solid cone. In the coordinates of the proof of Lemma~\ref{lem:out:centre}, $H$ is
$\omega\,ss^*$, on the ray through $ss^*$. Projection along one lifted tangent space leaves the factor $\omega$
undetermined. A second centre supplies a linear coordinate that equals $1/\omega$ at the points of the graph near
$p$ other than $p$, and it becomes the last diagonal entry.
Compare Figure~\ref{fig:tri:chart}, where two charts fix the scale on one ray.}
\label{fig:out:tangent}
\end{figure}

\leannote{stronger}{\leandecl{twoCentre}; Lean uses a $C^2$ chart around each centre and $C^1$ graphs at nearby points; trace normalization uses invariance of domain in place of the inverse function theorem.}
\begin{lemma}\label{lem:out:centre}
Let $K$ be a compact convex body of finite dimension whose extreme points form a compact connected embedded $C^2$
submanifold $M$
of $\aff K$ without boundary. Suppose that $M$ is covered by relatively open subsets $P$, called patches, each with the following
properties. Every nonempty open subset of $P$ spans $V$. Some $p\in P$ has linear coordinates
$(w,s,H)\in\R\times\DD^2\times\Herm_2(\DD)$ on $V$, $w=\eta$, in which $p=(1,0,0)$ and $M$ near $p$ is the graph
of $s\mapsto(1,s,f(s))$ with $f(s)=J(s)+o(|s|^2)$. For each $q\in M$ near $p$ some nondegenerate quadratic
form on $V/\widehat T_q$ vanishes on the image of $P$.
Then some linear isomorphism $\Phi\colon V\to\Herm_3(\DD)$ maps $C$ onto $\mathcal P_3(\DD)$ and the rays over $M$
bijectively onto the rays over $\mathcal J$. In particular $K$ is affinely isomorphic to $\St_3(\DD)$.
\end{lemma}

\begin{proof}
The hypothesis at $p$ puts $H$ on the cone $\det H=0$ at the points of $P$, and differentiating the hypothesis as the centre
moves away from $p$ gives $H^\sharp s=0$ there after a shear of the coordinate $s$. Where $s\ne0$ these equations make $H$ a
multiple of $J(s)$ with an undetermined factor. The quadratic form at one further centre supplies a linear
coordinate $w'$ that fixes the factor, and $H$, $s$, $w'$ become the entries of a multiple of a trace-one idempotent
of order three. Overlaps then allow the same coordinates to work on all of $M$.

\emph{The quadratic forms.}
Fix a patch $P$ and its point $p$. The quotient by $\widehat T_q$ at $q=(1,a,f(a))$ sends $(1,s,H)$ to
$H-f(a)-Df(a)(s-a)$, so the hypothesis reads
\[
 Q_a\bigl(H-f(a)-Df(a)(s-a)\bigr)=0\qquad ((1,s,H)\in P).
\]
At $a=0$ let a quadratic form $Q$ on $\Herm_2(\DD)$ vanish at $H$ for every point $(1,s,H)$ of $P$.
For small $t\ne0$, $0=Q(f(ts))/t^4=Q(f(ts)/t^2)$. Since $f(ts)/t^2\to J(s)$, this gives $Q(J(s))=0$.
Thus $Q$ is a multiple of $\det$ by Lemma~\ref{lem:chords:model}. The form of the hypothesis is such a $Q$ and is not zero, so $\det$ vanishes at these $H$ too, and
the evaluations $Q\mapsto Q(H)$ have common kernel $\R\det$. Choose evaluations forming a basis of
its annihilator and append $Q\mapsto Q(I)$, independent since $\det I=1$.
As $a$ varies, evaluate at the images of the same points of $P$, keeping the last row fixed.
The resulting square system has $C^1$ coefficients in $a$ and stays invertible near zero.
All rows except the last vanish on $Q_a$. Since $Q_a\ne0$, this forces $Q_a(I)\ne0$.
The normalization $Q_a(I)=1$ thus gives a unique $C^1$ family with $Q_0=\det$.

\emph{The shear.}
As $a$ moves from $0$ in direction $b$, the argument of $Q_a$ has derivative
$-D^2f(0)(s,b)=-2J(s,b)$. Since $D(\det)_H=2\beta(H,\cdot)$, differentiation and
Lemma~\ref{lem:chords:model} give
\[
 \dot Q_0[b](H)=4\beta(H,J(s,b))=2\langle H^\sharp s,b\rangle .
\]
Thus $H^\sharp s=R(H)$ on $P$ for a homogeneous quadratic map $R$, defined by
$\langle R(H),b\rangle=\tfrac12\dot Q_0[b](H)$. By Lemma~\ref{lem:chords:model}, $HH^\sharp=(\det H)I$ as operators on $\DD^2$, and $\det H=0$ on $P$ by the hypothesis at $a=0$. Then $HR(H)=(\det H)s=0$ on $P$, and dividing
$f(ts)R(f(ts))=0$ by $t^6$ gives $J(s)R(J(s))=0$. By Lemma~\ref{lem:chords:model}, $R(H)=H^\sharp\tau(H)$ with $\tau$
linear.

Change coordinates by $(w,s,H)\mapsto(w,s-\tau(H),H)$, and from now on write $s$ for the new middle
coordinate. On the graph this map has derivative the identity at $0$, so by the inverse function theorem $M$
near $p$ is the graph of a new $C^2$ function, again written $f$, with the same quadratic term
$f(s)=J(s)+o(|s|^2)$, and now $H^\sharp s=H^\sharp s_{\rm old}-R(H)=0$ on $P$. Together with $\det H=0$ this gives three of the identities~\eqref{eq:setup:minors} for a Hermitian matrix of order three with upper-left block $H$ and with $s$ above its last diagonal entry (which none of the three involves).
Write $s=(x,y)$ and $H=\left(\begin{smallmatrix}H_{11}&\bar z\\z&H_{22}\end{smallmatrix}\right)$. On $P$ the
equations $\det H=0$ and $H^\sharp s=0$, with $H^\sharp=\left(\begin{smallmatrix}H_{22}&-\bar z\\-z&H_{11}\end{smallmatrix}\right)$
acting by left multiplication, read
\[
 H_{11}H_{22}=|z|^2,\qquad H_{22}\,x=\bar z\,y,\qquad z\,x=H_{11}\,y .
\]

\emph{A second centre.}
For the last diagonal entry $w'$ the first identity of~\eqref{eq:setup:minors} with $i=2$, $j=3$
requires $H_{22}w'=|y|^2$ on $P$. To obtain $w'$ as a linear function on $V$, use the quadratic form at
a second centre. It gives $H_{22}\ell=|z-\rho y|^2$ with $\ell$ linear and $\rho\ne0$ real.
Expanding the square with the first two equations above will then give $w'$.

Take $q=(1,a,f(a))$ with $a=(\epsilon,0)$ for a small real $\epsilon\ne0$.
Let $f_{11}$, $f_{21}$, $f_{22}$ be the entries of $f$ that give $H_{11}$, $z$, $H_{22}$ on the graph. As $q\in P$, the last
two equations give $f_{22}(a)=f_{21}(a)=0$. Differentiating them along the graph at $a$ gives
\[
 Df_{22}(a)=0,\qquad Df_{21}(a)(\sigma_1,\sigma_2)=\rho\,\sigma_2,\qquad \rho=f_{11}(a)/\epsilon .
\]
With $A=Df_{11}(a)a-f_{11}(a)$, the quotient $H-wf(a)-Df(a)(s-wa)$ has entries
\[
 \chi=H_{11}-Df_{11}(a)s+Aw,\qquad H_{22},\qquad \zeta=z-\rho y.
\]
They vanish on $q$ and on the tangent vectors $(0,\sigma,Df(a)\sigma)$, $\sigma\in\DD^2$, so on $\widehat T_q$. They are independent on
the vectors $(0,0,H)$, so they are coordinates on $V/\widehat T_q$. As $f-J$ is $C^2$ and vanishes at $0$ with its first and second derivatives,
$f_{11}(a)=\epsilon^2+o(\epsilon^2)$ and $Df_{11}(a)a=2\epsilon^2+o(\epsilon^2)$, so $\rho=\epsilon+o(\epsilon)$
and $A=\epsilon^2+o(\epsilon^2)>0$.

The image of $p$ is $(A,0,0)$. Along the graph at $s=(0,tu)$, $u\in\DD$, the coordinates satisfy
$H_{22}=t^2|u|^2+o(t^2)$ and $\zeta=-\rho tu+o(t)$. The quadratic form at $q$ vanishes on these
curves. Its differential at $(A,0,0)$ kills their velocities $(*,0,-\rho u)$ and, by homogeneity,
the radial direction. Together these span $\{H_{22}=0\}$ since $\rho\ne0$.
The differential is nonzero by nondegeneracy and $A\ne0$, so it is a nonzero multiple of $H_{22}$.
Thus the only term involving $\chi$ in the form is a nonzero multiple of $\chi H_{22}$. Collecting
all terms containing $H_{22}$ gives the equation
\[
 H_{22}\,\ell(\chi,H_{22},\zeta)=\psi(\zeta)
\]
with $\ell$ linear, $\psi$ quadratic and $\ell(A,0,0)\ne0$. Normalize $\ell(A,0,0)=\rho^2$.
Comparing terms of order two along $s=(0,tu)$ gives $\psi(-\rho u)=\rho^2|u|^2$, so $\psi(\zeta)=|\zeta|^2$.

\emph{The last diagonal entry.}
On $P$ the inner product $\langle z,y\rangle=\operatorname{Re}(\bar zy)$ equals $H_{22}\operatorname{Re}x$, so the
determinant gives
\[
 H_{22}\,\ell=|z-\rho y|^2=H_{22}\bigl(H_{11}-2\rho\operatorname{Re}x\bigr)+\rho^2|y|^2 .
\]
Subtracting the first term on the right gives $H_{22}w'=|y|^2$ on all of $P$, including where $H_{22}=0$,
for the linear function $w'=(\ell-H_{11}+2\rho\operatorname{Re}x)/\rho^2$ on $V$.
It takes the value one at $p=(1,0,0)$, so replacing $w$ by $w'$ is an invertible change
of coordinates, and $\Phi_P(w,s,H)=\left(\begin{smallmatrix}H&s\\s^*&w'\end{smallmatrix}\right)$ defines a linear
isomorphism $\Phi_P\colon V\to\Herm_3(\DD)$. At the points of $P$ with $H_{22}\ne0$ the three equations and
$H_{22}w'=|y|^2$ give
\[
 \Phi_P=H_{22}\,\xi\xi^*,\qquad \xi=\bigl(\bar z/H_{22},\,1,\,\bar y/H_{22}\bigr)^{\mathsf T},
\]
the entry in place $(1,3)$ being $\bar zy/H_{22}=x$. Only products of two elements occur, so this holds over
$\OO$ as well, and $\Phi_P$ lies in $\mathcal R$ by Lemma~\ref{lem:setup:herm}\,(ii). The points of $P$ with
$H_{22}=0$ lie in a hyperplane of $V$, so they contain no nonempty open subset of $P$, and
$\Phi_P(P)\subset\mathcal R$ since $\mathcal R$, the zero set of the identities~\eqref{eq:setup:minors}, is closed.

\emph{From one patch to all of $M$.}
Trace normalization (division by the trace) gives open maps. If a linear isomorphism $B\colon V\to\Herm_3(\DD)$ carries an open subset
$O$ of $M$ into $\mathcal R$, then $v\mapsto Bv/\tr(Bv)$ maps $O$ into $\mathcal J$, since the trace is nonzero on
$\mathcal R\setminus\{0\}$ by Lemma~\ref{lem:setup:herm}\,(i). It has the smooth left inverse
$X\mapsto B^{-1}X/\eta(B^{-1}X)$, defined near its image. So it is an injective immersion between manifolds of
the same dimension $2d$, by Lemma~\ref{lem:setup:herm}\,(iii) and since $M$ is connected and a graph over
$\DD^2$ near $p$, and it is open by the inverse function theorem.

Fix $\Phi=\Phi_P$. Suppose $\Phi(O)\subset\mathcal R$ for a nonempty open $O$ in a patch $P'$.
Trace normalization of $\Phi_{P'}$ maps $O$ onto an open subset of $\mathcal J$, which
$\Phi\Phi_{P'}^{-1}$ takes into $\mathcal R$ since $\mathcal R$ consists of lines.
Clearing denominators in~\eqref{eq:setup:minors} for the image gives polynomial identities that
extend across overlapping charts (Lemma~\ref{lem:setup:herm}\,(iii)). Thus the map takes $\mathcal R$
into itself and $\Phi(P')\subset\mathcal R$. This passes between intersecting patches, so
connectedness gives $\Phi(M)\subset\mathcal R$.
Trace normalization of $\Phi$ is then an injective open map of the compact $M$ into the connected $\mathcal J$,
hence onto, so $\Phi$ maps the lines over $M$ bijectively onto the lines over $\mathcal J$.
Since $K=\operatorname{conv}M$, its cone is generated by the rays through $M$.
By Lemma~\ref{lem:setup:herm}\,(iii), changing the sign of $\Phi$ if necessary gives $\Phi(C)=\mathcal P_3(\DD)$.
Proposition~\ref{prop:tri:affine} restores the normalization.
\end{proof}

The coordinate $w'$ is the one described in Figure~\ref{fig:out:tangent}. At the points of the graph near $p$ with
$s\ne0$, $H^\sharp s=0$ and Lemma~\ref{lem:chords:model} give $H=\omega J(s)$ with $\omega=\tr f(s)/|s|^2$ close to
one, so $H_{22}=\omega|y|^2$ and $H_{22}w'=|y|^2$ give $w'=1/\omega$ where $y\ne0$, and by continuity wherever $s\ne0$.

\subsection{Supporting functionals with a single zero and their limits}

\leannote{formal}{\leandecl{supportBoundary}.}
\begin{lemma}\label{lem:out:cone}
Under the hypotheses of Theorem~\ref{thm:out:smooth}, the points $p$ admitting a supporting functional $h$
whose only zero is $p$ and whose Hessian is positive definite form a dense open set $U$.
At each $p\in U$ conditions \textup{(i)}--\textup{(iii)} of Proposition~\ref{prop:out:pointwise} hold, with
$k=d=\dim_\R\DD$ for one of $\DD=\R,\C,\HH,\OO$, and $\dim\mathcal E=2d$. In the coordinates of that proposition the image in $\mathcal H_p\simeq\Herm_2(\DD)$ of every
point of $M$ sharing a supporting functional with $p$ has determinant zero.
\end{lemma}

\begin{proof}
For $p\in U$ the supporting functionals vanishing at $p$ form a convex set.
On its boundary the Hessians are singular and their kernels cover $T_pM$. This gives a test for
nonnegativity on $K$ and proves $e\mapsto A_e$ injective. Comparing tangent spaces to $\mathcal E$
gives the common dimension of the kernels.

\emph{Openness and density of $U$.}
Writing a supporting functional as $h(y)=1-\ell(y-c)$ identifies the supporting functionals with the boundary of the polar $\{\ell:\ell\le1\text{ on }K-c\}$ of $K-c$, a
topological $(N-1)$-sphere. The subset with one zero is open since $\mathcal E$ is closed.
By Definition~\ref{def:out:hessian}, $\mathcal F_p$ is the annihilator of the lifted tangent space at $p$ and
$A_e=e\circ D^2f_p(0)$. A supporting functional $e$ with zero $p$ lies in $\mathcal F_p$ and has positive
semidefinite Hessian since $p$ minimizes $e$ on $M$. The spaces $\mathcal F_p$ form a vector bundle of rank $N-m$.
Evaluation at $c$ is a nonzero linear form on each fibre since such an $e$ exists with $e(c)=1$.
Thus $\{(p,e):p\in M,\ e\in\mathcal F_p,\ e(c)=1\}$ is a manifold of dimension $m+(N-m-1)=N-1$
without boundary. For supporting functionals $h$ with single zero $p$ the injection $h\mapsto(p,h)$ is continuous by compactness,
hence open by invariance of domain. Positive definiteness is open by continuity of the Hessian in $(p,e)$,
and the bundle projection is open, so $U$ is open.

For density, let $O\ne M$ be a nonempty open subset of $M$ and $x\in O$. As an extreme point, $x$ lies
outside the convex hull of the compact set $M\setminus O$, so some linear $L$ strictly separates them.
For small $\epsilon>0$ the function $F(y)=L(y)+\epsilon|y-c|^2$ attains its maximum on $M$ at some $p\in O$.
The affine function $g(y)=-DF(p)(y-p)$ satisfies $g(y)\ge\epsilon|y-p|^2$ on $M$, so $g/g(c)$ is a supporting functional
whose only zero is $p$ and whose Hessian is positive definite.

\emph{The boundary of $D_p$.}
Fix $p\in U$ with such a supporting functional $h$. The supporting functionals vanishing at $p$ form a compact convex set
$D_p$ in the fibre $\{e\in\mathcal F_p:e(c)=1\}$. Take interior and boundary in this whole affine fibre
and, for the cone below, in all of $\mathcal F_p$. By openness above, members with the single zero $p$
are interior. At a second zero $q$ of $e\in D_p$, $e+t(e-h)$ is negative for $t>0$, so $e$ is on the boundary.
Hence $\bd D_p=D_p\cap\mathcal E$ whenever $p$ admits a supporting functional with a single zero.

\emph{A subspace of $T_e\mathcal E$.}
For $e\in\bd D_p$ choose $q\in Z(e)\setminus\{p\}$. Since $\mathcal E$ has no boundary, each vector in
$T_e\mathcal E$ is the velocity of a two-sided curve. Along this curve evaluation at $c$ is constant and evaluation
at each point of $Z(e)$ has a minimum at $e$, so the velocity vanishes on $c$ and $Z(e)$.
To recover the rank of $A_e$ from $\dim\mathcal E$, it suffices to identify $T_e\mathcal E$ with
\[
 \Omega=\{\varphi:\varphi(c)=\varphi(p)=\varphi(q)=0,\ \varphi|_T\in\operatorname{im}A_e\}.
\]
In a dependence among $c,p,q$ and a basis of $T$, applying $e,h,\eta$ in turn kills the
coefficients of $c,q,p$ respectively. Thus these vectors are independent and
$\dim\Omega=N-m-2+\operatorname{rank}A_e$.

To realize $\varphi\in\Omega$ as a tangent vector to $\mathcal E$, first impose the linear
constraints, then recover nonnegativity on $K$. Choose $v\in T$ with $\varphi|_T=-A_e(v,\cdot)$
and move the zero $p$ to $p_t=\phi_p(tv)$. The constraints $b(c)=1$, $b(q)=0$ and
$b\in\mathcal F_{p_t}$ evaluate $b$ at $c,q,p_t$ and at $D\phi_p(tv)w$ for $w$ in a basis of $T$.
Since $p_t=p+tv+O(t^2)$ and
$D\phi_p(tv)w=w+tD^2f_p(0)(v,w)+o(t)$, the errors for $e+t\varphi$ are $O(t^2)$ at $p_t$ and
$t(A_e(v,w)+\varphi(w))+o(t)=o(t)$ on the tangent vectors. The rows are independent at $t=0$,
so one invertible maximal minor gives uniformly bounded right inverses for small $t$. Correcting
the errors gives
\[
 b_t=e+t\varphi+o(t),\qquad b_t(c)=1,\qquad b_t(q)=0,\qquad b_t\in\mathcal F_{p_t}.
\]

A local section of the open image above gives supporting functionals $h_t\to h$ with the single
zero $p_t$. Take the first point $e_t=b_t+\alpha_t(h_t-b_t)$ of the segment from $b_t$ to $h_t$
that is nonnegative on $K$. It lies in $\bd D_{p_t}\subset\mathcal E$. If $\alpha_t>0$, the preceding
points fail nonnegativity and $e_t(q)=\alpha_t h_t(q)>0$. If $\alpha_t=0$, then $e_t=b_t$ vanishes also at $q$.
For fixed $\alpha\in(0,1]$, $(1-\alpha)e+\alpha h$ has the single zero $p$, so by openness
$(1-\alpha)b_t+\alpha h_t$ is a supporting functional for small $t$. Thus $\alpha_t\to0$.

Since $h_t-b_t$ stays bounded, $e_t-e=t\varphi+\alpha_t(h_t-b_t)+o(t)=O(|t|+\alpha_t)$.
Now $b_t(q)=0$, $\mathcal E$ is an embedded $C^1$ manifold and $T_e\mathcal E$ annihilates $q$, so
\[
 \alpha_t h_t(q)=e_t(q)=o(\|e_t-e\|)=o(|t|+\alpha_t).
\]
As $h_t(q)\to h(q)>0$, this forces $\alpha_t=o(|t|)$. Thus $e_t=e+t\varphi+o(t)$,
proving $\Omega\subseteq T_e\mathcal E$.

\emph{Singularity of the boundary Hessians.}
Now let two zeros approach $p$. For nonzero $v\in T$ take supporting functionals $\theta_t$ with zeros $p$ and $\phi_p(tv)$ by (a),
and, by compactness, a subsequential limit $\theta\in\mathcal E$ as $t\to0$.
Since $\theta_t$ kills $p$ and $T$, it vanishes on $f_p(tv)$. Dividing by $t^2$ gives $A_\theta(v,v)=0$,
hence $A_\theta v=0$. The spaces $T_{\theta_t}\mathcal E$ annihilate $(\phi_p(tv)-p)/t$, so $T_\theta\mathcal E$ annihilates $v$.
With $c$, $p$ and a second zero of $\theta$ this gives four independent vectors (apply $\theta$, $h$, $\eta$). As $\mathcal E$ has
the same dimension at $e$ and $\theta$ by (b), the bounds from these two tangent spaces give
\[
 N-m-2+\operatorname{rank}A_e=\dim\Omega\le\dim\mathcal E\le N-3.
\]
Thus $\operatorname{rank}A_e\le m-1$ and every boundary point of $D_p$ has a singular Hessian.

\emph{Testing nonnegativity on $K$.}
For $b\in\mathcal F_p$, $A_b\succeq0$ (positive semidefinite) is equivalent to $b\ge0$ on $K$.
The latter inequality defines a closed cone in $\mathcal F_p$. A member vanishing at the relative interior
point $c$ vanishes on $\aff K$, hence on its span $V$. So the nonzero members are the positive multiples of
members of $D_p$, with $h$ interior to the cone. The boundary consists of zero and the positive multiples
of $\bd D_p$, all with singular Hessians. If $A_b\succ0$ (positive definite), every point of the segment
from $h$ to $b$ has positive definite Hessian by linearity of $b\mapsto A_b$. The segment thus misses
the boundary, so by connectedness it stays inside the cone and $b\ge0$ on $K$.
For $A_b\succeq0$ apply this to $b+\epsilon h$ and let $\epsilon\to0$.

\emph{The reverse inclusion and constant rank.}
For the reverse inclusion $T_e\mathcal E\subseteq\Omega$, it remains to show that every tangent vector
annihilates $\ker A_e$. Fix $0\ne u\in\ker A_e$. Each $\varphi\in\mathcal F_p$ vanishing at $c$ and $q$
lies in $\Omega$ with $\varphi|_T=0$. Taking $v=0$ above keeps $p_t=p$ while $e_t=e+t\varphi+o(t)$.
Since $A_e(u,u)=0$, the inequality $A_{e_t}(u,u)\ge0$ for both signs of $t$ gives $A_\varphi(u,u)=0$.
Thus $A_b(u,u)$ is a linear combination of $b(c)$ and $b(q)$.
Taking $b=e$ kills the first coefficient since $A_e(u,u)=e(q)=0$ and $e(c)=1$.
Taking $b=h$ gives $A_b(u,u)=\kappa_u\,b(q)$ on $\mathcal F_p$ with $\kappa_u=A_h(u,u)/h(q)>0$.

For the limit $\theta$ above with $v=u$, $A_\theta(u,u)=0$ gives $\theta(q)=0$. If $\theta\ne e$, let $g$ be the last point of
$D_p$ on the ray from $e$ through $\theta$. Then $g(q)=0$, so the identity $A_b(w,w)=\kappa_w\,b(q)$ holds with $g$ in place of $e$, and for
$w\in\ker A_g$ it gives $A_e(w,w)=A_\theta(w,w)=0$. By positivity both forms vanish when either argument lies in $\ker A_g$.
On a complement $A_g$ is definite, so $A_g+t(A_\theta-A_e)\succeq0$ for small $t>0$. By the criterion above the ray continues inside $D_p$
beyond $g$, which is absurd. Hence
$\theta=e$. Since $T_\theta\mathcal E$ annihilates $v=u$ and $u$ was arbitrary, $T_e\mathcal E$
annihilates $\ker A_e$, whose annihilator in $T^*$ is $\operatorname{im}A_e$. So $T_e\mathcal E=\Omega$, and $\operatorname{rank}A_e=\dim\mathcal E-N+m+2$ is the same at all boundary
points of $D_p$.

\emph{The three conditions and the determinant.}
Interior points of $D_p$ have definite Hessians by convex combination with $h$. The constant boundary
rank gives (i) with $k=N-\dim\mathcal E-2$. For (iii), $A_b=0$ gives $\pm b\ge0$ on $K$, hence $b=0$. For (ii), given $0\ne v\in T$, take the subsequential
limit $\theta$ above with $A_\theta v=0$. Since $\theta(c)=1$, (iii) gives $A_\theta\ne0$.
Proposition~\ref{prop:out:pointwise} gives $k=d$, $m=2d$, $N=3d+2$ and $\dim\mathcal E=2d$. If $q\ne p$ shares a
supporting functional $e$ with $p$, take $0\ne u\in\ker A_e$. In the coordinates of that proposition $A_b(u,u)=2b(J(u))$, so
$b(2J(u))=\kappa_u\,b(q)$ for all $b$ in $\mathcal F_p$, the dual of $V/\widehat T_p\simeq\mathcal H_p$. Thus the
image of $q$, marked $H$ in Figure~\ref{fig:out:tangent}, is $2J(u)/\kappa_u$ and has determinant zero by
Lemma~\ref{lem:chords:model}. The image of $p$ is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:out:smooth}]
Every nonempty open subset of $M$ spans $V$, since a functional vanishing there has zero Hessian at a point
of $U$ and so vanishes by (iii). By compactness (a) holds for all distinct pairs at distance below some
$\delta>0$. For $p\in U$ take as $P$ the points of $M$ within $\delta/2$ of $p$, with the coordinates of
Proposition~\ref{prop:out:pointwise} at $p$. Let $q\in M$ lie within $\delta/2$ of $p$ and in the open set $U$,
which holds for all $q$ near $p$. Then $q$ is within $\delta$ of every point of $P$, so by (a) every point of
$P$ other than $q$ shares a supporting functional with $q$. By Lemma~\ref{lem:out:cone} at $q$ the determinant in the
coordinates of Proposition~\ref{prop:out:pointwise} at $q$ is a nondegenerate quadratic form on
$V/\widehat T_q$ vanishing on the image of $P$. Since $U$ is dense, these patches cover $M$, and $\dim M=2d$.
Lemma~\ref{lem:out:centre} applies.

Conversely, $\St_3(\DD)$ has the extreme points $\mathcal J$, a compact connected smooth manifold by
Lemma~\ref{lem:setup:herm}\,(iii), and every pair shares a supporting functional by its plane of faces. A normalized
supporting functional $\langle T,\cdot\rangle$ with $T=g(\operatorname{diag}(t_i))$ as in Lemma~\ref{lem:setup:herm}\,(i) takes
the value $\sum t_iQ_{ii}\ge0$ at $g(Q)$, $Q\in\mathcal J$. At a zero, each $t_i>0$ forces $Q_{ii}=0$, so row and column $i$ vanish
by~\eqref{eq:setup:minors}. Two positive $t_i$ leave at most one possible projector. A single positive $t_i$
leaves a whole line of zeros. Hence $\mathcal E$ is the image of $\mathcal J$ under $Q\mapsto Q/\langle Q,c\rangle$, with denominator positive since $c$
is interior, and smooth inverse given by trace normalization.
\end{proof}
 \section{Rigidity of the second fundamental form}\label{sec:chords}

For $\DD=\C,\HH,\OO$ the hypothesis below prescribes the second-order term of the projection along the lifted tangent
space at each point, and its diagonal values lie on the cone $\det=0$. A choice of tangent and normal
connections, defined in~\eqref{eq:chords:gauss}, makes the second fundamental form parallel. Following geodesics then puts chords,
the differences of two nearby points of $M$, on the same cone modulo the tangent space (Lemma~\ref{lem:chords:chords}). That is the hypothesis of Lemma~\ref{lem:out:centre}.

For a local parametrization $X$ of an embedded $C^2$ manifold $M\subset\aff K$, the \emph{second fundamental form}
at $p=X(s)$ is
\[
 \mathrm{II}_p(DX_s x,DX_s y)=[D^2X_s(x,y)]\in\ker\eta/T_pM.
\]
By the chain rule a change of parameters adds only a tangent term. The values span the first normal space
$\mathcal N_p$ of Proposition~\ref{prop:out:pointwise}. On the graph of Definition~\ref{def:out:hessian},
$\mathrm{II}_p(x,x)=[D^2f_p(0)(x,x)]$ is twice the quadratic term in direction $x$.
The form has type $\DD$ if in linear coordinates $T_pM\simeq\DD^2$ and
$\mathcal N_p\simeq\Herm_2(\DD)$ it satisfies $\mathrm{II}_p(x,x)=J(x)$. Up to such linear changes of
coordinates, this is the second fundamental form of the Veronese embedding of the projective plane over $\DD$ as
the trace-one idempotents of $\Herm_3(\DD)$, a real form of one of Zak's Severi varieties~\cite{Zak1993}.

\leannote{formal}{\leandecl{Rigidity.secondForm}.}
\begin{theorem}\label{thm:chords:main}
Let $\DD\in\{\C,\HH,\OO\}$, $d=\dim_\R\DD$. Suppose that the extreme points of a compact convex body $K$ of finite dimension form a
compact connected embedded $C^2$ submanifold $M$ of $\aff K$ without boundary. If $\mathrm{II}_p$ has type $\DD$
at every $p\in M$, then $\dim K=3d+2$, $M$ is projectively equivalent to the
trace-one idempotents in $\Herm_3(\DD)$ and $K$ is affinely isomorphic to $\St_3(\DD)$.
\end{theorem}

\leannote{formal}{\leandecl{Corollary.pencilEverywhere}.}
\begin{corollary}\label{cor:chords:pencil}
Let $K$ be a compact convex body of finite dimension whose extreme points form a compact connected embedded
$C^2$ submanifold $M$ of $\aff K$ without boundary, with $\dim M>2$. If conditions \textup{(i)} and \textup{(ii)} of
Proposition~\ref{prop:out:pointwise}, on kernels of Hessians, hold at each point of $M$, then so does \textup{(iii)}, and the conclusions
of Theorem~\ref{thm:chords:main} hold with $d=\dim M/2$.
\end{corollary}

\begin{proof}
At each $p$, Proposition~\ref{prop:out:pointwise} under (i) and (ii) gives $\dim M=2k$, so
$k=\dim M/2$ is the same at every point and lies in $\{2,4,8\}$. It also gives linear isomorphisms
$T_pM\simeq\DD^2$ and $\mathcal N_p\simeq\Herm_2(\DD)$ in which $\tfrac12D^2f_p(0)(x,x)=J(x)$. So $\mathrm{II}_p$ has type $\DD$ after the normal
coordinates are divided by two. Theorem~\ref{thm:chords:main} does not assume that the first normal
spaces fill $\ker\eta/T_pM$. It gives $\dim K=3k+2$, which is (iii) by Proposition~\ref{prop:out:pointwise}.
\end{proof}

At a single point Proposition~\ref{prop:out:pointwise} gives only $\dim K\ge3k+2$. On a surface $k=1$,
and any second fundamental form spanning a three-dimensional space has type $\R$. In
Example~\ref{ex:out:real} conditions \textup{(i)}--\textup{(iii)} hold at every point and $\dim K=5$, yet $K$ is
not affinely isomorphic to $\St_3(\R)$. Nor is $M$ projectively equivalent to the trace-one idempotents, since
by Lemma~\ref{lem:setup:herm}\,(iii) and Proposition~\ref{prop:tri:affine} such an equivalence would give an
affine isomorphism. So the last two conclusions of Theorem~\ref{thm:chords:main} fail for $d=1$.

\subsection{Regularity and the affine hull}

\leannote{route}{\leandecl{injectiveEllipticSmooth}: $L^2$ bounds on differences of every order, proved by Plancherel with absorption over nested balls and a discrete interpolation inequality for the products of differences, replace Van Schaftingen's $L^p$ estimate.}
\begin{lemma}\label{lem:chords:regularity}
Let $v$ be a $C^2$ map on an open set of $\R^m$ with values in $\R^\ell$, satisfying $F(s,D^2v)=0$ for a smooth
vector-valued $F$ defined near the graph of $D^2v$. Suppose that for every $s$ and nonzero covector $\xi$ the map
$u_0\mapsto\partial_2F(s,D^2v(s))[\xi\otimes\xi\otimes u_0]$ is injective (the system is \emph{injectively elliptic}). Then $v$ is smooth.
\end{lemma}

\begin{proof}
Subtracting the equation from its translate gives a linear system for the difference quotient of $D^2v$ whose
coefficient is, near each point, close to a constant one satisfying the injectivity hypothesis. The
constant-coefficient estimate then bounds the differences of every order in $L^p$, and for $p=2$ the Fourier
transform turns these bounds into smoothness.

Write $\theta(s)=(s,D^2v(s))$. Given $1<p<\infty$ and a point $s_0$, put $a_0=\partial_2F(\theta(s_0))$.
Van Schaftingen's estimate for injectively elliptic operators~\cite[Theorem~5.3, (5.45), p.~15]{VanSchaftingen2024}
gives $\|D^2w\|_p\le C_p\|a_0D^2w\|_p$ for compactly supported $C^2$ maps $w$, by smooth approximation. If a
bounded coefficient $a$ satisfies $\|a-a_0\|\le(2C_p)^{-1}$ on the support of $w$, absorbing
$\|(a-a_0)D^2w\|_p$ gives
\[
 \|D^2w\|_p\le 2C_p\|a D^2w\|_p .
\]
Choose a convex neighbourhood $\mathcal U$ of $\theta(s_0)$, with compact closure in the domain of $F$, on which
$\|\partial_2F-a_0\|\le(2C_p)^{-1}$, and a ball $B$ about $s_0$ with $\theta(B)\subset\mathcal U$.

For a coordinate direction $e$ and $h>0$ write $g_h=g(\cdot+he)$ for a translate and $\delta g=(g_h-g)/h$. By
induction on $j\ge0$, for every finite $p>1$ the differences $\delta^jv$, $\delta^jDv$ and $\delta^jD^2v$ are
bounded in $L^p$ on each compact subset of the domain, uniformly for small $h$. For $j=0$ this is continuity.
Let $j\ge1$. Since $\delta g(s)=\int_0^1\partial_eg(s+the)\,dt$, the difference $\delta^jg$ is an average of
translates of $\delta^{j-1}\partial_eg$. With $g=v$ and $g=Dv$ the case $j-1$ for $Dv$ and $D^2v$ bounds
$\delta^jv$ and $\delta^jDv$ on compact sets.

For $\delta^jD^2v$ work near $s_0$, with $p$ and $B$ as above. Subtracting $F(\theta)=0$ from its translate gives
\[
 a_h\,\delta D^2v=-b_h ,
\]
where $a_h$ and $b_h$ are the averages of $\partial_2F$ and $\partial_1F\,e$ over the segment from $\theta$ to
$\theta_h$, a segment in $\mathcal U$ at points $s$ with $s,s+he\in B$. So $a_h,b_h$ are smooth functions of
$(\theta,\theta_h)$. Repeating the discrete product rule
\[
 \delta(fg)=f_h\,\delta g+(\delta f)\,g ,
\]
and averaging derivatives along segments shows that a difference of order $i$ of a smooth function of finitely many
translates of $\theta$ is a sum of products of such a function with at most $i$ translates of differences of
$D^2v$, of positive orders adding up to at most $i$. Applying $\delta^{j-1}$ to the equation leaves
$(a_h)_{(j-1)h}\,\delta^jD^2v$ and products in which each difference of $D^2v$ has order at most $j-1$. By the
induction hypothesis with larger exponents and H\"older's inequality, these products and $\delta^{j-1}b_h$ are
bounded in $L^p$ on compact subsets of $B$. The coefficient $(a_h)_{(j-1)h}$ is an average of $\partial_2F$ over
a segment in $\mathcal U$, so it lies within $(2C_p)^{-1}$ of $a_0$.

Fix a smooth cutoff $\chi$ with compact support in $B$, equal to one near $s_0$. For small $h$ its support moved
by up to $jh$ in direction $e$ stays in a compact subset of $B$ that contains every translate used, including those in
the lower-order products. Apply the estimate to $w=\chi\delta^jv$ with the coefficient
$(a_h)_{(j-1)h}$. By the product rule
$|D^2w-\chi\,\delta^jD^2v|\le2|D\chi|\,|\delta^jDv|+|D^2\chi|\,|\delta^jv|$, and the right side is
bounded by the bounds on $\delta^jv$ and $\delta^jDv$ above, so $\delta^jD^2v$ is bounded in $L^p$ near $s_0$, uniformly for
small $h$. Finitely many such neighbourhoods cover a compact set, separately for each $p$ and $j$.

Now take $p=2$. For a smooth $\chi$ with compact support in the domain, the product rule bounds
$\delta^j(\chi D^2v)$, extended by zero, in $L^2(\R^m)$ uniformly for small $h$, for every $j$ and each
coordinate direction $e_k$. By Plancherel the Fourier transform $g$ of $\chi D^2v$ satisfies
$\int|(e^{ih\xi_k}-1)/h|^{2j}|g|^2\,d\xi\le C$, and Fatou's lemma as $h\to0$ gives $|\xi_k|^jg\in L^2$. Since
$\sum_k|\xi_k|^{2j}\ge m^{1-j}|\xi|^{2j}$ for $j\ge1$, $|\xi|^jg\in L^2$ for every $j$, and the Cauchy--Schwarz
inequality against $(1+|\xi|)^{-n}$ with $n>m/2$ makes every polynomial multiple of $g$ integrable. By Fourier
inversion $\chi D^2v$ is almost everywhere equal to a smooth function, and everywhere by continuity. So $D^2v$
is smooth, and so is $v$.
\end{proof}

The method of difference quotients is Nirenberg's~\cite{Nirenberg1955}, and for determined elliptic systems the
regularity of $C^2$ solutions is classical~\cite{ADN1964}. The system here is overdetermined and injectively
elliptic, so the lemma is proved directly, with the constant-coefficient estimate of Van Schaftingen.

\leannote{formal}{\leandecl{smoothReduction}.}
\begin{lemma}\label{lem:chords:reduction}
Under the hypotheses of Theorem~\ref{thm:chords:main}, $M$ is smooth and every nonempty open subset of $M$
spans $\aff K$, of dimension $3d+2$.
\end{lemma}

\begin{proof}
The type~$\DD$ condition, together with the linear dependence of the remaining normal components of the second
fundamental form on those in the first normal space, is a second-order system for the graph functions to which
Lemma~\ref{lem:chords:regularity} applies because $d\ge2$. Once the graph is smooth, the symmetry of third
derivatives makes the coefficient map $\alpha$ of this dependence constant. It vanishes at the point where the graph is based, so the remaining components vanish.

Write $M$ near $p$ as a graph $p+s+(f(s),g(s))$ over $T=T_pM$, splitting a complement as $W\oplus W'$ with
$W$ representing $\mathcal N_p$. This complement maps isomorphically onto the quotient by the tangent space at every point of the graph,
where the second fundamental form becomes $(B,B')=(D^2f,D^2g)$. The first normal spaces all have dimension $d+2$,
so projection onto $W$ remains injective on them nearby. Thus $B$ has type $\DD$ and $B'=\alpha B$ for a linear map
$\alpha\colon W\to W'$ depending on $s$.

The equations for the Hessians must also be defined for tensors not of type $\DD$. At a fixed point choose
coordinates with $B=J$. For any tensor $B$ close to $J$ choose a quadratic form $Q_B$ on $W$ by $Q_B(I)=1$ and
$Q_B(B(x_i,x_i))=0$ for finitely many fixed $x_i$ giving an invertible system at $J$. These exist because the only quadratic forms
vanishing on the $J(x)$ are multiples of $\det$ by Lemma~\ref{lem:chords:model}. The solution varies smoothly with $B$,
and on tensors $B=h\circ J\circ(\gamma\times\gamma)$ of type $\DD$ it is a multiple of $\det\circ h^{-1}$, by uniqueness up
to scale in the homogeneous equations. Likewise determine $\alpha_{B,B'}$ smoothly from $B'=\alpha B$ on a fixed list
of pairs whose $B$-values form a basis. The graph satisfies the smooth system
\[
 F(B,B')=\bigl(x\mapsto Q_B(B(x,x)),\ B'-\alpha_{B,B'}B\bigr)=0 .
\]

At any point of the graph, suppose the derivative of $F$ kills $(\xi^2u,\xi^2v)$ with $\xi\ne0$, where $\xi^2(x,y)=\xi(x)\xi(y)$. In coordinates with $B=J$ at that point $Q_J$ is a nonzero multiple of $\det$, whose polarization is $\beta$, and after absorbing that factor into the
derivative $\dot Q$ of $Q_B$ the first equation gives $\dot Q(J(x))+2\xi(x)^2\beta(J(x),u)=0$. For each $\nu=J(y)\ne0$, the $d$-plane $\Sigma_\nu$ of Lemma~\ref{lem:chords:model} contains a nonzero
$x\in\ker\xi$, since $d\ge2$. Thus $\dot Q(\nu)=0$, since $J(x)$ is a positive multiple of $\nu$. Cancelling $\xi^2$
now gives $u=0$ by spanning and nondegeneracy. The second equation then reads $\xi^2v=\dot\alpha J$.
Every scalar component of $J$ has the form $x\mapsto 2\beta(\nu,J(x))=\langle \nu^\sharp x,x\rangle$, which for $\nu\ne0$
has rank $d$ or $2d$ according as $\det \nu$ vanishes or not. No such component has rank one, so $v=0$.
Lemma~\ref{lem:chords:regularity} gives smoothness of both graph functions, hence of $\alpha$.

Differentiating $B'=\alpha B$ shows that $(\partial_y\alpha)B(x,z)=D^3g(y,x,z)-\alpha D^3f(y,x,z)$
is symmetric in all three arguments.
At any point take coordinates with $B=J$ and fix $y\ne0$, $\nu=J(y)$. Choose a unit $x\in\Sigma_\nu$ perpendicular
to $y$, which exists since $\Sigma_\nu$ has dimension $d\ge2$. Since $J(y,x)=0$ and $J(x)=\nu/\tr \nu$, interchanging $x,y$ in $(\partial_y\alpha)J(x,x)$ gives
$(\partial_y\alpha)\nu=0$. Thus the symmetric tensor vanishes on the diagonal, and polarization and spanning give
$D\alpha=0$. Thus $\alpha$ is constant on a ball about the origin. Since
$\alpha D^2f(0)=D^2g(0)=0$ and the values of $D^2f(0)$ span $W$, this constant is zero.
So $D^2g=0$ on the ball and $g$ vanishes there, as it vanishes to first order at the origin.
The graph lies in the affine space $p+T\oplus W$ of dimension $3d+2$. Every open part of
it spans this space, since an affine functional vanishing there kills the tangent space and the first normal space
at a point. These affine spans agree on overlaps and hence throughout $M$ by connectedness. Finally $K=\operatorname{conv}M$.
\end{proof}

\subsection{A parallel second fundamental form}

In the \emph{reduced graph} $X(s)=p+s+f(s)$ ($g=0$ in Lemma~\ref{lem:chords:reduction}) put $B=D^2f$. Varying the complement of the tangent space will
allow the second fundamental form to be made parallel. For $G\colon W\to T$ linear, the change in its covariant
derivative, for the connections defined in~\eqref{eq:chords:gauss} below, is the symmetric tensor
\[
 \Lambda_B(G)(x,y,z)=B(x,GB(y,z))+B(y,GB(z,x))+B(z,GB(x,y)).
\]

\leannote{route}{\leandecl{uniqueShear}: comparing coefficients after $x_2\mapsto tx_2$ replaces the coprimality step for $\lambda$.}
\begin{lemma}\label{lem:chords:parallel}
Under the hypotheses of Theorem~\ref{thm:chords:main}, there is a unique smooth field $G$ on the reduced graph
with $D^3f+\Lambda_B(G)=0$.
\end{lemma}

\begin{proof}
At any point take coordinates with $B=J$, put $P=D^3f$, and construct the family $Q_B$ as before with
$Q_J=\det$. To solve $\Lambda_J(G)=-P$, first find $L$ so that $\Lambda_J(L)(x,x,y)$ and $P(x,x,y)$
have the same pairing with $J(x)$ under $\beta$. A second linear map will account for the difference.

Differentiating $Q_B(B(x,x))=0$ in direction $y$ gives
\[
 \beta(J(x),P(x,x,y))=\tfrac12\langle y,R(J(x))\rangle ,
 \qquad \langle y,R(\nu)\rangle=-(\partial_y Q_B)(\nu)
\]
for a homogeneous quadratic map $R$. Fix $\nu=J(x_0)\ne0$. On the $d$-plane
$\Sigma_\nu=\operatorname{im}\nu$, Lemma~\ref{lem:chords:model} gives $J(x)=|x|^2\nu/\tr\nu$.
The factor $|x|^2/\tr\nu$ occurs once on the left and twice on the right since $R$ is quadratic.
Cancelling one copy and polarizing in $x$ gives
\[
 2\tr(\nu)\,\beta(\nu,P(x,z,y))=\langle x,z\rangle\langle y,R(\nu)\rangle
 \qquad(x,z\in\Sigma_\nu).
\]
For $y\in\Sigma_\nu$ take a unit $x\in\Sigma_\nu$ perpendicular to $y$, possible since $d\ge2$.
The triples $(x,x,y)$ and $(x,y,x)$ give the same left side by symmetry of $P$. Their right sides are
$\langle y,R(\nu)\rangle$ and $\langle x,y\rangle\langle x,R(\nu)\rangle=0$.
Thus $R(\nu)\perp\operatorname{im}\nu$, so $\nu R(\nu)=0$ by symmetry of $\nu$.
Lemma~\ref{lem:chords:model} gives $R(\nu)=\nu^\sharp L(\nu)$ for a linear map $L$.

In $\Lambda_J(L)(x,x,y)$ the two terms of the form $J(x,\cdot)$ pair to zero with $J(x)$
under $\beta$. The remaining term $J(y,L(J(x)))$ gives, by Lemma~\ref{lem:chords:model},
\begin{equation}\label{eq:chords:pairing}
 2\beta(J(x),\Lambda_J(L)(x,x,y))=\langle y,J(x)^\sharp L(J(x))\rangle .
\end{equation}
Thus the symmetric trilinear map $U=P-\Lambda_J(L)$ satisfies $\beta(J(x),U(x,x,y))=0$. Set $y=x$ and differentiate in direction $z$.
The term $3\beta(J(x),U(x,x,z))$ vanishes by the same identity, leaving $\beta(J(x,z),U(x,x,x))=0$.
By Lemma~\ref{lem:chords:model} the $\beta$-orthogonal complement of $J(x,\DD^2)$ is $\R J(x)$ for $x\ne0$,
so $U(x,x,x)=\lambda(x)J(x)$. Writing $x=(x_1,x_2)^{\mathsf T}$ and taking diagonal entries gives
$|x_2|^2 U(x,x,x)_{11}=|x_1|^2 U(x,x,x)_{22}$.
The quadratic factors are polynomials in disjoint sets of real variables, hence coprime, so $|x_1|^2$ divides
$U(x,x,x)_{11}$ and the quotient is a linear form. It equals $\lambda$ where $x_1\ne0$, and by continuity
everywhere on $x\ne0$, so $\lambda$ is linear.
Write $\lambda(x)=3\langle x,w\rangle$. For $L_w(\nu)=\nu w$ the identity
$J(x,J(x)w)=\langle x,w\rangle J(x)$ gives
$\Lambda_J(L_w)(x,x,x)=3\langle x,w\rangle J(x)=U(x,x,x)$, hence $U=\Lambda_J(L_w)$ by polarization. Take $G=-L-L_w$.

If $\Lambda_J(L)=0$, then \eqref{eq:chords:pairing} makes the quadratic map $\nu^\sharp L(\nu)$ vanish
on the null cone $\nu=\pm J(x)$. By Lemma~\ref{lem:chords:model} it is divisible by $\det\nu$, also quadratic,
so $\nu^\sharp L(\nu)=(\det\nu)w$ for a constant $w$. Multiplication by $\nu$ gives $L=L_w$, and
$\Lambda_J(L_w)(x,x,x)=3\langle x,w\rangle J(x)=0$ forces $w=0$. Thus the linear system for $G$ is injective in any coordinates and its solution
depends smoothly on the point.
\end{proof}

Use $G$ to lift normal vectors $\nu\in W$ to $\jmath \nu=(0,\nu)+\iota G\nu$, where $\iota=DX$. Splitting ambient derivatives along
the images of $\iota$ and $\jmath$ defines the tangent connection $\nabla$ and the normal connection
$\nabla^\perp$:
\begin{equation}\label{eq:chords:gauss}
 \begin{aligned}
 \partial_x(\iota Y)&=\iota\nabla_xY+\jmath B(x,Y),&
 \nabla_xY&=\partial_xY-GB(x,Y),\\
 \partial_x(\jmath \nu)&=\iota S_\nu x+\jmath\nabla^\perp_x \nu,&
 \nabla^\perp_x \nu&=\partial_x \nu+B(x,G\nu),
 \end{aligned}
\end{equation}
with $S_\nu x=(\partial_xG)\nu-GB(x,G\nu)$. Here $S_\nu$ is the shape operator, its sign fixed by these formulas. Hence $(\nabla_x B)(y,z)=\nabla^\perp_x(B(y,z))-B(\nabla_x y,z)-B(y,\nabla_x z)$
equals $(D^3f+\Lambda_B(G))(x,y,z)$, which vanishes by Lemma~\ref{lem:chords:parallel}.

\subsection{Chords and the proof of the theorem}

\leannote{route}{\leandecl{geodesicChords}: a contraction argument for the endpoint map replaces inverting $(s,v)\mapsto(s,\exp_sv)$.}
\begin{lemma}\label{lem:chords:chords}
Under the hypotheses of Theorem~\ref{thm:chords:main}, with $G$ as in Lemma~\ref{lem:chords:parallel}, any two
points of a sufficiently small piece of the graph are joined by a geodesic of $\nabla$ whose chord, the difference of
its endpoints, projects
modulo the initial tangent space to a multiple of $B(x,x)$, $x$ the initial velocity.
\end{lemma}

\begin{proof}
Along a geodesic with velocity $x$ and $\nu=B(x,x)$, the proof shows that the subspace
$\iota\Sigma_\nu\oplus\R\jmath\nu$ of the ambient vector space is constant. It contains the velocity, hence the
chord, and its image modulo the initial tangent space is the initial line $\R\nu$. The next paragraph prepares
this by showing that $S_\nu x\in\Sigma_\nu$.

First fix constant vectors $x\ne0,y$ and put $\nu=B(x,x)$. As $B$ is parallel,
$\nabla^\perp_b\nu=2B(x,\nabla_bx)$. Applying \eqref{eq:chords:gauss} twice, for constant $a,b$ the
$\jmath$-component of $\partial_a\partial_b(\jmath \nu)$ is
\[
 B(a,S_\nu b)+2B(\nabla_ax,\nabla_bx)+2B(x,\nabla_a\nabla_bx).
\]
Compare the cases $(a,b)=(x,y)$ and $(y,x)$. The derivatives commute, the middle term is symmetric, and
$B(x,S_\nu y)$ and the last term lie in $B(x,T)$, so $B(y,S_\nu x)\in B(x,T)$. In coordinates with $B=J$ at the point, $\nu=J(x)$ is $\beta$-orthogonal to
$J(x,\DD^2)$, so pairing with $\nu$ under $\beta$ gives $\langle y,\nu^\sharp S_\nu x\rangle=0$ for every $y$. Thus $S_\nu x$ lies
in the $d$-plane $\ker\nu^\sharp=\Sigma_\nu=\{z:B(z,z)\in\R \nu\}$, both steps by Lemma~\ref{lem:chords:model}.

The map $(s,v)\mapsto(s,\exp_s v)$ has derivative $(\delta s,\delta v)\mapsto(\delta s,\delta s+\delta v)$ at
$(s_0,0)$. So it maps a neighbourhood of $(s_0,0)$, whose geodesics stay in the graph, onto a neighbourhood of
$(s_0,s_0)$, which contains the Cartesian square of a smaller piece. Thus any two points of that piece are
joined by a geodesic. Along a nonconstant geodesic let $x$ now denote its parallel velocity. Then $\nu=B(x,x)$ is
parallel for $\nabla^\perp$, and parallel transport carries $\Sigma_\nu$ to the corresponding plane at every point, since it
preserves $B$. For each member $z$ of a parallel basis of $\Sigma_\nu$, the ambient derivative of $\iota z$ is
$\jmath B(x,z)\in\R\jmath \nu$ by Lemma~\ref{lem:chords:model}, and that of $\jmath \nu$ is $\iota S_\nu x\in\iota\Sigma_\nu$.
Thus the moving basis of $\iota\Sigma_\nu\oplus\R\jmath \nu$ satisfies a linear differential system within its span,
and a linear functional vanishing on the initial basis vanishes on it throughout. The span is therefore fixed.
It contains the ambient velocity and hence the chord, whose class modulo the initial tangent
space lies in the initial line $\R \nu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chords:main}]
By Lemma~\ref{lem:chords:reduction}, $\dim K=3d+2$ and every nonempty open subset of $M$ spans $V$. At any
point choose graph coordinates with $\tfrac12D^2f(0)(s,s)=J(s)$, doubling the normal coordinates of type $\DD$,
so $f(s)=J(s)+o(|s|^2)$, and take as patch a piece of the graph as in
Lemma~\ref{lem:chords:chords}. At each of its points $q$, with $B=h\circ J\circ(\gamma\times\gamma)$ there, the
nondegenerate form $\det\circ h^{-1}$ on the quotient by $\widehat T_q$, which is the first normal space at $q$
by Lemma~\ref{lem:chords:reduction}, vanishes on every $B(x,x)$. A point $p'$ of the patch and the chord $p'-q$
have the same image in this quotient, so the form vanishes on the image of the patch. Lemma~\ref{lem:out:centre} applies to the cover by these patches.
\end{proof}
 \section{Examples separating the hypotheses}\label{sec:ex}

The first three examples separate (i)--(iii) of Proposition~\ref{prop:out:pointwise}.
The affine functions vanishing to first order on $M$ at $p$ form $\mathcal F_p$ and their Hessians form $\mathcal L_p$.
The kernels of nonzero singular positive semidefinite Hessians must have equal dimension and cover $T_pM$,
and $e\mapsto A_e$ must be injective. The fourth example shows that on a surface these conditions can hold
everywhere without determining $K$. Hence Theorem~\ref{thm:chords:main} must exclude $\DD=\R$ and Corollary~\ref{cor:chords:pencil} must exclude $\dim M=2$.

The last four test Theorem~\ref{thm:out:smooth}. Under (a) every sufficiently close pair of distinct extreme points
shares a supporting hyperplane. Under (b) the full family $\mathcal E$ of normalized supporting
functionals vanishing at two or more extreme points is a compact manifold.
No example tests equal component dimensions or embeddedness of $\mathcal E$, absence of boundary
or differentiability classes of either manifold, or compactness, connectedness or positive dimension of $M$.
Write $\operatorname{Sym}_n$ for the real symmetric $n\times n$ matrices. Each $K$ is the convex hull
of a compact set, hence compact with its extreme points in that set. It suffices to expose each point of the set.

\begin{example}[Condition (iii) fails]\label{ex:out:quartic}
Let $K$ be the convex hull of the surface $M$ of points $(uu^{\mathsf T},u_1^4)\in\operatorname{Sym}_3\times\R$,
$u\in S^2$, and write $[w]$ for the point given by $\pm w$. The $uu^{\mathsf T}$ affinely span the trace-one
hyperplane. On the circle $u=(\cos t,\sin t,0)$ their affine functions have trigonometric degree at most two,
whereas $\cos^4t=\tfrac38+\tfrac12\cos2t+\tfrac18\cos4t$. Hence $N=6$. The functional $1-(u\cdot w)^2$ exposes
$[w]$.

At every $p=[w]$ identify $T_pM$ with $w^\perp$ by the differential of $u\mapsto(uu^{\mathsf T},u_1^4)$. For
$A\in\operatorname{Sym}_3$ with $Aw=0$ the function $u^{\mathsf T}Au$ is affine on $M$ with zero value and
gradient $2Aw=0$ at $p$, so it lies in $\mathcal F_p$. Along $\cos t\,w+\sin t\,v$, with $v\perp w$ a unit
vector, its second derivative at $0$ is $2v^{\mathsf T}Av-2w^{\mathsf T}Aw=2v^{\mathsf T}Av$. So $\mathcal L_p$
contains all quadratic forms in two variables, and (i) and (ii) hold with $k=1$. But
$\dim\mathcal F_p=N-2=4>3=\dim\mathcal L_p$, and $N=6>3k+2$, as Proposition~\ref{prop:out:pointwise} allows
when (iii) fails.
\end{example}

\begin{example}[Condition (ii) fails]\label{ex:ex:sphere}
Let $K$ be the convex hull of $M=\{(u,u_1^2-u_2^2):u\in S^3\}\subset\R^5$, where $u=(u_0,u_1,u_2,u_3)$. The
functional $1-u\cdot w$, $|w|=1$, exposes the point of $M$ with $u=w$. An affine function of $u$ equal to the even
nonconstant function $u_1^2-u_2^2$ on $S^3$ would be even, hence constant, so $N=5$. At the point $p$ with
$u=e_0=(1,0,0,0)$, in the coordinates $v=(u_1,u_2,u_3)$, the space $\mathcal F_p$ is spanned, as $u_1^2-u_2^2$ is
stationary at $p$, by $1-u_0$ and $u_1^2-u_2^2$, with Hessians $I$ and $2\operatorname{diag}(1,-1,0)$. So (iii)
holds and $\mathcal L_p=\{\operatorname{diag}(t+s,t-s,t)\}$. Its nonzero singular positive semidefinite members
have $t=|s|$, a kernel of dimension one, namely the $u_2$-axis or the $u_1$-axis. Thus (i) holds with $k=1$, but these two
axes do not cover $T_pM$.
\end{example}

\begin{example}[Condition (i) fails]\label{ex:ex:nullity}
In $\St_4(\R)$ use the chart $\rho(x)=vv^{\mathsf T}/(1+|x|^2)$, $v=(1,x)^{\mathsf T}$, $x\in\R^3$, at
$p=\rho(0)$, numbering coordinates from $0$. Each affine functional is $\tr(P\rho)$ for a unique
$P\in\operatorname{Sym}_4$. Write $P_{00}$ for its scalar entry, $P_0\in\R^3$ for the rest of its first column
and $Q\in\operatorname{Sym}_3$ for its lower-right block. Then $\tr(P\rho(x))$ equals
$(P_{00}+2P_0\cdot x+x^{\mathsf T}Qx)/(1+|x|^2)$. It lies in $\mathcal F_p$ exactly when $P_{00}=0$ and $P_0=0$,
and then has Hessian $2Q$. So $\mathcal L_p=\operatorname{Sym}_3$ and (ii) and (iii) hold, but kernels of dimensions one and two both occur.
\end{example}

\begin{example}[The conditions at every point of a surface do not determine the body]\label{ex:out:real}
Fix $0<|\epsilon|<1/2$ and let $K_\epsilon$ be the convex hull of the surface $M_\epsilon$ of points
$Y(u)=uu^{\mathsf T}+\epsilon u_1^4(E_{23}+E_{32})$, $u\in S^2$. On the
trace-one hyperplane $X\mapsto X+\epsilon X_{11}^2(E_{23}+E_{32})$ is a polynomial diffeomorphism, with inverse
obtained by subtracting the same term, carrying the extreme points of $\St_3(\R)$ onto $M_\epsilon$. Write
$[w]=Y(w)$. An affine functional $\tr(AY)$, $A\in\operatorname{Sym}_3$, takes the values
$u^{\mathsf T}Au+2\epsilon A_{23}u_1^4$, and if these vanish, the circle of Example~\ref{ex:out:quartic} gives
$A_{23}=0$, then $A=0$. Hence $N=5$. Since $Y_{11}=u_1^2$, the affine function
\[
 f_w(Y)=1-w^{\mathsf T}Yw+2\epsilon w_2w_3(2w_1^2Y_{11}-w_1^4)
\]
takes the values $1-(u\cdot w)^2-2\epsilon w_2w_3(u_1^2-w_1^2)^2$ on $M_\epsilon$. As
$(u_1^2-w_1^2)^2\le\|uu^{\mathsf T}-ww^{\mathsf T}\|_{\rm F}^2=2(1-(u\cdot w)^2)$ and $2|w_2w_3|\le1$, these values are at least
$(1-2|\epsilon|)(1-(u\cdot w)^2)$, so $f_w$ exposes $[w]$.

The positive multiples of the points of $M_\epsilon$ are parametrized by
\[
 \Psi(u)=uu^{\mathsf T}+\epsilon h(u)(E_{23}+E_{32})=|u|^2Y(u/|u|),\qquad h(u)=u_1^4/|u|^2\quad(u\ne0).
\]
Let $\tr(A\,\cdot\,)\in\mathcal F_p$ have zero Hessian at $p=[w]$, and put $g(u)=\tr(A\Psi(u))$, homogeneous of
degree two. Then $Dg(w)$ vanishes on $w^\perp$ and, by Euler's identity $Dg(w)w=2g(w)=0$, at $w$. Along
$\cos t\,w+\sin t\,v$, with $v\perp w$ a unit vector, the second derivative is $D^2g(w)(v,v)-Dg(w)w$, and
$D^2g(w)w=Dg(w)$. So $D^2g(w)=0$. Its $23$ entry is $2A_{23}(1+8\epsilon w_1^4w_2w_3)$, as
$\partial_2\partial_3h=8u_1^4u_2u_3/|u|^6$, and $8|w_1^4w_2w_3|\le4w_1^2(1-w_1^2)\le1$. Since $|\epsilon|<1/2$, the factor in parentheses is positive. Thus $A_{23}=0$,
so $D^2g(w)=2A=0$. This is (iii), and as $\dim\mathcal F_p=3$, (i) and (ii) hold with $k=1$ at every point.

For $u\ne0$ let $\widehat T_u$ be the image of $D\Psi(u)$. It has dimension three: the two directions tangent to
the sphere map injectively, as $Y$ is an immersion, into the trace-zero matrices, while $D\Psi(u)u=2\Psi(u)$ has
nonzero trace.

Let $a=(1,0,0)$ and $b=(1,t,t)$ with $t\ne0$, and suppose $D\Psi(a)v=D\Psi(b)v'$. For $u\ne0$,
\[
 D\Psi(u)v=uv^{\mathsf T}+vu^{\mathsf T}+\epsilon(Dh(u)v)(E_{23}+E_{32}).
\]
Comparing entries $22,33$ gives $v'_2=v'_3=0$, and then $11,12,13$ give $(v,v')=\lambda(b,a)$. With
$Dh(u)v=4u_1^3v_1/|u|^2-2u_1^4(u\cdot v)/|u|^4$, so that $Dh(a)b=2$ and $Dh(b)a=4|b|^{-2}-2|b|^{-4}$, the
entry $23$ gives $0=\epsilon\lambda(Dh(a)b-Dh(b)a)=2\epsilon\lambda(1-|b|^{-2})^2$. So $\lambda=0$,
$\widehat T_a\cap\widehat T_b=0$ and $\widehat T_a+\widehat T_b=\operatorname{Sym}_3$.

A nonzero nonnegative affine functional vanishing at $Y(a)$ and $Y(b/|b|)$ would extend to a linear functional
$\ell$ with $\ell\circ\Psi\ge0$ and minima at $a$ and $b$, so vanishing on $\widehat T_a+\widehat T_b$. Hence
hypothesis~(a) of Theorem~\ref{thm:out:smooth} fails as $t\to0$. In particular $K_\epsilon$ is not projectively
equivalent to $\St_3(\R)$. A linear isomorphism realizing a projective equivalence maps the cone over one body onto plus or minus the cone over the other, by connectedness of the bodies. It therefore carries extreme rays to extreme rays and supporting hyperplanes to supporting hyperplanes, and in $\St_3(\R)$ every two extreme points lie in one supporting hyperplane.
\end{example}

\begin{example}[Hypothesis (a) fails]\label{ex:ex:discs}
Let $K=D\times D$, $D$ the closed unit disc, $c=0$, so $M=S^1\times S^1$. The functional $1-a\cdot x-b\cdot y$
has minimum $1-|a|-|b|$ on $K$. If such a functional is nonnegative and vanishes at $(x,y)\in M$, then
$|a|+|b|=1$, with $x=a/|a|$ if $a\ne0$ and $y=b/|b|$ if $b\ne0$. A functional with $a,b$ both nonzero vanishes at
one point of $M$ only. So $\mathcal E$ consists of two disjoint circles, $\{1-a\cdot x:|a|=1\}$ and
$\{1-b\cdot y:|b|=1\}$, and (b) holds. But two points of $M$ differing in both coordinates, however close, are
not both zeros of any member of $\mathcal E$.
\end{example}

\begin{example}[Compactness in (b) fails]\label{ex:ex:curve}
Let $K$ be the convex hull of the degree-two trigonometric moment curve
$\gamma(t)=(\cos t,\sin t,\cos 2t,\sin 2t)$ and $c=0$. Affine functionals $e$ correspond to the trigonometric
polynomials $P=e\circ\gamma$ of degree at most two, with $e(0)$ the mean of $P$. The functional $1-\cos(t-a)$
exposes $\gamma(a)$. The point $0$, the mean of $\gamma$, lies in $K$, and it is interior since a nonnegative
trigonometric polynomial of mean zero vanishes. Let $P\ge0$ have mean one and put
$Q(z)=\sum_{|n|\le2}c_nz^{n+2}$ for $P(t)=\sum c_ne^{int}$, so that $Q(e^{it})=e^{2it}P(t)$. At a zero $a$ of $P$
also $P'(a)=0$, so $e^{ia}$ is a root of $Q$ of multiplicity at least two. Two zeros $a\ne b$ give two such
roots, so the degree bound forces $Q=c_2(z-e^{ia})^2(z-e^{ib})^2$ with $c_2\ne0$, hence
\[
 P(t)=\frac{(1-\cos(t-a))(1-\cos(t-b))}{1+\tfrac12\cos(a-b)},
\]
as the numerator has the same double roots and the denominator is its mean. So $\mathcal E$ is the image of the surface
$B$ of unordered pairs of distinct points of the circle (an open M\"obius band) under a smooth map $\Phi$, and
(a) holds.

Comparing $Q/c_2$ with $(z^2-\sigma_1z+\sigma_2)^2$ gives $\sigma_1=-c_1/(2c_2)$ and
$\sigma_2=(1/c_2-\sigma_1^2)/2$, smooth where $c_2\ne0$. Composed with $\Phi$ they give the map
$\{a,b\}\mapsto(e^{ia}+e^{ib},e^{i(a+b)})$ of $B$ to $\C^2$. This map has a smooth inverse on its image, since the
roots of $z^2-\sigma_1z+\sigma_2$ are simple and so depend smoothly on $(\sigma_1,\sigma_2)$. Thus $\Phi$ has a
smooth left inverse, and $\mathcal E$ is an embedded smooth surface. As $b\to a$ the normalized supporting functional tends to the one with
$P=\tfrac23(1-\cos(t-a))^2$, which vanishes at a single point, so $\mathcal E$ is not compact. Sanyal, Sottile and
Sturmfels describe the faces of the convex hulls of all trigonometric moment curves by the same count of double
roots~\cite[\S5.1, (5.1), and Corollary~5.4]{SSS2011}.
\end{example}

\begin{example}[The manifold condition in (b) fails]\label{ex:out:four}
Let $K=\St_4(\DD)$, $\DD=\R$ or $\C$, and $c=I/4$. The nonnegative affine functionals with value one at $c$ are
$\rho\mapsto\tr(P\rho)$, $\rho\in K$, with $P$ positive semidefinite and $\tr P=4$. Such a functional vanishes at the extreme point
$\xi\xi^*$, $\xi$ a unit vector, exactly when $P\xi=0$, so a positive definite $P$ vanishes at no point of $K$. A
singular $P$ vanishes at $\xi\xi^*$ for every unit $\xi\in\ker P$, and on all convex combinations of these. Two distinct
extreme points occur exactly when $\dim\ker P\ge2$. So $\mathcal E$ is the compact set of such $P$ of rank one or two. Two
extreme points $\xi\xi^*,\zeta\zeta^*$ are zeros of $4\psi\psi^*$ for a unit vector $\psi$ orthogonal to $\xi$
and $\zeta$, so (a) holds.

For orthonormal $\psi_1,\psi_2$ put $P_i=4\psi_i\psi_i^*$. If $\mathcal E$ were a $C^1$ manifold without boundary at
$P_1$, every tangent vector $X$ would be the velocity at $0$ of a $C^1$ curve $(-\delta,\delta)\to\mathcal E$ through $P_1$, and minimality of
$\psi_2^*P\psi_2\ge0$ at $P_1$ would give $\psi_2^*X\psi_2=0$. Yet the segment from $P_1$ to $P_2$ lies in $\mathcal E$,
so $P_2-P_1$ would be tangent, but $\psi_2^*(P_2-P_1)\psi_2=4$.
\end{example}

\begin{example}[Hypothesis (b) for a subfamily of $\mathcal E$]\label{ex:ex:selected}
In Example~\ref{ex:out:four} with $\DD=\R$, the rank-one members of $\mathcal E$ alone form a compact smooth submanifold homeomorphic to
$\mathbb{RP}^3$. For each pair of extreme points, some member of this subfamily vanishes at both. So (b) must
concern all of $\mathcal E$. The choice of $c$ is immaterial by the rescaling after Theorem~\ref{thm:out:smooth}.
\end{example}

In Examples~\ref{ex:ex:discs}--\ref{ex:ex:selected} $M$ is a compact connected smooth manifold and
$\dim K\notin\{5,8,14,26\}$.
 \section{Closed convex sets and open questions}\label{sec:disc}

The lineality space of a nonempty closed convex set $K$ is $L_0=\{u:K+\R u=K\}$. A vector $u$ is a recession direction of
$K$ if $x+[0,\infty)u\subset K$ for every $x\in K$.

\leannote{formal}{\leandecl{Global.closedProjective}.}
\begin{proposition}\label{prop:disc:closed}
Let $K$ be a nonempty closed convex subset of a finite-dimensional real affine space whose face lattice is
isomorphic to the lattice of subspaces of a projective space of dimension $r\ge2$ with at least three points on
each line. Then $K$ is affinely isomorphic to $\St_{r+1}(\DD)\times\R^l$, where $l$ is the dimension of the
lineality space, $\DD\in\{\R,\C,\HH,\OO\}$, and $\DD\ne\OO$ if $r\ge3$.
\end{proposition}

\begin{proof}
Choose an origin in $K$ and a Euclidean norm. If a closed set contains segments $[y,x_j]$ with $s_j\to\infty$ and $x_j/s_j\to u$,
it contains the ray $y+[0,\infty)u$, since for fixed $t\ge0$ and large $j$ the points
$(1-t/s_j)y+(t/s_j)x_j$ of $[y,x_j]$ tend to $y+tu$. With $x_j=x+ju$ and $s_j=j$, it follows that a closed
convex set containing a ray $x+[0,\infty)u$ has $u$ as a recession direction.

Every face of $K$ contains the translates by $L_0$ of its points, since each point is the midpoint of its
translates by $\pm u$, $u\in L_0$. For a linear complement $W$ of $L_0$ in $\aff K$ put $K_0=K\cap W$, so that
addition identifies $K_0\times L_0$ with $K$. Then $F\mapsto F\cap W$ identifies the face lattices, with inverse
$H\mapsto H+L_0$, since projection along $L_0$ maps segments of $K$ to segments or points of $K_0$. A line in $K_0$
with direction $v$ would make $\pm v$ recession directions of $K$, so $v\in L_0\cap W=\{0\}$. Faces of $K_0$ are
closed by the argument in Section~\ref{sec:setup}, which uses only that $K_0$ is closed. A face of positive dimension contains no line, so it has a
supporting hyperplane in its affine hull. Thus the minimal nonempty faces, the points of the projective space,
are the extreme points of $K_0$.

Suppose that $K_0$ is unbounded, and let $F$ be an unbounded face of least dimension, possibly $K_0$. Its
proper faces are compact. In the projective lattice $F$ lies above at least two points, so it contains
distinct extreme points $a,b$. Neither $b-a$ nor $a-b$ is a recession direction of $F$, since $b$ or $a$
would then be the midpoint of two other points of $F$. So
every line parallel to $b-a$ that meets $F$ meets it in a compact segment or a point, with endpoints in $\bd F$. Each
endpoint lies in a supporting hyperplane of $F$ in $\aff F$, hence in a compact proper face and
therefore in the convex hull of extreme points of $F$. Thus
$F=\operatorname{conv}(\ext F)$, and $\ext F$ is unbounded.

Choose an extreme point $q$ so that $G=F\vee q$ has projective dimension at least two. If
$F=K_0$, take $q=a$, so $G=F$. Otherwise take $q$ outside $F$, hence off the line through $a$ and $b$.
Such a point exists since $K_0$ is the join of its extreme points.

Choose $x_j\in\ext F$ with $|x_j|>j+|q|$, so $x_j\ne q$, and pass to a subsequence with
$x_j/|x_j|\to u$. For each $y\in F$ the segment limit above with $s_j=|x_j|$ gives
$y+[0,\infty)u\subset F$, so $u$ is a recession direction of $F$. Each segment $[q,x_j]$ lies in the line
face $qx_j$, a proper face of $G$, hence in the relative boundary of $G$. This set is closed, so it contains
the ray $q+[0,\infty)u$, although it need not be convex.

Let $B$ be a maximal proper face of $G$ containing the relative boundary point $q+u$. For $t>1$, $q+u$ lies
strictly between $q$ and $q+tu$, so $B$ contains the ray, and $u$ is a recession direction of $B$. In the
projective space of faces of $G$, the hyperplane face $B$ meets the line through $a$ and $b$, which lies in $F$. Thus $F\cap B$ is
nonempty. It is a proper face of $F$, since $F\subseteq B$ and $q\in B$ would give $G\subseteq B$. For
$y\in F\cap B$ the ray $y+[0,\infty)u$ lies in $F$ and in $B$, so $F\cap B$ is unbounded, contradicting the
minimality of $F$. Therefore $K_0$ is compact, and Theorem~\ref{thm:intro:A} and $L_0\simeq\R^l$ give the
result.
\end{proof}

The splitting of lines and the transfer of a ray by joins to extreme points tending to infinity follow Labardini-Fragoso,
Neumann-Coto and Takane, who treat closed convex sets whose faces form an affine space~\cite[\S5, p.~4347, and
the proof of Lemma~10, pp.~4348--4349]{LNT2012}. The bound $r\ge2$ is needed: the epigraph of $x^2$ has the face
lattice of a real projective line, its proper nonempty faces being its boundary points, yet it is unbounded and
contains no line.

The three points on each line are needed as well. The subspace lattice of a projective geometry with a line of only
two points is reducible, so a compact convex set with such a face lattice is a free join by
Theorem~\ref{thm:intro:B}, a simplex for example. In length three these free joins are the pyramids of
Proposition~\ref{prop:setup:pyramid}, which identifies them from two incidence conditions without assuming
modularity.

Which convex bodies have a modular lattice of exposed faces? The body $K_{\mathrm{ex}}$ of
Section~\ref{sec:caps} has one, although its face lattice is not modular.

Theorems~\ref{thm:out:smooth} and~\ref{thm:chords:main} recognize only $\St_3(\DD)$. Do they have analogues for
$\St_n(\DD)$ with $n\ge4$? For $\St_4(\R)$ and $\St_4(\C)$, Example~\ref{ex:out:four} shows that $\mathcal E$ is no
longer a $C^1$ manifold without boundary, but it does not decide
whether $\mathcal E$ is a topological manifold there. Does Theorem~\ref{thm:out:smooth}
still hold, with its other hypotheses unchanged, if $\mathcal E$ is only a compact topological manifold without boundary,
in its subspace topology, with all components of the same dimension?

Can the regularity $C^2$ of $M$ and $C^1$ of $\mathcal E$ in Theorem~\ref{thm:out:smooth} be lowered, and is the
requirement that all components of $\mathcal E$ have the same dimension needed?

In infinite dimension, let $K$ be a norm-closed convex subset of a real Banach space whose lattice of
norm-closed faces is isomorphic to the lattice of closed linear subspaces of an infinite-dimensional real,
complex or quaternionic Hilbert space. Which further hypotheses make $K$ affinely homeomorphic to the set of
positive trace-class operators of trace one on that space?
 
\appendix
\section{Formalization}\label{app:formalization}

The Lean package named on the cover uses Lean~\cite{deMouraUllrich2021} 4.36.0 and
Mathlib~\cite{Mathlib2020} at commit \texttt{fc4f59e}. Its proofs are checked by the Lean kernel and use only the axioms \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. The file
\path{docs/PAPER-COVERAGE.tsv} lists the declarations and their scope for all 51 items, Theorems~\ref{thm:intro:A}--\ref{thm:intro:D} and the 47 numbered items.
Except at the three definitions and the eight examples, margin notes give short declaration names. A note
reads ``Formalized'' when the Lean statement is the printed one, ``Formalized, stronger'' when it proves more, and
``Formalized, different route'' when its proof departs from the printed one at the step named. The package README
gives the fully qualified names and the seven statements written out for comparison with the printed statements:
Theorems~\ref{thm:intro:A} and~\ref{thm:intro:B}, Proposition~\ref{prop:disc:closed}, Theorem~\ref{thm:out:smooth},
Proposition~\ref{prop:out:pointwise}, Theorem~\ref{thm:chords:main} and Corollary~\ref{cor:chords:pencil}.

Statements about a relative interior point $c$ (Proposition~\ref{prop:caps:zeros} and
Section~\ref{sec:out}) and those about the embedded manifold $M$ in Section~\ref{sec:chords} are formalized for bodies whose affine hull is the whole coordinate
space, and $c$, where it occurs, is an interior point. The examples are formalized in explicit coordinates. In Examples~\ref{ex:ex:nullity}
and~\ref{ex:out:real} the coordinate descriptions of $\St_4(\R)$ and $\St_3(\R)$ respectively are not identified in Lean with the bodies of
Definition~\ref{def:setup:state}. In Example~\ref{ex:out:real} Lean proves inequivalence for the sets
of extreme points. For the bodies it proves the absence of an affine isomorphism. In Example~\ref{ex:ex:curve} Lean gives
smooth local left inverses of $\Phi$ in angle coordinates and a homeomorphism of the open M\"obius band onto the
family. In Example~\ref{ex:ex:selected} it gives the dimensions of the product of discs, of the convex hull of the
moment curve and of the two bodies of order four, and the change of normalizing point is proved for any two
interior points.

The two numbered results quoted in Section~\ref{sec:setup} are proved in Lean, not assumed. Hurwitz's theorem, the octonions
and the diagonalization of the exceptional Jordan algebra come from the author's earlier AI-generated
development~\cite{EarlierSeqLean}, whose proof of Hurwitz's theorem is adapted from Ehrlich's composition
algebras~\cite{Ehrlich2026composition}. Brouwer's fixed-point theorem and invariance of domain are adapted, under
their MIT and Apache~2.0 licences, from the formalizations of harfe~\cite{Harfe2026} and K.~Lam~\cite{Lam2026} by
way of the author's earlier package~\cite{EarlierTightLean}. One theorem on convex hulls of compact sets is copied
from Tau Ceti~\cite{TauCeti2026}, and one existence lemma for ordinary differential equations is adapted from Mathlib
with a strengthened conclusion.

\clearpage

\Needspace{9\baselineskip}

\Needspace{11\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFversion{2}{24 December 2026} Section~\ref{sec:intro-earlier} restores Alfsen and Shultz's requirement that each face generated by two extreme points, possibly equal, be norm-exposed as well as affinely isomorphic to a Hilbert ball.
The discussion after Proposition~\ref{prop:caps:axioms} distinguishes the tangents Krau\ss{} assumes from the joint condition he derives.
Section~\ref{sec:tri} relates the triangle coordinates to the Peirce decomposition.
Lemma~\ref{lem:out:cone} now uses (iii) to show that the limiting Hessian in (ii) is nonzero.

\PFversion{1}{15 December 2026} First public version.
\par\endgroup

\begingroup
\begin{thebibliography}{999}
\small\raggedright
\setlength{\itemsep}{3pt plus 1pt minus .7pt}
\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\interlinepenalty=10000\relax

\bibitem{ADN1964} S.~Agmon, A.~Douglis and L.~Nirenberg, Estimates near the boundary for solutions of elliptic partial differential equations satisfying general boundary conditions. II, \emph{Comm. Pure Appl. Math.} \textbf{17} (1964) 35--92. \href{https://doi.org/10.1002/cpa.3160170104}{doi:10.1002/cpa.3160170104}

\bibitem{Akca2012} Z.~Ak\c{c}a, A.~Bayar, S.~Ekmek\c{c}i, R.~Kaya, J.~A.~Thas and H.~Van~Maldeghem, Generalized Veronesean embeddings of projective spaces, Part~II. The lax case, \emph{Ars Combin.} \textbf{103} (2012) 65--80 (locators refer to the authors' version)

\bibitem{Albert1942} A.~A.~Albert, Quadratic forms permitting composition, \emph{Ann. of Math.} (2) \textbf{43} (1942), no.~1, 161--177. \href{https://doi.org/10.2307/1968887}{doi:10.2307/1968887}

\bibitem{AlfsenShultz1978} E.~M.~Alfsen and F.~W.~Shultz, State spaces of Jordan algebras, \emph{Acta Math.} \textbf{140} (1978) 155--190. \href{https://doi.org/10.1007/BF02392307}{doi:10.1007/BF02392307}

\bibitem{Araki1980} H.~Araki, On a characterization of the state space of quantum mechanics, \emph{Comm. Math. Phys.} \textbf{75} (1980), no.~1, 1--24. \href{https://doi.org/10.1007/BF01962588}{doi:10.1007/BF01962588}

\bibitem{AubrunLaPianaMH2026} G.~Aubrun, F.~La~Piana and A.~M\"uller-Hermes, Factorization through Lorentz cones, preprint. \href{https://arxiv.org/abs/2606.27825}{arXiv:2606.27825}, 2026

\bibitem{Baez2002} J.~C.~Baez, The octonions, \emph{Bull. Amer. Math. Soc.} (N.S.) \textbf{39} (2002), no.~2, 145--205. \href{https://doi.org/10.1090/S0273-0979-01-00934-X}{doi:10.1090/S0273-0979-01-00934-X}. \href{https://arxiv.org/abs/math/0105155v4}{arXiv:math/0105155v4} (locators refer to the arXiv version v4)

\bibitem{BaezFindsIII} J.~C.~Baez, \emph{This Week's Finds in Mathematical Physics}, Weeks 101 to 150. \href{https://arxiv.org/abs/2303.02785v1}{arXiv:2303.02785v1}, 2023

\bibitem{BaezFindsIV} J.~C.~Baez, \emph{This Week's Finds in Mathematical Physics}, Weeks 151 to 200. \href{https://arxiv.org/abs/2612.30424v1}{arXiv:2612.30424v1}, 2026

\bibitem{Barker1981cones} G.~P.~Barker, Theory of cones, \emph{Linear Algebra Appl.} \textbf{39} (1981) 263--291. \href{https://doi.org/10.1016/0024-3795(81)90310-4}{doi:10.1016/0024-3795(81)90310-4}

\bibitem{BarnumHilgert2020} H.~Barnum and J.~Hilgert, Spectral properties of convex bodies, \emph{J. Lie Theory} \textbf{30} (2020), no.~2, 315--344. \href{https://doi.org/10.5802/jolt.1118}{doi:10.5802/jolt.1118}. \href{https://arxiv.org/abs/1904.03753v1}{arXiv:1904.03753v1} (locators refer to the arXiv version v1, titled ``Strongly symmetric spectral convex bodies are Jordan algebra state spaces'')

\bibitem{Birkhoff1948} G.~Birkhoff, \emph{Lattice Theory}, revised ed., Amer. Math. Soc. Colloq. Publ. \textbf{25}, Amer. Math. Soc., New York, 1948

\bibitem{Buffenoir2021} E.~Buffenoir, Reconstructing quantum theory from its possibilistic operational formalism, \emph{Quantum Stud. Math. Found.} \textbf{10} (2022) 115--159. \href{https://doi.org/10.1007/s40509-022-00286-w}{doi:10.1007/s40509-022-00286-w}. \href{https://arxiv.org/abs/2012.05830v4}{arXiv:2012.05830v4} (locators refer to the arXiv version v4)

\bibitem{Cartan1939} \'E.~Cartan, Sur des familles remarquables d'hypersurfaces isoparam\'etriques dans les espaces sph\'eriques, \emph{Math. Z.} \textbf{45} (1939) 335--367. \href{https://doi.org/10.1007/BF01580289}{doi:10.1007/BF01580289}

\bibitem{ConwaySmith2003} J.~H.~Conway and D.~A.~Smith, \emph{On Quaternions and Octonions: Their Geometry, Arithmetic, and Symmetry}, A K Peters, Natick, MA, 2003

\bibitem{deMouraUllrich2021} L.~de~Moura and S.~Ullrich, The Lean~4 theorem prover and programming language, in \emph{Automated Deduction -- CADE~28}, Lecture Notes in Comput. Sci. \textbf{12699}, Springer, Cham, 2021, 625--635. \href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}

\bibitem{DSKSVM2019} A.~De~Schepper, O.~Krauss, J.~Schillewaert and H.~Van~Maldeghem, Veronesean representations of projective spaces over quadratic associative division algebras, \emph{J. Algebra} \textbf{521} (2019) 166--199. \href{https://doi.org/10.1016/j.jalgebra.2018.10.039}{doi:10.1016/j.jalgebra.2018.10.039} (locators refer to the authors' version)

\bibitem{DMM2021} B.~Doubrov, Y.~Machida and T.~Morimoto, Extrinsic geometry and linear differential equations, \emph{SIGMA} \textbf{17} (2021) 061, 60~pp. \href{https://doi.org/10.3842/SIGMA.2021.061}{doi:10.3842/SIGMA.2021.061}

\bibitem{Ehrlich2026composition} B.~Ehrlich, \texttt{composition-algebras}: Euclidean composition algebras over $\mathbb R$ in Lean~4, repository \texttt{ehrlich-b/composition-algebras}, 2026, Palomar registry entry PALOMAR-2026-08-29-000018 (commit \texttt{98d4437}), Apache License~2.0

\bibitem{FarautKoranyi1994} J.~Faraut and A.~Kor\'anyi, \emph{Analysis on Symmetric Cones}, Oxford Math. Monogr., Clarendon Press, Oxford, 1994

\bibitem{Ferus1980} D.~Ferus, Symmetric submanifolds of Euclidean space, \emph{Math. Ann.} \textbf{247} (1980), no.~1, 81--93. \href{https://doi.org/10.1007/BF01359868}{doi:10.1007/BF01359868}

\bibitem{FKM1981} D.~Ferus, H.~Karcher and H.-F.~M\"unzner, Cliffordalgebren und neue isoparametrische Hyperfl\"achen, \emph{Math. Z.} \textbf{177} (1981), no.~4, 479--502. \href{https://doi.org/10.1007/BF01219082}{doi:10.1007/BF01219082} (read in the English translation by T.~E.~Cecil, \href{https://arxiv.org/abs/1112.2780}{arXiv:1112.2780})

\bibitem{GillHelfgottRudnev2012} N.~Gill, H.~A.~Helfgott and M.~Rudnev, On growth in an abstract plane, \emph{Proc. Amer. Math. Soc.} \textbf{143} (2015), no.~8, 3593--3602. \href{https://doi.org/10.1090/proc/12309}{doi:10.1090/proc/12309}. \href{https://arxiv.org/abs/1212.5056v1}{arXiv:1212.5056v1} (locators refer to the arXiv version v1)

\bibitem{GrundhoeferLoewen1995} T.~Grundh\"ofer and R.~L\"owen, Linear topological geometries, in F.~Buekenhout (ed.), \emph{Handbook of Incidence Geometry: Buildings and Foundations}, North-Holland, Amsterdam, 1995, 1255--1324

\bibitem{Harfe2026} harfe, \texttt{fixed-point-theorems-lean4}, Lean~4 repository \texttt{harfe/fixed-point-theorems-lean4}, commit \texttt{770940d}, 2026, MIT License

\bibitem{Hirzebruch1965} U.~Hirzebruch, \"Uber Jordan-Algebren und kompakte Riemannsche symmetrische R\"aume vom Rang~1, \emph{Math. Z.} \textbf{90} (1965) 339--354. \href{https://doi.org/10.1007/BF01112353}{doi:10.1007/BF01112353}

\bibitem{Hurwitz1898} A.~Hurwitz, Ueber die Composition der quadratischen Formen von beliebig vielen Variabeln, \emph{Nachr. K\"onigl. Ges. Wiss. G\"ottingen, Math.-Phys. Kl.} (1898) 309--316

\bibitem{HwangYamaguchi2003} J.-M.~Hwang and K.~Yamaguchi, Characterization of Hermitian symmetric spaces by fundamental forms, \emph{Duke Math. J.} \textbf{120} (2003), no.~3, 621--634. \href{https://doi.org/10.1215/S0012-7094-03-12035-9}{doi:10.1215/S0012-7094-03-12035-9}. \href{https://arxiv.org/abs/math/0307105}{arXiv:math/0307105} (locators refer to the arXiv version)

\bibitem{JvNW1934} P.~Jordan, J.~von~Neumann and E.~Wigner, On an algebraic generalization of the quantum mechanical formalism, \emph{Ann. of Math.} (2) \textbf{35} (1934), no.~1, 29--64. \href{https://doi.org/10.2307/1968117}{doi:10.2307/1968117}

\bibitem{KnarrKramer1995} N.~Knarr and L.~Kramer, Projective planes and isoparametric hypersurfaces, \emph{Geom. Dedicata} \textbf{58} (1995), no.~2, 193--202. \href{https://doi.org/10.1007/BF01265638}{doi:10.1007/BF01265638}

\bibitem{Koecher1957} M.~Koecher, Positivit\"atsbereiche im $\mathbf{R}^n$, \emph{Amer. J. Math.} \textbf{79} (1957), no.~3, 575--596. \href{https://doi.org/10.2307/2372563}{doi:10.2307/2372563}

\bibitem{Krauss2014} O.~Krau\ss, \href{https://d-nb.info/1175821594/34}{\emph{Geometrische Charakterisierung von Veronesemannigfaltigkeiten}}, doctoral dissertation, Technische Universit\"at Braunschweig, 2014

\bibitem{KSVM2015} O.~Krauss, J.~Schillewaert and H.~Van~Maldeghem, Veronesean representations of Moufang planes, \emph{Michigan Math. J.} \textbf{64} (2015), no.~4, 819--847. \href{https://doi.org/10.1307/mmj/1447878033}{doi:10.1307/mmj/1447878033}

\bibitem{Kuiper1962} N.~H.~Kuiper, On convex maps, \emph{Nieuw Arch. Wisk.} (3) \textbf{10} (1962) 147--164

\bibitem{Kuiper1970} N.~H.~Kuiper, Minimal total absolute curvature for immersions, \emph{Invent. Math.} \textbf{10} (1970) 209--238. \href{https://doi.org/10.1007/BF01403250}{doi:10.1007/BF01403250}

\bibitem{Kuiper1997} N.~H.~Kuiper, Geometry in curvature theory, in T.~E.~Cecil and S.-s.~Chern (eds.), \emph{Tight and Taut Submanifolds}, MSRI Publ. \textbf{32}, Cambridge University Press, 1997, 1--50

\bibitem{LNT2012} D.~Labardini-Fragoso, M.~Neumann-Coto and M.~Takane, Cones and convex bodies with modular face lattices, \emph{Proc. Amer. Math. Soc.} \textbf{140} (2012), no.~12, 4337--4350. \href{https://doi.org/10.1090/S0002-9939-2012-11278-X}{doi:10.1090/S0002-9939-2012-11278-X}

\bibitem{Lam2026} K.~Lam, Invariance of domain, Lean~4 file \texttt{Mathlib/AlgebraicTopology/InvarianceOfDomain.lean}, repository \texttt{Xmask19/mathlib4}, commit \texttt{230d75a}, 2026, Apache License~2.0

\bibitem{Landsberg1996} J.~M.~Landsberg, On degenerate secant and tangential varieties and local differential geometry, \emph{Duke Math. J.} \textbf{85} (1996), no.~3, 605--634. \href{https://doi.org/10.1215/S0012-7094-96-08523-3}{doi:10.1215/S0012-7094-96-08523-3}. \href{https://arxiv.org/abs/alg-geom/9412012v2}{arXiv:alg-geom/9412012v2} (locators refer to the arXiv version v2)

\bibitem{Landsberg1999} J.~M.~Landsberg, On the infinitesimal rigidity of homogeneous varieties, \emph{Compos. Math.} \textbf{118} (1999), no.~2, 189--201. \href{https://doi.org/10.1023/A:1017161326705}{doi:10.1023/A:1017161326705}

\bibitem{LittlePohl1971} J.~A.~Little and W.~F.~Pohl, On tight immersions of maximal codimension, \emph{Invent. Math.} \textbf{13} (1971) 179--204. \href{https://doi.org/10.1007/BF01404629}{doi:10.1007/BF01404629}

\bibitem{LerouxRademacher2021} B.~Leroux and L.~Rademacher, Algebraic $k$-sets and generally neighborly embeddings, \emph{Discrete Comput. Geom.} \textbf{67} (2022), no.~2, 605--629. \href{https://doi.org/10.1007/s00454-021-00340-1}{doi:10.1007/s00454-021-00340-1} (locators refer to the online version)

\bibitem{Loewen1983} R.~L\"owen, Topology and dimension of stable planes: on a conjecture of H.~Freudenthal, \emph{J. Reine Angew. Math.} \textbf{343} (1983) 108--122. \href{https://doi.org/10.1515/crll.1983.343.108}{doi:10.1515/crll.1983.343.108}

\bibitem{EarlierSeqLean} Earlier AI-generated work of the author: \texttt{albert-sequential-measurements}, Lean~4 repository \texttt{macgregor-sudo/albert-sequential-measurements}, tag \texttt{v3.0.1}, commit \texttt{4bdf217}, Palomar registry entry PALOMAR-2026-11-27-000005, 2026, Apache License~2.0

\bibitem{EarlierTightLean} Earlier AI-generated work of the author: \texttt{tight-39-code}, Lean~4 repository \texttt{macgregor-sudo/tight-39-code}, commit \texttt{46f01c1}, Palomar registry entry PALOMAR-2026-10-29-000034, 2026, Apache License~2.0

\bibitem{Mathlib2020} The mathlib Community, The Lean mathematical library, in \emph{Proc. 9th ACM SIGPLAN Int. Conf. on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, 367--381. \href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}

\bibitem{MazzoccaMelone1984} F.~Mazzocca and N.~Melone, Caps and Veronese varieties in projective Galois spaces, \emph{Discrete Math.} \textbf{48} (1984) 243--252. \href{https://doi.org/10.1016/0012-365X(84)90186-9}{doi:10.1016/0012-365X(84)90186-9}

\bibitem{McKay2008} B.~McKay, Smooth projective planes, \emph{Geom. Dedicata} \textbf{116} (2005) 157--202. \href{https://doi.org/10.1007/s10711-005-9012-5}{doi:10.1007/s10711-005-9012-5}. \href{https://arxiv.org/abs/math/0412500v4}{arXiv:math/0412500v4} (locators refer to the arXiv version v4, 2008, which incorporates minor corrections to the published version)

\bibitem{Mielnik2012} B.~Mielnik, Convex geometry: a travel to the limits of our knowledge, in \emph{Geometric Methods in Physics}, Springer, Basel, 2012, 253--264. \href{https://doi.org/10.1007/978-3-0348-0448-6_20}{doi:10.1007/978-3-0348-0448-6\_20}. \href{https://arxiv.org/abs/1202.2164}{arXiv:1202.2164} (locators refer to the arXiv version)

\bibitem{NT1997} R.~Niebergall and G.~Thorbergsson, Tight immersions and local differential geometry, preprint. \href{https://arxiv.org/abs/dg-ga/9702007}{arXiv:dg-ga/9702007}, 1997

\bibitem{Nirenberg1955} L.~Nirenberg, Remarks on strongly elliptic partial differential equations, \emph{Comm. Pure Appl. Math.} \textbf{8} (1955) 649--675. \href{https://doi.org/10.1002/cpa.3160080414}{doi:10.1002/cpa.3160080414}

\bibitem{Niestegge2026} G.~Niestegge, On the homogeneity of the quantum transition probability, preprint. \href{https://arxiv.org/abs/2601.01936}{arXiv:2601.01936}, 2026

\bibitem{Salzmann1995} H.~Salzmann, D.~Betten, T.~Grundh\"ofer, H.~H\"ahl, R.~L\"owen and M.~Stroppel, \emph{Compact Projective Planes, with an Introduction to Octonion Geometry}, de Gruyter Exp. Math. \textbf{21}, Walter de Gruyter, Berlin, 1995

\bibitem{SSS2011} R.~Sanyal, F.~Sottile and B.~Sturmfels, Orbitopes, \emph{Mathematika} \textbf{57} (2011), no.~2, 275--314. \href{https://arxiv.org/abs/0911.5436v4}{arXiv:0911.5436v4} (locators refer to the arXiv version v4)

\bibitem{SvM2012} J.~Schillewaert and H.~Van~Maldeghem, Hermitian Veronesean caps, in N.~S.~Narasimha~Sastry (ed.), \emph{Buildings, Finite Geometries and Groups}, Springer Proc. Math. \textbf{10}, Springer, New York, 2012, 175--191. \href{https://doi.org/10.1007/978-1-4614-0709-6_9}{doi:10.1007/978-1-4614-0709-6\_9} (locators refer to the authors' version)

\bibitem{SvM2017} J.~Schillewaert and H.~Van~Maldeghem, On the varieties of the second row of the split Freudenthal--Tits magic square, \emph{Ann. Inst. Fourier (Grenoble)} \textbf{67} (2017), no.~6, 2265--2305. \href{https://doi.org/10.5802/aif.3136}{doi:10.5802/aif.3136}. \href{https://arxiv.org/abs/1308.0745v4}{arXiv:1308.0745v4} (locators refer to the arXiv version v4)

\bibitem{Tai1968} S.-S.~Tai, Minimum imbeddings of compact symmetric spaces of rank one, \emph{J. Differential Geom.} \textbf{2} (1968), no.~1, 55--66. \href{https://doi.org/10.4310/jdg/1214501137}{doi:10.4310/jdg/1214501137}

\bibitem{TauCeti2026} The Tau Ceti contributors, \texttt{TauCeti}, Lean~4 library, repository \texttt{TauCetiProject/TauCeti}, commit \texttt{d91980b}, 2026, Apache License~2.0

\bibitem{ThasVanMaldeghem2004} J.~A.~Thas and H.~Van~Maldeghem, Classification of finite Veronesean caps, \emph{European J. Combin.} \textbf{25} (2004), no.~2, 275--285. \href{https://doi.org/10.1016/S0195-6698(03)00113-6}{doi:10.1016/S0195-6698(03)00113-6}

\bibitem{TrueTuring2026} The Omega Institute, Quantum origin: exclusion segment rigidity and pure locus topology XII, text in the repository \texttt{the-omega-institute/trureturing}, file \texttt{docs/develop/theory/QUANTUM\_\allowbreak{}ORIGIN\_\allowbreak{}EXCLUSION\_\allowbreak{}SEGMENT\_\allowbreak{}RIGIDITY\_\allowbreak{}AND\_\allowbreak{}PURE\_\allowbreak{}LOCUS\_\allowbreak{}TOPOLOGY\_\allowbreak{}XII.md}, commit \texttt{d4a6bd7}, 14 November 2026

\bibitem{VanSchaftingen2024} J.~Van~Schaftingen, Injective ellipticity, cancelling operators, and endpoint Gagliardo--Nirenberg--Sobolev inequalities for vector fields, in A.~Cianchi et al. (eds.), \emph{Geometric and Analytic Aspects of Functional Variational Principles}, Lecture Notes in Math. \textbf{2348}, Springer, Cham, 2024, 259--317. \href{https://doi.org/10.1007/978-3-031-67601-7_5}{doi:10.1007/978-3-031-67601-7\_5}. \href{https://arxiv.org/abs/2302.01201v3}{arXiv:2302.01201v3} (locators refer to the arXiv version v3)

\bibitem{Vinberg1963} E.~B.~Vinberg, The theory of convex homogeneous cones, \emph{Trudy Moskov. Mat. Ob\v{s}\v{c}.} \textbf{12} (1963) 303--358. English translation, \emph{Trans. Moscow Math. Soc.} \textbf{12} (1963) 340--403

\bibitem{Wang1952} H.-C.~Wang, Two-point homogeneous spaces, \emph{Ann. of Math.} (2) \textbf{55} (1952) 177--191. \href{https://doi.org/10.2307/1969427}{doi:10.2307/1969427}

\bibitem{WWvdW2019} A.~Westerbaan, B.~Westerbaan and J.~van~de~Wetering, Pure maps between Euclidean Jordan algebras, \emph{Electron. Proc. Theor. Comput. Sci.} \textbf{287} (2019) 345--364. \href{https://doi.org/10.4204/EPTCS.287.19}{doi:10.4204/EPTCS.287.19}

\bibitem{Yokota2009} I.~Yokota, Exceptional Lie groups, preprint. \href{https://arxiv.org/abs/0902.0431}{arXiv:0902.0431}, 2009

\bibitem{Zak1993} F.~L.~Zak, \emph{Tangents and Secants of Algebraic Varieties}, Transl. Math. Monogr. \textbf{127}, Amer. Math. Soc., Providence, RI, 1993

\end{thebibliography}
\endgroup
\end{document}